\documentclass[11pt]{amsart}
\IfFileExists{lmodern.sty}%
  {\usepackage[T1]{fontenc}\usepackage{lmodern}\usepackage{microtype}}%
  {\usepackage[expansion=false]{microtype}}
\usepackage{amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Irrationality measures from L\"owner determinants},pdfauthor={Sean Litsey}}

\newcommand{\FormalizationURL}{https://github.com/slitsey/catalan-irrationality-measure}
\newcommand{\FormalizationLink}{\url{\FormalizationURL}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}

\newcommand{\den}{\operatorname{den}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\corank}{\operatorname{corank}}
\newcommand{\lean}[1]{\nolinkurl{#1}}

\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\Lw}{\mathsf L}          
\newcommand{\cO}{\mathcal O}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\err}{\operatorname{err}}
\newcommand{\cI}{\mathcal I}
\newcommand{\Lt}{L_{-3}}             

\newcommand{\MuLamU}{31.1973}
\newcommand{\MuThirdsU}{9.4913}
\newcommand{\MuFifthsU}{23.7756}
\newcommand{\MuSeventhsU}{1806.1719}
\newcommand{\MuChi}{13.6839}
\newcommand{\MuHalvesU}{6.5214}
\newcommand{\MuPlaneA}{20.6622}
\newcommand{\MuPlaneB}{335.20}
\newcommand{\MuPlaneC}{72.726}
\newcommand{\MuZetaThree}{6.0382}
\newcommand{\MuDipA}{14}
\newcommand{\MuDipB}{15.359}
\newcommand{\MuDipC}{17.492}
\newcommand{\LamFour}{3.5149036}  \newcommand{\DFour}{3.7453322}  \newcommand{\gFour}{7.1887383}  \newcommand{\ExpFour}{31.19724}
\newcommand{\LamThree}{3.3104458} \newcommand{\DThree}{4.0295805} \newcommand{\gThree}{6.8255087} \newcommand{\ExpThree}{9.491278}
\newcommand{\LamFive}{3.5128488}  \newcommand{\DFive}{3.8141613}  \newcommand{\gFive}{7.1638755}  \newcommand{\ExpFive}{23.77556}
\newcommand{\LamSeven}{3.6391158643} \newcommand{\DSeven}{3.6432250312} \newcommand{\gSeven}{7.4218615374} \newcommand{\ExpSeven}{1806.172}
\newcommand{\LamHalf}{2.9923824}  \newcommand{\DHalf}{3.9790633}  \newcommand{\gHalf}{6.4345402}  \newcommand{\ExpHalf}{6.521399}
\newcommand{\LamChi}{4.0959278}   \newcommand{\DChi}{4.6442402}   \newcommand{\gChi}{7.5030223}  \newcommand{\ExpChi}{13.68385}
\newcommand{\LamPl}{3.2227428}    \newcommand{\DPl}{3.5503512}    \newcommand{\gPl}{6.7690926}   \newcommand{\ExpPl}{20.66214}
\newcommand{\LamDA}{3.0668400}    \newcommand{\ExpDA}{13.99987}
\newcommand{\LamDB}{3.1096062}    \newcommand{\ExpDB}{15.35830}
\newcommand{\LamDC}{3.4140176}    \newcommand{\DDC}{3.8109776}    \newcommand{\gDC}{6.9434368}   \newcommand{\ExpDC}{17.49153}
\newcommand{\LamPlB}{3.4768376}   \newcommand{\DPlB}{3.4982052}   \newcommand{\gPlB}{7.1600631}  \newcommand{\ExpPlB}{335.0886}
\newcommand{\LamPlC}{3.3496421}   \newcommand{\DPlC}{3.4456170}   \newcommand{\gPlC}{6.9798542}  \newcommand{\ExpPlC}{72.7259}
\newcommand{\LamZ}{2.912839}     \newcommand{\ExpZ}{6.034884}
\newcommand{\MuChiExact}{13.683844}

\begin{document}

\title[Irrationality measures from L\"owner determinants]{Irrationality measures from L\"owner determinants}

\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}

\date{November 10, 2026}

\subjclass[2020]{Primary 11J82; Secondary 11J72, 15A15, 31A15, 68V20}

\keywords{Irrationality exponent, $L(2,\chi_{-3})$, $\zeta(3)$, trigamma function, L\"owner matrices, $p$-adic valuations,
Hermite interpolation, Andr\'eief's identity, logarithmic energy, formal verification, Lean}

\begin{abstract}
Let $\mu$ denote the irrationality exponent. One construction, by determinants of rectangular L\"owner matrices of
rational combinations of the digamma function and its derivatives at integer nodes, gives irrationality measures on
three planes of numbers. For all rationals $a$ and $b$, not both zero, we prove
$\mu(aL(2,\chi_{-3})+b\pi^2)\le\MuPlaneA$, $\mu(a\zeta(3)+b\pi^2)\le\MuPlaneB$ and
$\mu(a\zeta(3)+b\pi^4)\le\MuPlaneC$. The irrationality of these numbers was proved recently by other methods: on the
first plane by Calegari, Dimitrov and Tang, on the second by Q.~Tang and on the third by Lai. On the first plane the
best published bound was $24781$, due to Calegari, Dimitrov and Tang. On the second plane, as far as we know, no
irrationality measure was known. On the third plane the bound $66.3$ of Leibtag et al.\ is better than ours.

At special points of the planes the bounds are lower. We prove $\mu(L(2,\chi_{-3}))\le\MuChi$, and the bounds
$\MuThirdsU$, $\MuDipA$, $\MuDipB$ and $\MuDipC$ for $L(2,\chi_{-3})\pm\pi^2/9$, $\pm2\pi^2/27$, $\pm\pi^2/27$ and
$\pm\pi^2/18$. For completeness we also prove $\mu(\zeta(3))\le\MuZetaThree$ and $\mu(\pi^2)\le\MuHalvesU$,
which are weaker than the known bounds.

The construction also reaches numbers off the planes, many of which are differences of two values of the trigamma
function. It gives $\mu(G\pm5\pi^2/48)\le\MuLamU$, where $G$ is Catalan's constant, and bounds $\MuFifthsU$ and
$\MuSeventhsU$ for the numbers $\psi'(k/5)-\pi^2/6$ and $\psi'(k/7)-\pi^2/6$ with $k$ prime to the denominator. For
these numbers we know of no other proof of irrationality. The denominators are bounded prime by prime, and on each plane one table of local
bounds and one decay certificate serve every point. Nonvanishing at rational points follows from Hermite
interpolation in characteristic zero. The size of the determinants is bounded by Andr\'eief's identity and an energy
estimate. The proofs are formalized in Lean~4.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The results}
The \emph{irrationality exponent} $\mu(\xi)$ of a real number $\xi$ is the infimum of the real numbers $\mu$ such that
$|\xi-p/q|>q^{-\mu}$ for all integers $p$ and all sufficiently large integers $q$. It does not change when $\xi$ is multiplied by a nonzero rational number or translated by a rational
number. A finite bound for $\mu(\xi)$ is an irrationality measure for $\xi$, and it shows that $\xi$ is irrational.

Let $\chi_{-3}$ be the nontrivial Dirichlet character modulo $3$. We write
\[
 \Lt=L(2,\chi_{-3})=\sum_{n\ge0}\Bigl(\frac1{(3n+1)^2}-\frac1{(3n+2)^2}\Bigr)=0.78130\,24128\ldots
\]
Calegari, Dimitrov and Tang gave the first proof that $\Lt$ is irrational \cite{CDT2024}, and we call $\Lt$ the
Calegari--Dimitrov--Tang constant.

Our main results are uniform irrationality measures on three planes of numbers. One L\"owner structure, described
below, produces all three. The first plane is spanned by $\Lt$ and $\pi^2$ modulo $\Q$, the second by $\zeta(3)$ and
$\pi^2$, and the third by $\zeta(3)$ and $\pi^4$.

\begin{theorem}[first plane]\label{thm:plane1}
Let $a$ and $b$ be rational numbers, not both zero. Then $a\Lt+b\pi^2$ is irrational and
\[
 \mu(a\Lt+b\pi^2)\le\MuPlaneA .
\]
\end{theorem}

\begin{theorem}[second plane]\label{thm:plane2}
Let $a$ and $b$ be rational numbers, not both zero. Then $a\zeta(3)+b\pi^2$ is irrational and
\[
 \mu(a\zeta(3)+b\pi^2)\le\MuPlaneB .
\]
\end{theorem}

\begin{theorem}[third plane]\label{thm:plane3}
Let $a$ and $b$ be rational numbers, not both zero. Then $a\zeta(3)+b\pi^4$ is irrational and
\[
 \mu(a\zeta(3)+b\pi^4)\le\MuPlaneC .
\]
\end{theorem}

The irrationality of the numbers on these planes, that is, the linear independence of $1$ and the two spanning
numbers over $\Q$, was proved in the last two years by methods unrelated to ours. Calegari, Dimitrov and Tang proved
it for the first plane with an arithmetic holonomy bound \cite{CDT2024}. Q.~Tang proved it for the second plane in
Lean \cite{Tang26}. Lai proved it for the third plane with Fauzan's determinant method and the simultaneous
approximations of Zudilin and of Dauguet and Zudilin \cite{Lai2026}.

On two of the planes our measures are better than those known. On the first plane the best published bound was
$24781$, due to Calegari, Dimitrov and Tang \cite{CDT2025}. As far as we know, Theorem~\ref{thm:plane2} is the first
irrationality measure valid on the whole of it. On the third plane, Leibtag et al.\ \cite{LBKWSK26} proved
$\mu(a\zeta(3)+b\zeta(4))<66.3$, which is better than Theorem~\ref{thm:plane3}. The third plane is included because its
function has a pole of order three, and it shows that the structure handles such a pole.

At special points of the planes we prove better bounds. They do not follow from the plane theorems, and each has its
own proof. On the first plane we treat one point and four pairs of points. The point $\Lt$ uses its own construction
(Section~\ref{sec:chi3-quarter}). The points $\Lt\pm\pi^2/9$ use the construction of the off-plane results below
(Section~\ref{sec:proof}). The other three pairs use the functions of the plane with further arithmetic that holds
only at these points (\S\ref{ssec:levels}). The pair $\Lt\pm\pi^2/18$ also has its own geometry and decay
certificate.

\begin{theorem}[special points of the first plane]\label{thm:points1}
The following bounds hold.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\mu(\Lt)\le\MuChi$.
\item $\mu(\Lt\pm\frac{\pi^2}9)\le\MuThirdsU$.
\item $\mu(\Lt\pm\frac{2\pi^2}{27})\le\MuDipA$.
\item $\mu(\Lt\pm\frac{\pi^2}{27})\le\MuDipB$.
\item $\mu(\Lt\pm\frac{\pi^2}{18})\le\MuDipC$.
\end{enumerate}
\end{theorem}

At the two ends of the second plane we prove the following bounds
(\S\ref{ssec:zeta3} and Section~\ref{sec:proof}). We include them for completeness. They are weaker than the bounds
$\mu(\zeta(3))<5.4197$ and $\mu(\pi^2)<4.62675$ of Leibtag et al.\ \cite{LBKWSK26}.

\begin{theorem}[the ends of the second plane]\label{thm:ends}
$\mu(\zeta(3))\le\MuZetaThree$ and $\mu(\pi^2)\le\MuHalvesU$.
\end{theorem}

On the line $b=0$ Theorem~\ref{thm:plane3} follows from Theorem~\ref{thm:ends}.

\emph{The construction.} All these bounds come from one construction. Let $\psi$ be the digamma function, the
logarithmic derivative of Euler's gamma function. The approximations to a number $\xi$ are determinants of L\"owner
matrices \cite{Loewner34}, the matrices of divided differences, of a rational combination $F$ of the functions
$\psi(z+s)$, $\psi'(z+s)$ and $\psi''(z+s)$ with rational shifts $s$, at integer nodes. The number $\xi$ is $F'(0)$, up to a rational
factor. Section~\ref{sec:overview} explains the construction and why it gives measures.

\emph{The trigamma form.} The derivative $\psi'(s)=\sum_{n\ge0}(n+s)^{-2}$ is the trigamma function. When $F$ is a
difference of two digamma functions, $\xi$ is a difference of two trigamma values,
\[
 \Psi(s,t)=\psi'(s)-\psi'(t)\qquad(0<s<t\le1).
\]
The trigamma values with denominators $2$, $3$ and $6$ lie in the $\Q$-span of $1$, $\Lt$ and $\pi^2$:
\begin{gather*}
 \psi'(\tfrac13)=\tfrac{2\pi^2}3+\tfrac92\Lt,\qquad \psi'(\tfrac23)=\tfrac{2\pi^2}3-\tfrac92\Lt,\qquad
 \psi'(\tfrac16)=2\pi^2+\tfrac{45}2\Lt,\\
 \psi'(\tfrac56)=2\pi^2-\tfrac{45}2\Lt,\qquad \psi'(\tfrac12)=\tfrac{\pi^2}2,\qquad \psi'(1)=\tfrac{\pi^2}6 .
\end{gather*}
These follow from the reflection formula $\psi'(s)+\psi'(1-s)=\pi^2/\sin^2\pi s$ and from splitting the series for
$\Lt$ by residues modulo~$6$. So each difference $\Psi(s,t)$ of these values is a point of the first plane, and
Table~\ref{tab:main} gives the form of each special point. A general point of the first plane needs three digamma
terms, and $\zeta(3)$ and $\pi^4$ come from $\psi'$ and $\psi''$ themselves, so not every number here is a single
difference $\Psi(s,t)$.

The trigamma form also gives numbers off the planes. Let
\[
 G=L(2,\chi_{-4})=\sum_{n\ge0}\Bigl(\frac1{(4n+1)^2}-\frac1{(4n+3)^2}\Bigr)=0.91596\,55941\ldots
\]
be Catalan's constant. Then $\psi'(\frac14)=\pi^2+8G$ and $\psi'(\frac34)=\pi^2-8G$. For $q=5$ and $q=7$ there is no
single classical constant. The number $\psi'(\frac kq)$ is a combination of $\pi^2$ and the values $L(2,\chi)$ for the
Dirichlet characters $\chi$ modulo~$q$, by orthogonality of characters.

\begin{theorem}\label{thm:main}\label{thm:offplane}
The following bounds hold:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\mu(G\pm\frac{5\pi^2}{48})\le\MuLamU$.
\item $\mu(\psi'(\frac k5)-\frac{\pi^2}6)\le\MuFifthsU$ for $k=1,2,3,4$.
\item $\mu(\psi'(\frac k7)-\frac{\pi^2}6)\le\MuSeventhsU$ for $k=1,\dots,6$.
\end{enumerate}
\end{theorem}

Each bound $\mu(\xi)\le\mu_0$ is proved in the stronger form $|\xi-p/q|>q^{-\mu_0}$ for all integers $p$ and all
sufficiently large integers $q$. Table~\ref{tab:main} collects the results.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}l@{\hspace{2em}}l@{\hspace{2em}}r@{\hspace{2em}}l@{}}
\toprule
Number & Trigamma form & Bound on $\mu$ & Other bound\\
\midrule
$a\Lt+b\pi^2$ & & $\MuPlaneA$ & $24781$ \cite{CDT2025}\\
$a\zeta(3)+b\pi^2$ & & $\MuPlaneB$ & none\\
$a\zeta(3)+b\pi^4$ & & $\MuPlaneC$ & $66.3$ \cite{LBKWSK26}\\
\addlinespace
$\Lt$ & $\Psi(\frac13,\frac23)$ & $\MuChi$ & $24781$\\
$\Lt\pm\frac{\pi^2}{9}$ & $\Psi(\frac13,1)$,\; $\Psi(\frac23,1)$ & $\MuThirdsU$ & $24781$\\
$\Lt\pm\frac{2\pi^2}{27}$ & $\Psi(\frac16,\frac13)$,\; $\Psi(\frac23,\frac56)$ & $\MuDipA$ & $24781$\\
$\Lt\pm\frac{\pi^2}{27}$ & $\Psi(\frac13,\frac12)$,\; $\Psi(\frac12,\frac23)$ & $\MuDipB$ & $24781$\\
$\Lt\pm\frac{\pi^2}{18}$ & & $\MuDipC$ & $24781$\\
$\zeta(3)$ & & $\MuZetaThree$ & $5.4197$ \cite{LBKWSK26}\\
$\pi^2$ & $\Psi(\frac12,1)$ & $\MuHalvesU$ & $4.62675$ \cite{LBKWSK26}\\
\addlinespace
$G\pm\frac{5\pi^2}{48}$ & $\Psi(\frac14,1)$,\; $\Psi(\frac34,1)$ & $\MuLamU$ & none\\
$\psi'(\frac k5)-\frac{\pi^2}{6}$ & $\Psi(\frac k5,1)$ & $\MuFifthsU$ & none\\
$\psi'(\frac k7)-\frac{\pi^2}{6}$ & $\Psi(\frac k7,1)$ & $\MuSeventhsU$ & none\\
\bottomrule
\end{tabular}
\caption{The results of this paper. The trigamma form is a rational multiple of the number, where one exists. In the
plane rows $a$ and $b$ are rationals, not both zero. The last column gives the best bound from other work that we know.
``None'' means that we know of no irrationality measure. A bound of $1+10^4$ for the first plane follows from an unrefereed supplement to
\cite{LBKWSK26} (\S\ref{ssec:background}).}\label{tab:main}
\end{table}

Other named numbers on the first plane are covered by Theorem~\ref{thm:plane1}, with $\mu\le\MuPlaneA$ in place of
$24781$. Examples are $\psi'(\frac13)$, $\psi'(\frac23)$, $\psi'(\frac16)$ and $\psi'(\frac56)$, whose irrationality
Calegari, Dimitrov and Tang state explicitly \cite[Corollary~B]{CDT2024}. The Clausen value
$\mathrm{Cl}_2(\frac\pi3)=\frac{3\sqrt3}4\Lt$ and the Mahler measure $m(1+x+y)=\frac{3\sqrt3}{4\pi}\Lt$ are not on the
plane, and our results say nothing about them. Theorem~\ref{thm:plane2} says nothing about
$\zeta(3)/\pi^2$, which is not on the second plane. The nearest numbers that the method misses are
discussed in \S\ref{ssec:unreached}.

All the theorems above have been verified in the Lean~4 proof assistant, together with every theorem, proposition and
lemma used in their proofs. The formal proofs have no unproved steps and use only the standard axioms.
Section~\ref{sec:lean} describes them. The remarks and Section~\ref{sec:limits} discuss the method and are not part of
the formal proofs. The formalization is available at \FormalizationLink. The use of AI in this work is disclosed at the
end of the paper.

\subsection{Background}\label{ssec:background}
\emph{The constant $\Lt$ and the first plane.} Calegari, Dimitrov and Tang \cite{CDT2024} proved that $1$, $\pi^2$ and
$\Lt$ are linearly independent over $\Q$. Their proof applies a new arithmetic holonomy bound to a construction of
Zagier. They list the irrationality of $\psi'(\frac13)$, $\psi'(\frac23)$, $\psi'(\frac16)$ and $\psi'(\frac56)$ as a
corollary, and remark that $\psi'(\frac n6)$ is irrational for every $n$. In \cite{CDT2025} they made holonomy bounds
effective. Theorem~5.1 there gives $\mu(\Lt)\le24781$. The remark that follows it states that the same theorem and
proof hold for any $\Q$-linear combination of $\Lt$ and $\pi^2$. So $24781$ is the best published bound at every point
of the first plane. Theorem~\ref{thm:plane1} improves it to $\MuPlaneA$ everywhere, and Theorem~\ref{thm:points1}
improves it further at these special points. Leibtag et al.\ \cite{LBKWSK26} find numerically that Ap\'ery-like
approximations from conservative matrix fields have positive approximation exponents for $\Lt\pm\pi^2/9$. A supplement
to their paper uses one such field to give an Ap\'ery-style proof of the theorem of Calegari, Dimitrov and Tang. For
every point of the plane it proves an approximation exponent $\delta>10^{-4}$, and it certifies the comparison value
$0.000103\ldots$. With the bound $\mu\le1+1/\delta$ of their \S2 the proved exponent gives $\mu\le1+10^4$, a
consequence not stated there. The comparison value would give about $9.7\cdot10^3$. The
supplement is unrefereed and is not part of the arXiv version.

\emph{The values $\zeta(2)$, $\zeta(3)$ and the second plane.} Legendre proved that $\pi^2$ is irrational. Ap\'ery
proved that $\zeta(3)$ is irrational and gave a new proof for $\zeta(2)$ \cite{Apery79}, and Beukers gave his integral proofs \cite{Beukers79}. Rhin and Viola obtained
$\mu(\zeta(2))<5.441243$ and $\mu(\zeta(3))<5.513891$ with permutation groups of integrals \cite{RhinViola96,RhinViola01}.
Zudilin lowered the bound for $\zeta(2)$ to $5.095412$ \cite{Zudilin14}. Giraudin lowered the bounds to $5.0193784$ for
$\zeta(2)$ \cite{Giraudin26} and to $5.5138800$ for $\zeta(3)$ \cite{Giraudin26z3}. Leibtag, Barkan, Kalisch, Weinbaum,
Shalyt and Kaminer \cite{LBKWSK26} showed that the classical constructions are one-dimensional trajectories in
conservative matrix fields. By searching over other trajectories they obtained $\mu(\pi^2)<4.62675$ and
$\mu(\zeta(3))<5.4197$. They also proved the uniform bound $\mu(a\zeta(3)+b\zeta(4))<66.3$ on the plane spanned by
$\zeta(3)$ and $\pi^4$. This is the closest analogue of Theorem~\ref{thm:plane2}, and it is better than our
Theorem~\ref{thm:plane3} on the same plane.
The linear forms in $1$, $\zeta(2)$
and $\zeta(3)$ have a longer history. Dauguet and Zudilin \cite{DauguetZudilin14} bounded such forms from below when
the coefficients satisfy divisibility and size conditions. They noted that this does not give the linear independence of
$1$, $\zeta(2)$, $\zeta(3)$, which remained open. For a fixed number $a\zeta(3)+b\zeta(2)$ their theorem
gives no measure. In 2026 Q.~Tang \cite{Tang26} proved the linear independence in Lean. This proof is a formalization
with no accompanying written paper. Lai
\cite{Lai2026} then proved that $1$, $\zeta(3)$ and $\zeta(4)$ are linearly independent, and Leibtag et al.\ gave a
second proof with a uniform measure \cite{LBKWSK26}. As far as we know, no
irrationality measure valid on the whole plane of $\zeta(3)$ and $\pi^2$ was known before Theorem~\ref{thm:plane2}.

\emph{Catalan's constant.} In October 2026 OpenAI \cite{OpenAI2026} proved that $G$ is irrational and formalized the
proof in Lean. Sun's preprint \cite{Sun2026} had claimed a proof of the irrationality of $G$. Wachs \cite{Wachs2026}
reports that its main estimate is not justified. Finite irrationality exponents for $G$ were obtained after OpenAI's
proof by Jha \cite{Jha2026}, Carreira \cite{Carreira2026}, Bojnal \cite{Bojnal2026}, Xu \cite{Xu2026}, Davis \cite{Davis2026}, the MultiAgency agent swarm
\cite{MultiAgency2026} and the author
\cite{Litsey2026}. Carreira \cite{Carreira2026b} also records attempts to carry the determinant method to $\beta(4)$. For
the arithmetic of $G$ and related values before these results see
\cite{RivoalZudilin2003,Zudilin2003,Zudilin02Cheb,KrattRivoal08,KrattZudilin19} and the survey \cite{Zudilin19Survey}.
Eskandari, Murty and Nemoto \cite{EMN2025} construct a $2$-dimensional mixed motive over $\Q$ with period $G$. They use
it to obtain linear forms in $1$ and $G$. Eskandari \cite{Eskandari2026} improves the exponent of rational approximations
to $G$ of Rivoal--Zudilin type from $0.52$ to $0.62$. These are explicit approximations, not a lower bound for all
rationals. Our searches found no proof that $G-5\pi^2/48$ or $G+5\pi^2/48$ is irrational. This does not follow from the
irrationality of $G$, since it is not known whether $1$, $G$ and $\pi^2$ are linearly independent over $\Q$.

\emph{The numbers $\psi'(\frac k5)-\pi^2/6$ and $\psi'(\frac k7)-\pi^2/6$.} Our searches found no irrationality result for
them. Prellberg \cite{Prellberg26} proved that $\mathrm{Li}_2(1/5)$ is irrational, but that is a different number.

\emph{Recent results.} Since September 2026 a series of new results has appeared in this area. Several of them were
obtained with AI systems. OpenAI proved $\mu(\pi)=2$, with a Lean formalization \cite{OpenAIPi2026}. This improves the
bound $\mu(\pi)<7.101863$ of Bai \cite{Bai26}, which in turn lowered the bound $7.1033$ of Zeilberger and Zudilin
\cite{ZeilbergerZudilin20}. Liu, Jiang and Zhang proved $\mu(\log r)=2$
for every rational $r>0$ with $r\ne1$ \cite{LiuJiangZhang26}, improving the classical bound $\mu(\log2)<3.5746$ of
Marcovecchio \cite{Marcovecchio09}. Their result also covers nonzero rational combinations of such logarithms. Prellberg
\cite{Prellberg26} proved that $\mathrm{Li}_2(-1/4)$, $\mathrm{Li}_2(1/5)$ and $\mathrm{Li}_2(-1/3)$ are irrational. These
are three cases left open in \cite{CDT2024}. The proof uses the integrals of Rhin--Viola and Viola--Zudilin. Fauzan
proved that $\zeta(5)$ is irrational, using rationally normalized Hankel determinants \cite{Fauzan2026}. Fasten \cite{Fasten26}, Firsching \cite{Firsching26} and Romik \cite{Romik26}
verified the irrationality statement in Lean. Romik's formalization takes the prime number theorem as an axiom.

\emph{Determinant methods.} Irrationality proofs built on determinants of large size have a precedent in Zudilin's
determinantal criterion with Hankel determinants \cite{Zudilin}. The preprint of Liu, Jiang and Zhang on logarithms
\cite{LiuJiangZhang26} uses a separated-weight interpolation determinant. The arguments of Fauzan and Lai
\cite{Fauzan2026,Lai2026} use Hankel determinants. Brown \cite{Brown26} proposes a multivariate
transfinite-diameter test for Mellin-type integrals and applies it to $\pi^2$. The framework we use is OpenAI's
\cite{OpenAI2026}. In it the decay of the determinants is controlled by Cauchy determinants and Andr\'eief's identity,
and the denominators are controlled prime by prime. Our determinants are L\"owner matrices, that is, matrices of
divided differences. They are a matrix-valued analogue of Pad\'e and Hermite--Pad\'e approximation
\cite{NikishinSorokin91}. Formal proofs of irrationality results in Lean also include the irrationality of $\zeta(3)$ by
Liu, Zhang and Zhi \cite{LZZ25} and the linear independence of $1$, $\zeta(2)$ and $\zeta(3)$ by Q.~Tang
\cite{Tang26}.

\subsection{The companion paper}
Catalan's constant is also a difference of trigamma values, $G=\frac1{16}\Psi(\frac14,\frac34)$, and the construction
applies to this pair. For it, however, our bound for the denominators exceeds our bound for the decay, so we obtain no
measure for $G$. The companion paper \cite{Litsey2026} refines OpenAI's determinant instead and proves
$\mu(G)\le270$. Our computations for $(\frac14,\frac34)$ are not part of the formal proof.

\subsection{What a measure requires}
Let $P(x)$ be a polynomial with rational coefficients for which $P(\xi)$ is small. It is a member of a family of
polynomials indexed by a size $r$. Suppose that a rational number is very close to $\xi$. Three estimates turn this
into a lower bound for its distance to $\xi$.
\begin{enumerate}[label=(\roman*)]
\item \emph{Denominators.} The coefficients of $P$ have a common denominator of size $e^{(\Lambda+o(1))r^2}$.
\item \emph{Smallness on a neighbourhood.} $|P(x)|\le e^{-(D-o(1))r^2}$ for every $x$ with $|x-\xi|\le e^{-\rho r}$,
 not only at $\xi$.
\item \emph{Nonvanishing at the point.} $P$ does not vanish at the rational number for some member of the family whose
 size can be chosen in terms of its denominator.
\end{enumerate}
In OpenAI's argument for $G$ the size of the determinant is tied to a prime $p$, and nonvanishing is proved modulo $p$.
Here nonvanishing is proved in characteristic zero, so the size $r$ is free. A plane theorem needs more. A number
$a\Lt+b\pi^2$ is, up to a rational factor, the value $F'(0)$ for a combination $F$ of three digamma functions whose
weights depend on $(a,b)$. The three estimates must then hold with constants that do not depend on the weights. For
the second plane the function $F$ has a pole of order two, so the matrices are no longer Cauchy-like at every pole,
and both the arithmetic and the analysis need a new argument. For the third plane the pole has order three.

\subsection{New ideas}
The proofs rest on the following ideas. Section~\ref{sec:overview} explains the first five in more detail.
\begin{enumerate}[leftmargin=*]
\item \emph{L\"owner determinants of digamma combinations.} The approximations are determinants of L\"owner matrices,
 the matrices of divided differences, of a combination $F$ of $\psi(z+s)$, $\psi'(z+s)$ and $\psi''(z+s)$ at integer
 nodes. The rows and columns share a long block of nodes, which carries the variable. A further border of row nodes and
 column nodes alternates beyond it. The degree in the variable stays small, while the decay is that of a larger node
 set. This one structure gives all three planes. Only the function $F$ changes.
\item \emph{Denominators from local bounds.} For each prime we prove a list of upper bounds for the valuation of the
 common denominator. Each is an explicit integer expression in a few integers attached to the prime. Integrated
 against $\log p$, their minimum gives the denominator exponent, and checking it reduces to finitely many comparisons of
 rational numbers.
\item \emph{Local bounds that do not see the weights.} For integer weights the polar data at a prime $p$ depend only on
 the shifts. All our local bounds for the first plane read only these data. So one table of bounds serves every point of
 the plane. A prime dividing a weight can only lower the true valuation, and a weight zero removes a pole without
 changing the bounds.
\item \emph{A decay certificate uniform in the weights.} The energy inequalities behind the decay estimate contain no
 weight. The weights enter only through a constant factor in the external field, which costs $e^{O(r)}$. A weight
 zero only removes atoms. One trial measure on one contour therefore proves the decay for the whole first plane, and
 another one for the whole second plane.
\item \emph{Nonvanishing in characteristic zero.} A kernel vector of the matrix at a rational point gives a solution of a
 Hermite interpolation problem. A discrete Wronskian bounds the corank, because one pole of the increment of $F$ is
 isolated in its class modulo $\Z$. The bound depends only on the number of poles, counted with order.
\item \emph{Level returns and a gauge for the special points.} At a prime $p$, the partial sums of $F$ step by the
 residues at its poles. For special weights this level returns to an earlier value, and whole blocks of entries become
 $p$-integral. A row operation inside each residue class modulo $p$, by a $p$-integral multiple of a common row,
 gives some further rows the level of the return. This turns the rank of the reduction modulo $p$ into an assignment
 bound, and it gives the points of Theorem~\ref{thm:points1}(iii)--(v).
\item \emph{Elimination of complete periods for a double pole.} For the second plane the Schur complement of the
 L\"owner matrix over a union of complete periods modulo $p$ is again of L\"owner type, with generators that are
 constant on half-periods. This follows from the displacement identity of L\"owner matrices and from
 $\sum_{v\in\F_p^\times}v^{-1}=0$. A uniform pivot on complete double periods extends it to primes smaller than the border.
 The required nondegeneracy modulo $p$ is the Wronskian argument of item~5 in characteristic $p$.
\item \emph{Jets reduced to simple poles.} At a pole of order $w$ the Gram representation of the L\"owner matrix
 carries derivatives up to order $w-1$. The atom term is a nondegenerate symmetric bilinear form in the jets, and it
 splits into $w$ rank-one terms. These splittings, and Cauchy's estimate on small circles, bound every jet determinant
 by the Cauchy determinant of a fixed function with simple poles. The decay certificate of that function then applies.
\item \emph{Assignment bounds for a pole of any order.} For a single shift with a pole of order $h-1$, four explicit
 systems of potentials in Lemma~\ref{lem:trop} bound the denominators. They use no rank argument. Their minimum
 gives a denominator bound for the third plane. The elimination of the complete periods below the border, as in
 item~7, carries over to a pole of any order. It gives a fifth bound. When the border meets no multiple of $p$, this
 bound lies below the first one by two units for each border pair. We use all five bounds on the third plane.
\end{enumerate}
The constants of the proofs are listed in Table~\ref{tab:data}.

\subsection{Organization}
Section~\ref{sec:overview} explains the construction and the main ideas without technicalities, and states the general
deduction. Section~\ref{sec:construction} gives the construction. Sections~\ref{sec:content}, \ref{sec:nonvanishing}
and~\ref{sec:decay} prove the three estimates for differences of two digamma functions. They also prove nonvanishing and
decay for general combinations. Section~\ref{sec:plane1} proves Theorem~\ref{thm:plane1} and the special points of
Theorem~\ref{thm:points1}, and Section~\ref{sec:chi3-quarter} treats the point $\Lt$ itself. Section~\ref{sec:plane2}
proves Theorem~\ref{thm:plane2}, and Section~\ref{sec:plane3} proves Theorem~\ref{thm:plane3}. Section~\ref{sec:proof}
completes the proofs and gives the data.
Section~\ref{sec:limits} discusses the limits of the method and the nearest constants that it does not reach.
Section~\ref{sec:lean} describes the formalization. The
disclosure of AI use follows it.

\subsection{Notation and conventions}
We write $v_p$ for the $p$-adic valuation. For $P\in\Q[x]$, $\den P$ is the least positive integer whose product with
$P$ lies in $\Z[x]$. We write $[0,r)=\{0,1,\dots,r-1\}$.
For finite sets $X_0$, $Y_0$ of integers and a matrix $A$ indexed by integers, $A[X_0,Y_0]$ is the submatrix with rows
$X_0$ and columns $Y_0$. We write $\|y\|$ for the distance from a real number $y$ to $\Z$, and $\|m\|_p=p\|m/p\|$.
\section{Overview of the method}\label{sec:overview}

\subsection{L\"owner matrices of digamma differences}
Let $F$ be a function analytic near a finite set of distinct points. The \emph{L\"owner matrix} \cite{Loewner34} of $F$
is the matrix of divided differences indexed by the points:
\[
 \Lw_F[t,t']=\frac{F(t')-F(t)}{t'-t}\ (t\ne t'),\qquad \Lw_F[t,t]=F'(t).
\]
It is a Cauchy-like structured matrix. Hermite's formula gives
$\Lw_F=\frac1{2\pi i}\oint F(z)\,\upsilon(z)\upsilon(z)^{\top}dz$ with $\upsilon_t(z)=1/(z-t)$. A representation of $F$ as
a Stieltjes or contour integral therefore exhibits $\Lw_F$ as a Gram matrix of Cauchy kernels.

For a rational shift $0<s<1$ with denominator $q$ we take the digamma difference $F_s$. For the pair
$(\frac13,\frac23)$ we take a combination $F_\chi$ of three digamma functions. The nodes are integers. We put
\begin{equation}\label{eq:frames}
\begin{gathered}
 F_s(z)=\psi(z+1)-\psi(z+s),\qquad \omega=\tfrac1{q^2},\quad \xi_s=-\tfrac1{q^2}\Psi(s,1),\\
 F_{\chi}(z)=-\tfrac13\psi(z+\tfrac13)+\tfrac12\psi(z+\tfrac12)-\tfrac16\psi(z+1),\\
 \omega=-\tfrac16,\quad \xi_\chi=\tfrac1{36}\Psi(\tfrac13,\tfrac23).
\end{gathered}
\end{equation}
In each case $\xi=\omega\,F'(0)$. The differences $F(t')-F(t)$ and $F'(t)-F'(0)$ are rational for integers $t,t'\ge0$.
Let $R$ and $Q$ be finite sets of nonnegative integer nodes, which index the rows and the columns. Then
\begin{equation}\label{eq:shift}
 \omega\,\Lw_F[R,Q]=M[R,Q]+\xi\,\Id_{R,Q},\qquad \Id_{R,Q}[t,t']=\mathbf 1[t=t'],
\end{equation}
with an explicit symmetric function $M$ on $\Z_{\ge0}^2$ with rational values, given in \S\ref{sec:construction}.
Replacing $\xi$ by a variable $x$ gives the matrix polynomial $\Phi(x)=M[R,Q]+x\Id_{R,Q}$. Its determinant $P(x)$ has
rational coefficients and degree at most $|R\cap Q|$, and $P(\xi)=\det(\omega\,\Lw_F[R,Q])$.

Now let $p/q$ be a rational number, with $q\ge1$, such that $|\xi-p/q|$ is very small. Then $P(p/q)$ is very close
to $P(\xi)$, which is tiny. On the other hand $q^{|R\cap Q|}\den(P)\,P(p/q)$ is an integer. If it is not zero, we get a
contradiction as soon as
\[
 \underbrace{\log\den P}_{\text{denominators}}+|R\cap Q|\log q\ <\ \underbrace{-\log|P(p/q)|}_{\text{decay}} .
\]
Three estimates are therefore needed. The \emph{arithmetic estimate} is an upper bound for $\log\den P$. The
\emph{analytic estimate}, or decay, is an upper bound for $|P(x)|$ near $\xi$. The \emph{nonvanishing} is that of
$P(p/q)$ for some member of a family of determinants whose size can be chosen in terms of $q$. Each estimate is proved once, for every shift,
and the families differ only in a few parameters.

\subsection{Rectangular L\"owner matrices with an alternating border}
We take a long common block $C=[0,r)$, which carries the variable $x$, and add $m$ row nodes and $m$ column nodes that
alternate beyond it:
\[
 X'=\{r,r+2,\dots,r+2m-2\},\qquad Y'=\{r+1,r+3,\dots,r+2m-1\}.
\]
The rows are $R=C\sqcup X'$ and the columns are $Q=C\sqcup Y'$ (Figure~\ref{fig:geometry}). The determinant
$P(x)=\det\Phi(x)$ has degree at most $r$, since the variable occurs only on the diagonal of the common block. So the
factor $q^{\deg P}$ in the contradiction is that of $r$ nodes, while the matrix has size $r+m$ and its decay is that of
about $(1+c/2)r$ nodes, where $c=2m/r$ is the length of the border relative to $r$. The denominators grow too, but less,
because border rows and border columns never share a node. To guarantee nonvanishing we also use the principal minors
that delete a bounded number of common nodes. A larger $c$ raises $D$ and $\Lambda$ together, and we chose $c$
numerically to minimise $\rho/(D-\Lambda)$. Its value for each constant is given in Table~\ref{tab:data}.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{0.42cm}
\begin{picture}(20,13)(-6,-1)
 \put(0,0){\framebox(13,11){}}
 \put(8,0){\line(0,1){11}}
 \put(0,3){\line(1,0){13}}
 \multiput(0.5,10.5)(1,-1){8}{\makebox(0,0){$\scriptstyle x$}}
 \put(4,11.6){\makebox(0,0){$\scriptstyle 0,1,\dots,r-1$}}
 \put(10.5,11.6){\makebox(0,0){$\scriptstyle r+1,\,r+3,\,r+5$}}
 \put(-0.3,7){\makebox(0,0)[r]{$\scriptstyle 0,\dots,r-1$}}
 \put(-0.3,1.5){\makebox(0,0)[r]{$\scriptstyle r,\,r+2,\,r+4$}}
 \put(4,12.5){\makebox(0,0){$C$}}
 \put(10.5,12.5){\makebox(0,0){$Y'$}}
 \put(-4.8,7){\makebox(0,0)[r]{$C$}}
 \put(-4.8,1.5){\makebox(0,0)[r]{$X'$}}
 \put(4,1.5){\makebox(0,0){$M[X',C]$}}
 \put(10.5,7){\makebox(0,0){$M[C,Y']$}}
 \put(10.5,1.5){\makebox(0,0){$M[X',Y']$}}
\end{picture}
\caption{The geometry for $r=8$ and $m=3$. Rows are indexed by $C\sqcup X'$ and columns by $C\sqcup Y'$. The variable
$x$ occurs only on the diagonal of the common block. The border rows $X'=\{r,r+2,r+4\}$ and border columns
$Y'=\{r+1,r+3,r+5\}$ alternate and never meet the diagonal.}\label{fig:geometry}
\end{figure}

The interleaving of $X'$ and $Y'$ is essential. It keeps the two Cauchy determinants in Andr\'eief's formula comparable
(\S\ref{sec:decay}). It also gives the reduction of the matrix modulo a prime an alternating structure. Several of the
arithmetic bounds of \S\ref{sec:content} rest on this structure.

\subsection{Denominators from local bounds}
As in the work of Rhin and Viola \cite{RhinViola96,RhinViola01}, we bound the $p$-adic valuation of the common
denominator prime by prime and sum the bounds with the prime number theorem in arithmetic progressions. For $p\asymp r$
the valuation depends on $r$, $m$, $p$ and the first pole $k_p$, the least index $k_p\ge1$ at which the second digamma
term has a pole modulo $p$. One has $k_p=\kappa p+O(1)$ with $\kappa=j/q$, where the residue $j\equiv qs\,p^{-1}\pmod q$
is the \emph{root class} of $p$. The function $F_\chi$ has two first poles, and on each class of primes modulo $6$ both
are affine functions of one index of the same kind (Section~\ref{sec:chi3-quarter}).

The local bounds come from three sources: the valuations of the entries, the corank of the reduction modulo $p$, and
cancellations at second and third order in the Smith normal form. Each is an explicit piecewise linear expression in
$(r,m,p,k_p)$, valid in a range of $p/r$ described by linear inequalities. Replacing $(r,m,p,k_p)$ by
$(1,\alpha,\theta,\kappa\theta)$, with $\alpha=c/2$, turns it into a piecewise affine function of $\theta=p/r$, with an
explicitly bounded error. The \emph{denominator exponent} is
\[
 \Lambda=\frac1{\varphi(q)}\sum_j\int_0^\infty\mathcal P_j(\theta)\,d\theta,
\]
where $\mathcal P_j$ is the minimum of these functions for the root class $j$. A table of affine pieces above
$\mathcal P_j$ certifies $\Lambda$ by finitely many comparisons of rational numbers (Theorem~\ref{thm:content}). The
bounds depend on the shift only through the root class, so one table serves every shift with denominator $q$, and the
numbers $\Psi(s,1)$ for these shifts receive the same exponent.

\subsection{Primes smaller than the border}
For $p\le2m$ some residue classes modulo $p$ contain two border nodes, a row $t$ and a column $t+p$. The bounds above
are not sharp for these primes. Each such pair gives a pivot that is a $p$-adic unit, because the interval $(t,t+p]$
contains one pole of each digamma term and their contributions cannot cancel. Eliminating these pivots leaves a matrix
of the same shape with a border of $d=\|m\|_p$ rows and columns. To this smaller matrix we apply the separation
argument used for large primes, at third order. Two identities for bordered inverses show that the elimination does not
disturb the second-order terms (Lemma~\ref{lem:bordered}). A rational interpolation problem of type $(n,n)$ shows that
the remaining border nodes stay separated (Lemma~\ref{lem:harmonic}).

\subsection{Nonvanishing}
Let $x_0$ be a rational point. The kernel of $\Phi(x_0)$ is identified with a space of pairs of polynomials that satisfy
Hermite interpolation conditions at the nodes. Two such pairs have vanishing cross product, by a count of degrees and
zeros. A pair of low degree would give a rational antidifference of the increment of $F$. No such
antidifference exists, because a pole of the increment is isolated in its class modulo $\Z$. This bounds the corank of
$\Phi(x_0)$ by half the number of poles of $F$ in a period, counted with order. A principal restriction that
deletes at most that many common nodes is then nonsingular. This is Theorem~\ref{thm:nvframe}. No prime enters, so
the size $r$ can be chosen freely in terms of $q$.

\subsection{Decay}
Moving Hermite's contour to a polygonal path $\Gamma$ in the left half-plane writes $\omega\,\Lw_F[R,Q]$ as a Gram matrix
$\int\upsilon_t\upsilon_{t'}\,d\Omega$. Here $\Omega$ is a complex measure. It has signed atoms at poles of $F$ and an
exponentially small density on $\Gamma$. Andr\'eief's identity with two families of functions, one for the rows and one
for the columns, gives
\[
 |\det\Lw_F[R,Q]|\le\frac1{n_*!}\int\bigl|\mathsf C_R(z)\bigr|\,\bigl|\mathsf C_Q(z)\bigr|\prod_{i=1}^{n_*}d|\Omega|(z_i),
\]
where $n_*$ is the size of the matrix and $\mathsf C_R$, $\mathsf C_Q$ are Cauchy determinants. Taking logarithms turns
the integrand into a discrete logarithmic energy. The free points $z_i$ interact with the nodes in an external field.

We bound this energy from below by comparing it with a \emph{trial measure} $\sigma$, a density that is polynomial on
each of finitely many segments. The comparison uses the conditional positive definiteness of the logarithmic kernel.
What is left is a lower bound for one explicit function $\Upsilon$ on the contour, on the segment carrying the atoms and
on the interval of the nodes. We prove it on a finite cover of these sets by cells, each checked in exact rational
arithmetic. One theorem, Theorem~\ref{thm:decay}, gives the decay for every geometry parameter $c\le1$ and every
function $F$ whose poles are separated from the contour. Each family then supplies only $\sigma$, the polygon and the
cover.

\subsection{The deduction}
Write $\eta=D-\Lambda$, where $D$ is the \emph{decay rate}, and let $\rho$ be the \emph{neighbourhood exponent} of the
decay estimate: the decay holds at every point within $e^{-\rho r}$ of $\xi$. Section~\ref{sec:proof} combines the
three estimates into
\[
 \mu(\xi)\le\frac\rho\eta=\frac\rho{D-\Lambda}.
\]
The companion paper \cite{Litsey2026} has the same bound multiplied by the degree of the determinant per unit of
scale, which is one here.

\subsection{Formal verification}
Every step is formalized in Lean~4 with Mathlib \cite{Lean4,Mathlib}. This includes the local arithmetic bounds and the
conditions on the tables for $\Lambda$, and the interpolation argument for nonvanishing. It also includes the contour
representation, the cell checks of the decay estimate, and the prime number theorem in arithmetic progressions. The
formal proofs share one core, which
contains rectangular determinants, Gauss valuations, the local bounds, the tables for $\Lambda$, the selection in
characteristic zero, the decay theorem and the deduction. A family supplies its function $F$, its geometry parameter and
its numerical tables. The written proofs below are at the level of a research article. For long computations we point
to the formal proof, which is the basis for the correctness of our theorems.

\section{The construction}\label{sec:construction}

\subsection{The entries of $M$}
Let $0<s<1$ be rational with denominator $q$. Put $q_s=q(1-s)$, so that $k-1+s=(qk-q_s)/q$. For the function $F_s$ of
\eqref{eq:frames}, the rational matrix $M$ of \eqref{eq:shift} is as follows. Here $0\le t<t'$ are integers, and
$M[t',t]=M[t,t']$.
\begin{align*}
 M[t,t']&=\frac1{q^2(t'-t)}\sum_{k=t+1}^{t'}\Bigl(\frac1k-\frac q{qk-q_s}\Bigr),\\
 M[t,t]&=-\frac1{q^2}\sum_{k=1}^{t}\Bigl(\frac1{k^2}-\frac{q^2}{(qk-q_s)^2}\Bigr).
\end{align*}
For $s=\frac34$ this is $M[t,t']=-\frac1{t'-t}\sum_{k=t+1}^{t'}\frac1{16k(4k-1)}$. For the function $F_\chi$,
\[
 M[t,t']=\frac1{6(t'-t)}\sum_{k=t+1}^{t'}g(k),\qquad M[t,t]=\frac16\sum_{k=1}^{t}g'(k),
\]
with $g(k)=\frac1{3k-2}-\frac1{2k-1}+\frac1{6k}$. Then
$-\frac16g'(k)=\frac1{2(3k-2)^2}-\frac1{3(2k-1)^2}+\frac1{36k^2}$.

We write each function as $F=\sum_{\varsigma\in\mathcal T}w_\varsigma\psi(z+\varsigma)$, where $\mathcal T$ is the set of
shifts of $F$ and $\sum_\varsigma w_\varsigma=0$. For $F_s$, $\mathcal T=\{1,s\}$ with $w_1=1$ and $w_s=-1$. For
$F_\chi$, $\mathcal T=\{\frac13,\frac12,1\}$. The number $|\mathcal T|$ of digamma terms is $2$ for $F_s$ and $3$ for
$F_\chi$.

\begin{lemma}\label{lem:loewner}
For each function of \eqref{eq:frames}, $\omega\,\Lw_F[R,Q]=M[R,Q]+\xi\Id_{R,Q}$ for all finite sets
$R,Q\subset\Z_{\ge0}$, with $\omega$ and $\xi$ as in \eqref{eq:frames}.
\end{lemma}
\begin{proof}
From $\psi(w+1)-\psi(w)=1/w$ one gets $F_s(k)-F_s(k-1)=\frac1k-\frac1{k-1+s}=\frac1k-\frac q{qk-q_s}$. Telescoping gives the
off-diagonal entries. In the same way $\psi'(w+1)-\psi'(w)=-1/w^2$ gives $F_s'(t)-F_s'(0)$. Finally
$\omega F_s'(0)=q^{-2}(\psi'(1)-\psi'(s))=-q^{-2}\Psi(s,1)=\xi_s$. For $F_\chi$ the entries are computed in the same way.
For the value at $0$, the multiplication formula $\sum_{i<n}\psi'(z+\frac in)=n^2\psi'(nz)$ gives
$\psi'(\frac12)=3\psi'(1)$ and $\psi'(\frac13)+\psi'(\frac23)=8\psi'(1)$. Hence
$F_\chi'(0)=-\frac13\psi'(\frac13)+\frac12\psi'(\frac12)-\frac16\psi'(1)=-\frac16\Psi(\frac13,\frac23)$, and
$-\frac16F_\chi'(0)=\frac1{36}\Psi(\frac13,\frac23)=\xi_\chi$.
\end{proof}

\subsection{Combinations with several terms}\label{ssec:frames}
The planes need combinations with more than two terms. The second plane needs the trigamma function itself, and the
third plane needs its derivative $\psi''$. We call a \emph{frame} a function
\[
 F(z)=\sum_{s\in S}\bigl(w_s\psi(z+s)+w'_s\psi'(z+s)+w''_s\psi''(z+s)\bigr),
\]
where $S\subset\Q\cap(0,1]$ is a finite set of shifts, the weights $w_s,w'_s,w''_s$ are rational, not all zero, and
$\sum_sw_s=0$. The \emph{order} of a shift is $3$ if $w''_s\ne0$, $2$ if $w''_s=0\ne w'_s$, $1$ if
$w''_s=w'_s=0\ne w_s$, and $0$ if all three weights vanish. A shift of order $0$ carries no pole of $F$. We keep such shifts in $S$, because the planes are
families of frames on a fixed set of shifts, and some members of a family have a weight zero. We write $d$ for the sum
of the orders, the number of poles of $F$ in a period counted with order. The balance $\sum_sw_s=0$ gives
$F(z)=O(1/|z|)$ in the right half-plane. Put $\xi=F'(0)$ and
\[
 \delta(z)=F(z+1)-F(z)=\sum_{s\in S}\Bigl(\frac{w_s}{z+s}-\frac{w'_s}{(z+s)^2}+\frac{2w''_s}{(z+s)^3}\Bigr),
\]
and put $f_t=\sum_{k<t}\delta(k)$ and $e_t=-\sum_{k<t}\delta'(k)$.
Then $f_t=F(t)-F(0)$ and $F'(t)=\xi-e_t$ for integers $t\ge0$. So the L\"owner matrix of $F$ at nonnegative integer
nodes is $\Lw_F=M+\xi\Id$, with $M[t,t']=(f_{t'}-f_t)/(t'-t)$ for $t\ne t'$ and $M[t,t]=-e_t$. The function $F_s$ of
\eqref{eq:frames} is the frame with $S=\{s,1\}$, $w_1=1$, $w_s=-1$, multiplied by $\omega$. The geometries, the members
$P_{r,I}$ and Lemma~\ref{lem:integrality} below apply to every frame without change.

\emph{The frames of the first plane.} Let $S^+=\{\frac13,\frac12,1\}$ and $S^-=\{\frac23,\frac12,1\}$, and write $s_\pm$
for the first shift. For an integer vector $\vec w=(w_\pm,w_{1/2},w_1)$, not zero, with $w_\pm+w_{1/2}+w_1=0$ put
\[
 F^\pm_{\vec w}(z)=w_\pm\psi(z+s_\pm)+w_{1/2}\psi(z+\tfrac12)+w_1\psi(z+1).
\]
Here $w_\pm$ is the weight of the shift $s_\pm$. These are the \emph{frames on $S^\pm$}. We also write them by their
weight vectors, as in ``the frame $(2,-1,-1)$''. All shifts have order at most $1$, so $d\le3$, with $d=3$ when
$w_\pm w_{1/2}w_1\ne0$. The function $F_\chi$ of \eqref{eq:frames} is $-\frac16F^+_{(2,-3,1)}$.

\begin{lemma}\label{lem:planeconst}
For $F^\pm_{\vec w}$ one has $\xi=\pm\frac{9w_\pm}2\Lt+(\frac{w_\pm}2+\frac{w_{1/2}}3)\pi^2$. If $w_\pm\ne0$ and
$\tau=(3w_\pm+2w_{1/2})/(27w_\pm)$, this is $\xi=\frac{9w_+}2(\Lt+\tau\pi^2)$ on $S^+$ and
$\xi=-\frac{9w_-}2(\Lt-\tau\pi^2)$ on $S^-$. For all rationals $a$ and $b$, not both zero, there is a frame on $S^+$
or on $S^-$ whose number $\xi$ is a nonzero rational multiple of $a\Lt+b\pi^2$.
\end{lemma}
\begin{proof}
On $S^+$, $\xi=w_+\psi'(\frac13)+w_{1/2}\psi'(\frac12)+w_1\psi'(1)$. Insert the values of \S\ref{sec:intro} and
$w_1=-w_+-w_{1/2}$. The coefficient of $\Lt$ is $\frac{9w_+}2$ and that of $\pi^2$ is
$\frac{2w_+}3+\frac{w_{1/2}}2-\frac{w_++w_{1/2}}6=\frac{w_+}2+\frac{w_{1/2}}3$. On $S^-$ the sign of $\Lt$ changes. If
$a=0$, the frame $F^+_{(0,3,-3)}$ has $\xi=\pi^2$. Its shift $\frac13$ has weight zero. If $a\ne0$, write $b/a=k/n$ with
integers $k$ and $n\ge1$, and let $w_+=2n$, $w_{1/2}=27k-3n$ and $w_1=-w_+-w_{1/2}$. Then $\tau=b/a$. Here $w_+\ne0$, $w_{1/2}=0$ only
for $b/a=\frac19$, and $w_1=0$ only for $b/a=\frac1{27}$. For these two values we use $S^-$ with the frames $(1,-3,2)$
and $(1,-2,1)$, for which $\tau=-\frac19$ and $\tau=-\frac1{27}$.
\end{proof}

\emph{The frames of the second plane.} For integers $\gamma_2$ and $\gamma_1$, not both zero, put
\[
 F^{(2)}_{\gamma_2,\gamma_1}(z)=\gamma_2\,\psi'(z+1)+\gamma_1\bigl(\psi(z+1)-\psi(z+\tfrac12)\bigr).
\]
The shift $1$ has order $2$ if $\gamma_2\ne0$ and order $1$ if $\gamma_2=0$. The shift $\frac12$ has order $1$ if
$\gamma_1\ne0$ and order $0$ if $\gamma_1=0$. So $d=3$ for $\gamma_1\gamma_2\ne0$ and $d=2$ otherwise. Since
$\psi''(1)=-2\zeta(3)$ and $\psi'(1)-\psi'(\frac12)=-\frac{\pi^2}3$,
\[
 \xi=-2\gamma_2\,\zeta(3)-\frac{\gamma_1}3\pi^2 .
\]
Given rationals $a$ and $b$, not both zero, choose a rational $\lambda\ne0$ for which $\gamma_2=\lambda a$ and
$\gamma_1=6\lambda b$ are integers. Then $\xi=-2\lambda(a\zeta(3)+b\pi^2)$, and $\gamma_1\ne0$ exactly when
$b\ne0$. The frame $F^{(2)}_{1,0}=\psi'(z+1)$ gives $\zeta(3)$. Its increment is $\delta(k)=-(k+1)^{-2}$, so
$M[t,t']=-(t'-t)^{-1}\sum_{k=t+1}^{t'}k^{-2}$ and $M[t,t]=\sum_{k\le t}2k^{-3}$.

\emph{The frames of the third plane.} For rationals $\gamma_2$ and $\gamma_3$ with $\gamma_3\ne0$ put
\[
 F^{(3)}_{\gamma_2,\gamma_3}(z)=\gamma_2\,\psi'(z+1)+\gamma_3\,\psi''(z+1).
\]
It has the single shift $1$, of order $3$, so $d=3$. Its increment is
$\delta(k-1)=-\gamma_2k^{-2}+2\gamma_3k^{-3}$ for $k\ge1$. Since $\psi''(1)=-2\zeta(3)$ and
$\psi'''(1)=6\zeta(4)=\frac{\pi^4}{15}$,
\[
 \xi=-2\gamma_2\,\zeta(3)+\frac{\gamma_3}{15}\pi^4 .
\]
Given rationals $a$ and $b$ with $b\ne0$, the choice $\gamma_2=-\frac a2$ and $\gamma_3=15b$ gives
$\xi=a\zeta(3)+b\pi^4$. The line $b=0$ is the multiples of $\zeta(3)$, which the second plane already contains.

Since $\mu$ is invariant under rational affine maps, the theorems of the introduction are statements about the
numbers $\xi$ of these frames and of \eqref{eq:frames}.

\subsection{Geometries}
\begin{definition}\label{def:geometry}
Let $r,m\ge0$. The \emph{geometry} $\mathcal G(r,m)$ consists of the common nodes $C=[0,r)$, the row nodes
$X'=\{r+2i:0\le i<m\}$ and the column nodes $Y'=\{r+2i+1:0\le i<m\}$. Rows are indexed by $R=C\sqcup X'$ and columns by
$Q=C\sqcup Y'$. Let $I\subseteq C$ be a set of deleted common nodes. The matrix
\[
 \Phi_{\mathcal G,I}(x)=\bigl(M[t,t']+x\,\mathbf 1[t=t'\in C\setminus I]\bigr)_{t\in R\setminus I,\ t'\in Q\setminus I}
\]
is square of size $|C\setminus I|+m$. Put $P_{\mathcal G,I}(x)=\det\Phi_{\mathcal G,I}(x)\in\Q[x]$. We write
$\Phi_{\mathcal G}$ and $P_{\mathcal G}$ when $I=\emptyset$, and we write $\bar N=r+2m$ for the number of nodes.
\end{definition}

By Lemma~\ref{lem:loewner}, $\Phi_{\mathcal G}(\xi+h)=\omega\,\Lw_F[R,Q]+h\Id_{R,Q}$ for real $h$. The geometry with
$m=0$ is the square L\"owner matrix of size $r$.

\begin{definition}\label{def:altgeom}
Let $0<c\le1$ and $\alpha=c/2$. The \emph{alternating geometry} of parameter $c$ at an even scale $r$ is
$\mathcal G(r,m(r))$ with $m(r)=\lceil\alpha r-\frac12\rceil$. Then $|m(r)-\alpha r|\le\frac12$, and the border
$[r,r+2m)$ has length $cr+O(1)$. For a depth $K\ge0$, its \emph{members} are the matrices
$\Phi_{r,I}=\Phi_{\mathcal G,I}$ with $|I|\le K$. We put $P_{r,I}=\det\Phi_{r,I}$.
\end{definition}

For the functions $F_s$ we use $c=\frac3{10},\frac15,\frac3{10},\frac29,\frac16$ when $s$ has denominator
$2,4,3,5,7$. For the frames of the first plane we use $c=\frac16$, except $c=\frac14$ for the points
$\Lt\pm\frac{\pi^2}{18}$. For the frames of the second plane we use $c=\frac6{41}$, for $\zeta(3)$ $c=\frac3{10}$, and for
the frames of the third plane $c=\frac{13}{100}$. For $F_\chi$ we use
$c=\frac12$, as explained in Section~\ref{sec:chi3-quarter}. All $o(1)$ terms below are uniform over the members as
$r\to\infty$.

\begin{lemma}[integrality]\label{lem:integrality}
$P_{\mathcal G,I}$ has degree at most $|C\setminus I|$. If $p$ and $q\ge1$ are integers with
$P_{\mathcal G,I}(p/q)\ne0$, then $|\den(P_{\mathcal G,I})\,P_{\mathcal G,I}(p/q)|\ge q^{-|C\setminus I|}$.
\end{lemma}
\begin{proof}
The variable occurs only in the $|C\setminus I|$ diagonal entries indexed by $C\setminus I$. So each Leibniz term has
degree at most $|C\setminus I|$. Then $q^{|C\setminus I|}\den(P_{\mathcal G,I})\,P_{\mathcal G,I}(p/q)$ is a nonzero
integer.
\end{proof}

\emph{Example.} Take $s=\frac34$, $r=2$ and $m=1$, so that $C=\{0,1\}$, $X'=\{2\}$ and $Y'=\{3\}$. Then
\[
 \Phi_{\mathcal G}(x)=\begin{pmatrix}
 x & -\frac1{48} & -\frac{67}{7392}\\[2pt]
 -\frac1{48} & x+\frac7{144} & -\frac{47}{14784}\\[2pt]
 -\frac{17}{1344} & -\frac1{224} & -\frac1{528}
 \end{pmatrix}
\]
and
\[
 P_{\mathcal G}(x)=-\frac{x^2}{528}-\frac{823\,x}{3725568}-\frac{239}{37158912}.
\]
The variable occurs only at the common nodes $0$ and $1$, so the degree is $|C|=2$ although the matrix has size $3$. When $M[X',Y']$ is invertible, a Schur complement shows that $P_{\mathcal G}$
is, up to a constant factor, the characteristic polynomial of a rational matrix of size $|C|$, as in the square case.
We do not use this factorisation.

\section{Arithmetic: the denominators}\label{sec:content}

In this section we bound the common denominator of the coefficients of the members $P_{r,I}$ for the functions $F_s$.
The method is that of Rhin and Viola \cite{RhinViola96,RhinViola01}: the $p$-adic valuation of the denominator is bounded
prime by prime, and the bounds are summed against $\log p$ with the prime number theorem in arithmetic progressions.
What is new is the form of the local bounds. Each is an explicit integer expression in four integers attached to the
prime, and their minimum, integrated, gives the denominator exponent.

The local bounds come from four mechanisms, of increasing depth.
\begin{enumerate}[label=(\alph*)]
\item \emph{Valuations of the entries.} The assignment bounds (T1)--(T5) of \S\ref{sssec:trop} use only the
 valuations of single entries and LP duality.
\item \emph{Corank modulo $p$.} The bounds (LP1), (LP2) and (R) of \S\S\ref{sssec:lp} and~\ref{sssec:rank} compute the
 corank of the reduction of a rescaled matrix.
\item \emph{Second order.} The bounds (W) and (S) of \S\S\ref{sssec:window} and~\ref{ssec:sep} use the pairing of kernel
 vectors modulo $p^2$ (\S\ref{ssec:second}).
\item \emph{Third order.} The bounds (U$_n$) of \S\ref{sssec:wrap} treat the primes smaller than the border.
\end{enumerate}
Comparing the local bounds with a table of affine pieces is a finite computation with rational numbers, and
Theorem~\ref{thm:content} turns an admissible table into the arithmetic estimate. Section~\ref{sec:chi3-quarter} treats the
function $F_\chi$.

\subsection{The root class of a prime}
Fix the function $F_s$, with $s$ of denominator $q$, and the alternating geometry of parameter $c=2\alpha$.
Let $p>q$ be a prime. The indices $k\ge1$ at which the entries of $M$ acquire a denominator divisible by $p$ are the
multiples of $p$ and the solutions of $qk\equiv q_s\pmod p$. Let $k_p$ be the least of the latter. Then
\[
 qk_p=jp+q_s,\qquad 0<j<q,\qquad j\equiv qs\,p^{-1}\pmod q .
\]
We call $j$ the \emph{root class} of $p$ and put $\kappa=\kappa_j=j/q$. Then $k_p-\kappa p=q_s/q\in[\frac1q,1-\frac1q]$. So
the first pole is at distance less than one from $\kappa p$, uniformly in $s$. Throughout we assume $q(r+2m)<p^2$. Then
every pole below $\bar N$ is simple, and only the first power of $p$ matters. The primes with $p^2\le q(r+2m)$ and the prime
powers contribute $O(r^{3/2}\log r)$ in total.

\subsection{Gauss valuations, the assignment bound and the rank of the reduction}
Fix a prime $p$. Let $\cO\subset\Q(x)$ be the localisation of $\Z_{(p)}[x]$ at the prime ideal $(p)$. It is a discrete
valuation ring with uniformiser $p$ and residue field $\F_p(x)$. Its valuation $v$, restricted to $\Q[x]$, is the
\emph{Gauss valuation} $v(f)=\min_k v_p(f_k)$ for $f=\sum f_kx^k$. By Gauss's lemma $v(fg)=v(f)+v(g)$, and
$v_p(\den f)=\max(0,-v(f))$. For a member we write $e_p(r,I)=v_p(\den P_{r,I})$.

\begin{lemma}[assignment bound and LP duality]\label{lem:trop}
Let $A$ be a square matrix over $\Q[x]$ with rows $X_0$ and columns $Y_0$. Let $W_{tt'}=\max(0,-v(A_{tt'}))$. The weight
of a perfect matching $\sigma\colon X_0\to Y_0$ is $\sum_tW_{t\sigma(t)}$. Then $v(\det A)$ is at least minus the
largest weight of a perfect matching. If real numbers $u_t$, $u'_{t'}$ satisfy $W_{tt'}\le u_t+u'_{t'}$ for all
$t\in X_0$ and $t'\in Y_0$, then every perfect matching has weight at most $\sum_tu_t+\sum_{t'}u'_{t'}$.
\end{lemma}
\begin{proof}
Each Leibniz term is a product of entries along a perfect matching. So its valuation is at least minus the weight of the
matching. The valuation of a sum is at least the minimum of the valuations of its terms. The second statement is weak
LP duality for the assignment problem. The weight of a perfect matching is at most $\sum_tu_t+\sum_{t'}u'_{t'}$.
\end{proof}

\begin{lemma}[rank of the reduction]\label{lem:rank}
Let $(u,u')$ be integer potentials with $W_{tt'}\le u_t+u'_{t'}$ for the matrix $\Phi_{r,I}$ at $p$. Then $\widetilde\Phi=\operatorname{diag}(p^{u})\,\Phi_{r,I}\,
\operatorname{diag}(p^{u'})$ has entries in $\cO$, and
\[
 e_p(r,I)\le\Bigl(\sum_tu_t+\sum_{t'}u'_{t'}-\corank_{\F_p(x)}(\widetilde\Phi\bmod p)\Bigr)_+.
\]
\end{lemma}
\begin{proof}
We have $v(\det\Phi_{r,I})=-\sum_tu_t-\sum_{t'}u'_{t'}+v(\det\widetilde\Phi)$. Over the discrete valuation ring $\cO$ the Smith normal form
shows $v(\det\widetilde\Phi)\ge\corank(\widetilde\Phi\bmod p)$.
Taking $\max(0,-v(\det\Phi_{r,I}))$ gives the claim.
\end{proof}

\subsection{Second-order information}\label{ssec:second}
The rank bounds below use a refinement of Lemma~\ref{lem:rank} at second order. Suppose that, after a unimodular change
of rows and columns over $\cO$, the first $n_1$ rows and the first $n_2$ columns of $\widetilde\Phi$ are divisible by
$p$. Suppose also that the $n_1\times n_2$ block where they meet is divisible by $p^2$. Dividing the first $n_1$ rows by
$p$ leaves the first $n_2$ columns divisible by $p$. So
\begin{equation}\label{eq:corner}
 v(\det\widetilde\Phi)\ge n_1+n_2 .
\end{equation}

The vectors that produce such rows and columns are kernel vectors of the reduction of $\widetilde\Phi$ on single residue
classes. The condition on the corner is a statement about their pairing at first order, which we now describe. Let
$\widetilde\Phi=p^2\Phi_{r,I}$, so that all potentials equal $1$. Since $q(r+2m)<p^2$, two distinct nodes $t\ne t'$ have
$v_p(t'-t)\ge1$ only if $t\equiv t'\pmod p$, and then $v_p(t'-t)=1$. Hence $\widetilde\Phi$ has entries in $\cO$. Its
reduction is block diagonal over the residue classes modulo $p$, which we call the \emph{fibres}. For nodes $t$, $t'$
in distinct fibres,
\begin{equation}\label{eq:firstorder}
 \widetilde\Phi_{tt'}\equiv\frac{p\,(V(t')-V(t))}{t'-t}\pmod{p^2}.
\end{equation}
Here $V(t)\in\F_p$ is the residue of $p$ times the partial sum $\sum_{k\le t}(\frac1k-\frac q{qk-q_s})$, up to the
normalising factor $q^{-2}$. The function $V$ is a step function of $t$ which jumps only at the poles $t\equiv0$ and
$t\equiv k_p$. Since $t'-t$ is prime to $p$, only its residue matters in \eqref{eq:firstorder}.

For a vector $\mathbf y$ indexed by nodes, its \emph{moment pair} is
\[
 \hat{\mathbf y}=\Bigl(\sum_ty_t,\ \sum_ty_tV(t)\Bigr).
\]

\begin{lemma}[pairing]\label{lem:pairing}
Let $\mathbf y$ be supported on the rows of one fibre and $\mathbf y'$ on the columns of a different fibre. Let $t$ and
$t'$ be nodes of the first and of the second fibre. Then
\[
 \mathbf y^{\top}\widetilde\Phi\,\mathbf y'\equiv\frac p{t'-t}\,
 \det\begin{pmatrix}\hat{\mathbf y}\\ \hat{\mathbf y}'\end{pmatrix}\pmod{p^2}.
\]
In particular the pairing vanishes modulo $p^2$ whenever the moment pairs of $\mathbf y$ and $\mathbf y'$ are
proportional.
\end{lemma}
\begin{proof}
Expand $\mathbf y^{\top}\widetilde\Phi\,\mathbf y'$ with \eqref{eq:firstorder}.
\end{proof}

The moment pairs are never both zero. This follows from the displacement structure of L\"owner matrices.

\begin{lemma}[moment lemma]\label{lem:moment}
Let $A$ be a matrix with rows indexed by a set $X_0$ of distinct integers and columns by a set $Y_0$, with
$|X_0|=|Y_0|+1$. Suppose that its off-diagonal entries are $A(t,t')=(\mathcal L(t')-\mathcal L(t))/(t'-t)$ for some
function $\mathcal L$, and that its diagonal entries, on $X_0\cap Y_0$, are arbitrary. Then $A$ has a nonzero left kernel
vector $\mathbf y$ with $(\sum_ty_t,\sum_ty_t\mathcal L(t))\ne(0,0)$.
\end{lemma}
\begin{proof}
Write $\operatorname{diag}(X_0)$ and $\operatorname{diag}(Y_0)$ for the diagonal matrices of the indices. Then
$\operatorname{diag}(X_0)A-A\operatorname{diag}(Y_0)=\mathcal L_{X_0}\mathbf 1^{\top}-\mathbf 1\mathcal L_{Y_0}^{\top}$,
because the diagonal entries cancel on common indices. The left kernel $\mathcal V$ of $A$ is nonzero. Suppose that
every $\mathbf y\in\mathcal V$ had zero moment pair. Multiplying on the left by $\mathbf y^{\top}$ would give
$\mathbf y^{\top}\operatorname{diag}(X_0)A=0$. So $\operatorname{diag}(X_0)$ would preserve $\mathcal V$. As this matrix
is diagonal with distinct entries, $\mathcal V$ would contain a standard basis vector. That vector is supported on one
index $t$, and its moment pair is $(1,\mathcal L(t))\ne(0,0)$. This is a contradiction.
\end{proof}

\subsection{The local bounds}
We now list the local bounds. Each is a statement of the following form. Let $P_{r,I}$ be a member with $|I|\le K$, and
let $p>p_0$ be a prime with $q(r+2m)<p^2$ that satisfies the stated conditions. Then
\begin{equation}\label{eq:localform}
 e_p(r,I)\le\tau(r,m,p,k_p)+\epsilon_\tau\,|I| .
\end{equation}
Here $\tau$ is the expression in the table and $\epsilon_\tau\in\{0,1\}$ is given in its last column. The
constant $p_0$ depends only on $F$. We write $(\cdot)_+=\max(\cdot,0)$, $\|m\|_p$ for the distance of $m$ to
$p\Z$, and $\bar u=(k_p+p-r)_+$.

\begin{theorem}[local bounds]\label{thm:local}
The following bounds of the form \eqref{eq:localform} hold.
\begin{center}
{\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lp{0.47\textwidth}p{0.27\textwidth}c@{}}
\toprule
 & bound $\tau$ & conditions & $\epsilon_\tau$\\
\midrule
(T1) & $2(r+m)$ & none & $0$\\
(T1$'$) & $2r+2m-\|m\|_p$ & none & $0$\\
(T2) & $2(r-\bar u)_++2m+\min(\bar u,2m)$ & $2m<p\le r$ & $0$\\
(T3) & $2r+m$ & $2m<p\le r$ & $0$\\
(T4) & $2(r-k_p)_++2m+(2m-(p-r))_+$ & $r<p$ & $0$\\
(T5) & $(2m-(k_p-r)_+)_+$ & $\bar N\le p$, $r\le k_p$ & $0$\\
(LP1) & $\tau_{\rm T2}-(\min(\bar u,2m)-m)_+$ & $p\le r<p+k_p$, $\bar N\le2p$ & $1$\\
(LP2) & $2(r-k_p)+3m$ & $r<p<r+m$, $k_p\le r$, $\bar N\le2p$ & $1$\\
(W) & $2r+2m-(t_2-t_1)$ for each window $[t_1,t_2)$ of Theorem~\ref{thm:window} & as there & $0$\\
(R) & $\Pi_R$ of \eqref{eq:PiR} & $2m<p$ & $0$\\
(S) & $\Pi_S$ of \eqref{eq:PiS} & $2m\le p$ & $1$\\
(U$_n$) & $\Pi_{U,n}$ of \eqref{eq:PiU}, $n\ge0$ & $np\le m<(n+1)p$, and $p\le2m$ if $n=0$ & $0$\\
\bottomrule
\end{tabular}}
\end{center}
\end{theorem}

The rest of this subsection proves Theorem~\ref{thm:local}, family by family.

\subsubsection{The assignment bounds (T1)--(T5)}\label{sssec:trop}
These follow from Lemma~\ref{lem:trop} with explicit potentials. Consider an off-diagonal entry $M[t,t']$. By the
ultrametric inequality, $-v_p(M[t,t'])$ is at most the number of the following two events that occur: the interval
$(t,t']$ contains a pole, and $p$ divides $t'-t$. A diagonal entry $M[t,t]$ has $-v_p\le2$ if $t\ge k_p$ and $-v_p\le0$
if $t<k_p$. The bound (T1) is the trivial bound, with potentials $1$ on every row and column.

For (T1$'$) the potentials depend on the residue class modulo $p$. On the rows of a class they are $\frac12$,
$\frac32$ or $1$, according as $X'$ has more, fewer or as many nodes in the class as $Y'$. On the columns they are
$\frac32$, $\frac12$ or $1$ in the same three cases. The border alternates between $X'$ and $Y'$. So the imbalance is
at most one per class, and the number of unbalanced classes is $2\|m\|_p$.

For (T2)--(T5) one starts from the potential $\mathbf 1[t\ge k_p]$ on the common nodes $t$, which accounts for the diagonal.
One adds $1$, or $1+\mathbf 1[t\ge p]$, on the border nodes $t$. Then one raises the potentials of the common nodes that
have a congruent partner in the border. In each range one checks $W\le u+u'$ entrywise. Two facts are used. Two distinct
nodes not congruent modulo $p$ have weight at most $1$. Two border nodes are never congruent once $2m<p$. For (T5) we
have $\bar N\le p$ and $r\le k_p$. Then no common node accounts for the diagonal, and only the border nodes beyond $k_p$ carry
potential $1$. So (T5) vanishes once $k_p\ge \bar N$, which happens for $p/r>\max(1+2\alpha,1/\kappa)+o(1)$. All cases are
checked in the formal proof.

\subsubsection{Primes near $r$: the bounds (LP1) and (LP2)}\label{sssec:lp}
For $p$ close to $r$ the reduction of the rescaled matrix has a large block of rank one per residue class. Its corank
can be computed. We give the proof of (LP2). The bound (LP1) applies to the primes with $p\le r<p+k_p$ and $\bar N\le2p$. It
is proved by the same method. With the potentials of (T2), eliminating an invertible block of common nodes brings the
reduction to the form $\begin{psmallmatrix}\tilde x\Id&\mathcal J_Y\\ \mathcal J_X&0\end{psmallmatrix}$, where $\tilde x$
is the variable $x$ plus a constant. In this form the border nodes below $p+k_p$ contribute rows and columns
proportional to unit vectors. The Frobenius--K\"onig theorem bounds its rank. The saving over (T2) is
$(\min(2m,p+k_p-r)-m)_+$, where $\min(2m,p+k_p-r)$ is the number of border nodes below $p+k_p$. We refer to the formal
proof for the details.

\begin{theorem}\label{thm:lp2}
Assume $r<p<r+m$, $k=k_p\le r$ and $\bar N=r+2m\le2p$, and that every pole below $\bar N$ is simple. Then
$v(\det\Phi_{r,\emptyset})\ge-(2(r-k)+3m)$. The same holds for every member, with $\epsilon_\tau=1$.
\end{theorem}
\begin{proof}
Use the potentials $u(t)=\mathbf 1[k\le t]$ for common nodes $t<r$ and $u(t)=1+\mathbf 1[p\le t]$ for border nodes $t$.
Their sum is $2(r-k)+2m+(\bar N-p)$. Since $\bar N\le2p$, the poles below $\bar N$ are $k$, $p$, and $p+k$ if $p+k<\bar N$. Each is
simple. The residues of $p$ times the increment $\frac1t-\frac q{qt-q_s}$ at these poles are $-q/j$, $1$ and $-q/(q+j)$.

\emph{Rows and columns beyond $p+k$ vanish.} Let $t\in[p+k,\bar N)$ be a border node, so that $u(t)=2$. Let $t'$ be a node of
the other kind. If $t'<k$, then $u(t')=0$. The partial sum over $(t',t]$ then has valuation at least $-1$, and
$t-t'\in(p,2p)$ is prime to $p$. Otherwise $u(t')\ge1$ and $v_p(M[t',t])\ge-2$. In both cases the rescaled entry is
divisible by $p$.

\emph{The remaining entries.} For nodes below $p+k$ the only poles are $k$ and $p$. Put $C_0=[0,k)$ and $C_1=[k,r)$.
Recall that $\omega=q^{-2}$ is the normalisation of \eqref{eq:frames}. The reduction has the following blocks. On
$C_0\times C_0$ it is the regular part plus $x$ on the diagonal. On $C_0\times C_1$ the entries are
$-\omega q/(j(t-t'))$ with $t'\in C_0$ and $t\in C_1$. On $C_1\times C_1$ it is the scalar matrix $\omega(q/j)^2\Id$. A
border node $t\in[r,p)$ against $t'\in C_0$ gives $\omega q/(j(t-t'))$. A border node $t\in[p,p+k)$ against $t'\in C_0$
gives $\omega(1-q/j)$ if $t'=t-p$, and $0$ otherwise. All other border entries vanish.

\emph{Rank.} Delete the zero rows and columns found above. This does not change the rank. Eliminate the scalar block on
$C_1$. The Schur complement on $C_0$ is $\tilde x\Id$ plus a constant multiple of the matrix with entries
$\sum_{i=1}^{p-r}\frac1{(t+i)(t'+i)}$ for $t,t'\in C_0$. Here $\tilde x$ is $x$ plus a constant, and the computation uses
the reflection $H_{p-1-n}\equiv H_n\pmod p$ of harmonic numbers. The border nodes $t\in[r,p)$ are indexed by $i=p-t$.
They are all present because $\bar N>p$. Even offsets are rows and odd offsets are columns, and together they cover
$1\le i\le p-r$. So row and column operations remove that multiple and leave
$\begin{psmallmatrix}\tilde x\Id&\mathcal J_Y\\ \mathcal J_X&0\end{psmallmatrix}$. Here it is essential that $x$ is an
indeterminate, so that $\tilde x$ is a unit. A Schur complement on $\tilde x\Id$ then shows that the rank is
$k+\rank(\mathcal J_X\mathcal J_Y)$. In $\mathcal J_X\mathcal J_Y$ the block between the high rows and the high columns is
zero, since their offsets $t-p$ have opposite parities. So $\rank(\mathcal J_X\mathcal J_Y)\le p-r$. In total the rank of
the reduction is at most $(r-k)+k+(p-r)=p$, and the corank is at least $r+m-p$. Lemma~\ref{lem:rank} gives
$v(\det)\ge(r+m-p)-(2(r-k)+2m+\bar N-p)=-(2(r-k)+3m)$. Deleting a common node changes the potentials by at most one.
\end{proof}

Under the hypothesis $\bar N\le p+k$ the third pole does not occur, and the proof is shorter. The border nodes beyond $p+k$
only contribute rows and columns that vanish modulo $p$. This observation allows the whole range $\bar N\le2p$, which is
automatic on the interval $r<p<r+m$.

\subsubsection{Pole-free windows: the bound (W)}\label{sssec:window}
Like the rank bounds, the bound (W) does not come from the valuations of the entries alone. Between two consecutive
poles the step function $V$ of \eqref{eq:firstorder} is constant. The reductions of the fibres of nearby residue classes
are then translates of one another. Kernel vectors can be transported from one fibre to the next. Their pairings vanish
modulo $p^2$ by Lemma~\ref{lem:pairing}. The corner bound \eqref{eq:corner} turns this into a saving at second order.

A \emph{cut} is an integer $t$ with $t\equiv0$, $t\equiv k_p$ or $t\equiv r\pmod p$. A window $[t_1,t_2)$ of integers is
\emph{cut-free} if no cut lies in the open interval $(t_1,t_2)$.

\begin{theorem}\label{thm:window}
Assume that every pole below $\bar N$ is simple and $\bar N<p^2$. Let $n\ge0$ with $np\le m$, and put $\bar N_n=r+2(m-np)$. Let
$[t_1,t_2)$ be a cut-free window with $\max(r,\bar N_n-p)\le t_1\le t_2\le\min(\bar N_n,r+p)$. Then every member satisfies
\[
 e_p(r,I)\le2r+2m-(t_2-t_1).
\]
\end{theorem}
For $n=0$ the windows lie in the border above $\max(r,\bar N-p)$, and the bound applies to primes $p>m$. For
$n=\lfloor m/p\rfloor\ge1$ it applies to the small primes $p\le m$. For these primes only (T1) and (T1$'$) are
available among the assignment bounds. Read modulo $p$, the window range is then the arc of residues that receive an odd
number of border nodes. The saving over (T1$'$) is the amount, if any, by which the length of the longest cut-free run
of this arc exceeds $\|m\|_p$. For other $n$ the window range is empty. The proof uses $F$ only through its poles.
For a function with several digamma terms the same statement holds when the cuts are the residues of all the poles and
of $r$.

\begin{proof}
Let $\widetilde\Phi=p^2\Phi$, with independent diagonal variables on the common nodes. Every member is a coefficient of
this determinant, so a bound for it bounds every member. Let $i<i'$ be two positions of the window. They lie in
different residue classes. The translation $t\mapsto t+(i'-i)$ maps the nodes of the fibre of $i$ bijectively onto those
of the fibre of $i'$. It maps common nodes to common nodes, since no $t\equiv r$ lies in $(i,i']$. It maps border nodes
to border nodes, since both classes lie in the window range. It maps $X'$ to $Y'$ when $i'-i$ is odd. There is no pole
in $(i,i']$. So the step function $V$ and the diagonal residues are unchanged, and so are the differences of nodes.
Hence the reduced block of the fibre of $i'$ equals that of $i$ when $i'-i$ is even, and its transpose when $i'-i$ is
odd.

In the window the fibres alternate between one more row than column and one more column than row. Take a nonzero left
kernel vector $\mathbf y$ of one block and transport it to every fibre of the window. It is a left kernel vector on the
fibres with a surplus row and a right kernel vector on the others. Its moment pair is the same everywhere. By
Lemma~\ref{lem:pairing} all pairings between these vectors vanish modulo $p^2$. There are $n_1$ such vectors on rows and
$n_2$ on columns, with $n_1+n_2=t_2-t_1$. Extending them to unimodular matrices, \eqref{eq:corner} gives
$v(\det\widetilde\Phi)\ge t_2-t_1$. Since $\det\widetilde\Phi=p^{2(r+m)}\det\Phi$, the theorem follows.
\end{proof}

\subsubsection{The rank bound (R)}\label{sssec:rank}
Let $2m<p$. Write $r=k_0p+r_p$ with $0\le r_p<p$. Note that $k_p=\lceil jp/q\rceil$, since $0<q_s<q$. Put
$\mathrm{arc}_0=[0,k_p-1]$ and $\mathrm{arc}_1=[k_p,p-1]$. For $k\ge0$ and $\iota\in\{0,1\}$ let
\[
\begin{gathered}
 n_{k,\iota}=\bigl|[r,r+2m)\cap[kp+\min\mathrm{arc}_\iota,\,kp+\max\mathrm{arc}_\iota]\bigr|,\\
 n_{\rm sq}=\bigl|[\max(0,r+2m-p),\min(r,k_p))\bigr|,
\end{gathered}
\]
and
\begin{multline}\label{eq:PiR}
 \Pi_R=2(r+m)\\-\max\bigl(m+n_{\rm sq},\ n_{0,0}+n_{1,0}+2n_{\rm sq},\ n_{k_0,0},\ n_{k_0,1},\ n_{k_0+1,0},\ n_{k_0+1,1}\bigr).
\end{multline}

\begin{proof}[Proof of the bound (R)]
Every node is $t=i+pk$ with residue $i\in[0,p)$ and digit $k$. Write $k(i)$ for the number of common nodes in the fibre
of $i$. The border has length $2m<p$. So this fibre contains the common digits $0,\dots,k(i)-1$ and at most one border
digit, namely $k(i)\in\{k_0,k_0+1\}$. This border node is a row or a column according to the parity of $i+pk(i)-r$. The
step function $V$ is constant on the fibre up to the bit $\iota(i)=\mathbf 1[i\ge k_p]$. Thus the reduced block of a fibre
depends only on $(k(i),\iota(i))$ and on the role of its border digit. Its entries have the L\"owner form of
Lemma~\ref{lem:moment}.

A fibre with a border row has a left kernel vector with nonzero moment pair. A fibre with a border column has such a
right kernel vector. For the digit $0$ below the pole the step function vanishes. So these fibres have moment pairs
proportional to $(1,0)$. A fibre of type $(1,0)$ without border digit has the zero block and contributes one row and one
column. Choosing one such vector per fibre annihilates $m+n_{\rm sq}$ rows and as many columns. This gives the saving
$m+n_{\rm sq}$.

Within a class of fibres of the same type $(k,\iota)$ all moment pairs are equal. So by Lemma~\ref{lem:pairing} the
pairings between the annihilated rows and columns of one class vanish modulo $p^2$. Then \eqref{eq:corner} gives a saving
equal to the number of annihilated coordinates of the class. This number is $n_{k,\iota}$ for $k\ge1$ and
$(k,\iota)\ne(1,0)$. It is $n_{0,0}+n_{1,0}+2n_{\rm sq}$ for the class with moment pair $(1,0)$. Taking the best class gives
\eqref{eq:PiR}. A deleted common node changes at most one fibre. Give up that fibre, and one further fibre to restore the
balance of rows and columns. The trivial certificate then costs at most two annihilated coordinates of each kind. The smaller
matrix compensates for them, so $\epsilon_\tau=0$.
\end{proof}

\subsubsection{Separated border nodes: the bound (S)}\label{ssec:sep}
The bound (S) uses a different source of cancellation. Choose a window $[t_0,t_v]$ of border nodes whose residues lie in
one arc between consecutive poles. Consider a border node outside it. Suppose the interval between the node and $t_0$
contains a singular index. Then the residues modulo $p$ of $p$ times the partial sums at the two nodes differ, because
two singular contributions in an interval of length less than $p$ cannot cancel. The leading coefficient in $x$ of the
bordered determinant of a fibre is this residue. So the cross product of the two bordered fibre determinants has a
nonzero leading coefficient. The border node is then eliminated against $t_0$ with no further information. Count the
residues of the window together with the residues of the eliminated border nodes. This gives an explicit bound, a
minimum over the four window types $(k,\iota)\in\{k_0,k_0+1\}\times\{0,1\}$, which we now state.

Let $2m\le p$, and let $k_0$, $r_p$, $\mathrm{arc}_0$, $\mathrm{arc}_1$ and $n_{k,\iota}$ be as in \S\ref{sssec:rank}.
For a type $(k,\iota)$ let $\mathcal K_{k,\iota}$ be the interval of the integers $kp+i$ with $i\in\mathrm{arc}_\iota$,
and with $i<r_p$ if $k=k_0+1$. The border nodes in $\mathcal K_{k,\iota}$ form the window, and there are $n_{k,\iota}$ of
them. Let $n_K$ be the number of border nodes in $\mathcal K_{k,\iota}$ and in its two translates
$\mathcal K_{k,\iota}\pm p$. Put
\[
 n_\emptyset=p-|\mathcal K_{k,\iota}|-(2m-n_K),\qquad n_+=(n_{k,\iota}-m)_+ .
\]
Since $2m\le p$, each residue class receives at most one border node. So $n_K$ is the number of border nodes whose
residues are those of $\mathcal K_{k,\iota}$. And $n_\emptyset$ is the number of the other residue classes that receive
no border node. Then
\begin{equation}\label{eq:PiS}
 \Pi_S=\min_{(k,\iota)}\bigl(2r+m-n_+-(n_+-n_\emptyset)_+\bigr),
\end{equation}
where a type whose window is empty contributes $2r+m$. The bound (S) is $e_p(r,I)\le\Pi_S+|I|$. Its proof carries out the
elimination above for every border node outside the window. We refer to the formal proof for it.

\subsubsection{Primes smaller than the border: the bound (U$_n$)}\label{sssec:wrap}
When $p\le2m$ the border meets some residue classes more than once, and the bound (S) is not available. The bound (U$_n$)
extends it to these primes. It works at third order in the Smith normal form. We show two things. After the elimination
of a block of unit pivots, the rescaled matrix has the Smith invariants of a smaller geometry, to which the separation
argument of (S) applies. The third-order information of that argument survives the elimination.

Write $m=np+\bar m$ with $0\le\bar m<p$, so that $n=\lfloor m/p\rfloor$. Put
\[
 d=\|m\|_p=\min(\bar m,p-\bar m),\qquad \bar r=r+m-d .
\]
For $i\in\{0,1,2\}$ and $\iota\in\{0,1\}$ let $Z_i=p\lfloor r/p\rfloor+(n+i)p$, and put
\[
 w_0=Z_i+\min\mathrm{arc}_\iota,\quad t_0=\max(\bar r,w_0),\quad t_v=\min(Z_i+\max\mathrm{arc}_\iota,\,\bar r+p-1).
\]
We call the geometry with common block $[0,\bar r)$ and border $[\bar r,\bar r+2d)$ the \emph{auxiliary geometry}
$(\bar r,d)$. In it, let
$n_+=\bigl(\min(t_v+1,\bar r+2d)-t_0-d\bigr)_+$. Let $n_K$ be the number of border nodes in $[w_0,t_v]$ and in its two
translates by $\pm p$, and let $n_\emptyset=p-(t_v+1-w_0)-(2d-n_K)$. Then
\begin{equation}\label{eq:PiU}
 \Pi_{U,n}=\min_{i,\iota}\Bigl(2(r+m)-d-n_+-(n_+-n_\emptyset)_+\Bigr),
\end{equation}
all subtractions being truncated. This is the expression \eqref{eq:PiS} for the auxiliary geometry $(\bar r,d)$, with the
windows $[w_0,t_v]$ in place of $\mathcal K_{k,\iota}$. Note that $2(r+m)-d=2\bar r+d$.

\begin{theorem}\label{thm:wrap}
Let $p>p_0$ be a prime with $q(r+2m)<p^2$, and let $n\ge0$ with $np\le m<(n+1)p$. Assume $p\le2m$ if $n=0$. Then every
member satisfies $e_p(r,I)\le\Pi_{U,n}$.
\end{theorem}

We first describe the proof for $n=0$, that is $m<p\le2m$. We then give the changes for $n\ge1$. As in the proof of
Theorem~\ref{thm:window} we work with $\widetilde\Phi=p^2\Phi$. We put an independent indeterminate $x_t$ on each common
diagonal entry. We work over the discrete valuation ring $\cO$ of Gauss valuations in these indeterminates. Every member
is a coefficient of $\det\widetilde\Phi$, up to the deletion of common rows and columns, which we treat at the end.

\emph{Pivots from pairs of border nodes.} For $n=0$ there are $2m-p$ residue classes that carry two border nodes $t<t+p$, one a row and the
other a column. There are $2d$ classes that carry one border node, and they lie in an interval of length $2d<p$.
Eliminate the common block. Its fibres are invertible because the $x_t$ are indeterminates. Consider a class with two
border nodes. Let $A$ be its common fibre, let $\mathbf a$ and $\mathbf a'$ be the couplings of its border column and
border row to $A$, and let $\varkappa$ be its border entry. After the elimination the class has the pivot
$\varpi=\varkappa-\mathbf a'^{\top}A^{-1}\mathbf a$. As the $x_t$ tend to infinity, $\varpi$ tends to a nonzero multiple
of the residue of $p$ times the increment of $F$ over $(t,t+p]$. This interval contains exactly one pole of each
digamma term. Let $k'p$ be the multiple of $p$ in it, and $t'$ the pole of the second term. If the two contributions
cancelled, then $q(t'-k'p)\equiv u$ with $|q(t'-k'p)-u|<q$. Hence $q(t'-k'p)=u$, which is impossible for $0<u<q$. So
these $2m-p$ pivots are units.

After them, the matrix of size $r+m=\bar r+d$ is equivalent over $\cO$ to $\operatorname{diag}(\Id_{\bar r},p\,\Xi)$,
with $\Xi$ of size $d$. Its Schur complement on the border has the expansion
\begin{equation}\label{eq:schur3}
 S=p\,S_1+p^2\bigl(S_2-\mathcal C_{UB}\mathcal B^{-1}\mathcal C_{BU}\bigr)+O(p^3).
\end{equation}
Here $\mathcal B$ is the diagonal of these pivots. The matrices $\mathcal C_{UB}$ and $\mathcal C_{BU}$ are the
first-order couplings between these pivots and the single border nodes. The correction term in \eqref{eq:schur3} is not
negligible. The following identities account for it.

\begin{lemma}[bordered inverses]\label{lem:bordered}
Let $A$ be an invertible square matrix over a commutative ring, and let $\mathbf u$ be a vector.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Let $A'$ be obtained from $A$ by replacing one column by a vector $\mathbf w$, and suppose that $A'$ is invertible.
 Let $\mathbf u'$ be obtained from $\mathbf u$ by replacing the corresponding entry by $\mathbf u^\top A^{-1}\mathbf w$.
 Then $\mathbf u'^{\top}A'^{-1}\mathbf u=\mathbf u^\top A^{-1}\mathbf u$.
\item Suppose that the matrix
 \[
  A'=\begin{pmatrix}A&\mathbf a\\ \mathbf a'^\top&\varkappa\end{pmatrix}
 \]
 is invertible. Then
 $(\mathbf u,y)^\top A'^{-1}(\mathbf u,\mathbf a'^\top A^{-1}\mathbf u)=\mathbf u^\top A^{-1}\mathbf u$ for every
 scalar $y$.
\end{enumerate}
No symmetry of $A$ or $A'$ is assumed.
\end{lemma}
\begin{proof}
(a) Comparing columns gives $\mathbf u'^{\top}=\mathbf u^\top A^{-1}A'$. (b) We have
$A'\,(A^{-1}\mathbf u,0)^\top=(\mathbf u,\mathbf a'^\top A^{-1}\mathbf u)^\top$.
\end{proof}

\emph{Moments.} In the separation argument of (S), a border node is counted when its moment relative to a reference
node vanishes. That moment is the bilinear form $\mathbf u^\top A^{-1}\mathbf u$ in the inverse of the common fibre $A$
of its residue class. After the elimination, the common fibre of a class with two border nodes is replaced by a mixed
block $A'$ as in Lemma~\ref{lem:bordered}. Its lower node is a row and its upper node a column, or conversely. The
product added to $A'^{-1}$ is exactly the product subtracted in \eqref{eq:schur3}. So, by Lemma~\ref{lem:bordered}, the
moments of the counted classes are unchanged. The single border nodes outside the window are separated from it as in
(S), since two singular contributions in an interval of length $2d<p$ cannot cancel. Applied to the auxiliary geometry
$(\bar r,d)$, the count of (S) then gives \eqref{eq:PiU}. It uses the third-order analogue of \eqref{eq:corner}. Call
the \emph{coupling} of a residue class the residue modulo $p$ of its border entry minus its moment against the reference
node. Suppose that $n_+$ kernel vectors on each side survive, and that at most $n_0$ residue classes have a nonzero
coupling. Then
$\sum_i\min(v_i,3)\ge d+n_++(n_+-n_0)_+$, where $v_1,v_2,\dots$ are the valuations of the
Smith invariants. The first term $d$ is the factor $p$ of $p\,\Xi$.

\emph{Members.} Deleting $\ell$ common nodes lowers the trivial bound $2(r+m)$ by $2\ell$. Consider a class with one
deleted common node whose bordered system keeps its value at infinity $\Theta$ (Lemma~\ref{lem:interp} below). Then
the class keeps its moment. Indeed, let $A$ be the common fibre and delete its last coordinate. The residual of the
smaller solution is supported on that coordinate. Since the two values at infinity are equal, its pairing with the data
vanishes. A class whose value at infinity changes gives a new separation instead. Classes with
two or more deleted nodes, and classes outside the window, cost at most one each. Let $k_1$, $k_2$ and $k'$ be the
numbers of classes of these three kinds. Then $k_1+2k_2+k'\le\ell$. An elementary inequality for the count
$n_++(n_+-n_0)_+$ shows that the loss is at most $2\ell$. Hence the bound holds for every
member with $\epsilon_\tau=0$.

\emph{Larger $n$.} Let $np\le m<(n+1)p$. Each class of the remaining border absorbs $n$ pairs of border nodes. Its block
after the elimination is a mixed block. Its rows and columns are the nodes of $2n+1$ consecutive quotients
$\beta,\beta+1,\dots,\beta+2n$. Here $\beta$ is the number of common nodes in the class, and the quotient of a node $t$ in
the class of a residue $i$ is $(t-i)/p$. The window counts are those of the first case at the scale $r+np$, translated by
$np$. The new difficulty is to show that a remaining border node separated from the window by a pole has a nonzero
coupling. The values at infinity are now those of $(n+1)\times(n+1)$ bordered systems, which we describe first.

\begin{lemma}[bordered systems and rational interpolation]\label{lem:interp}
Let $\mathbb K$ be a field and $\mathcal Z=\{0,1,\dots,2n\}$, with $(2n)!\ne0$ in $\mathbb K$. Let
$\mathcal L:\mathcal Z\to\mathbb K$, and let $\mathcal Z=X\sqcup Y$ with $|X|=n+1$ and $|Y|=n$. Consider the bordered
system
\[
 \sum_{y\in Y}\frac{\mathcal L(y)-\mathcal L(x)}{y-x}\,z_y+\Theta=\mathcal L(x)\qquad(x\in X)
\]
in the unknowns $z_y$ and $\Theta$, with data $\mathcal L$. Its solutions correspond bijectively to the pairs $(\mathcal N,\mathcal D)$ of
polynomials with $\mathcal D$ monic of degree $n$, $\deg\mathcal N\le n$ and $\mathcal N(t)=\mathcal L(t)\mathcal D(t)$
for $t\in\mathcal Z$. Under this correspondence $\Theta$ is the coefficient of $t^n$ in $\mathcal N$. In particular the
system is nonsingular exactly when the interpolation problem of type $(n,n)$ has a unique solution. Then
$\Theta=\lim_{t\to\infty}\mathcal N(t)/\mathcal D(t)$ depends only on $\mathcal L$ and not on the split. We call $\Theta$ the \emph{value at infinity} of the system.
\end{lemma}
\begin{proof}
Let $\mathcal W(t)=\prod_{y\in Y}(t-y)$, and let $\mathcal W_y=\mathcal W/((t-y)\mathcal W'(y))$ be the Lagrange
polynomials of $Y$. Given a solution, put $\mathcal D=\mathcal W-\sum_yz_y\mathcal W'(y)\,\mathcal W_y$ and
$\mathcal N=\Theta\mathcal W-\sum_yz_y\mathcal L(y)\mathcal W'(y)\,\mathcal W_y$. Then
$\mathcal N(y)=\mathcal L(y)\mathcal D(y)$ for $y\in Y$. Dividing $\mathcal N(x)-\mathcal L(x)\mathcal D(x)$ by
$\mathcal W(x)\ne0$ gives the equation of the row $x$. Conversely, Lagrange interpolation on $Y$ recovers
$z_y=-\mathcal D(y)/\mathcal W'(y)$ and $\Theta$ from $(\mathcal N,\mathcal D)$.
\end{proof}

\begin{lemma}[harmonic data]\label{lem:harmonic}
Let $\mathcal A\in\mathbb K$ with $\mathcal A+i\ne0$ for $0\le i<2n$, and let
$\mathcal L_{\mathcal A}(t)=\sum_{0\le i<t}1/(\mathcal A+i)$. Let the characteristic of $\mathbb K$ be $0$ or larger than
$2n$. For every split, the bordered system of Lemma~\ref{lem:interp} with $\mathcal L=\mathcal L_{\mathcal A}$ is
nonsingular. Its value at infinity is $\Theta=\mathcal L_{\mathcal A}(n)+\mathsf c_n$, with $\mathsf c_n\in\mathbb K$
depending only on $n$. Consequently, for the harmonic data $\mathcal L(t)=H_t$ on the quotients $\beta,\dots,\beta+2n$ the
value at infinity is $H_{\beta+n}+\mathsf c_n$. The values at infinity of two classes with $\beta$ and $\beta+1$ common nodes differ by
$1/(\beta+n+1)$.
\end{lemma}
\begin{proof}
Write $\Delta$ for the forward difference. For $l\ge1$ one has
$\Delta^l\mathcal L_{\mathcal A}(k)=(-1)^{l-1}(l-1)!/(\mathcal A+k)_l$, where $(y)_l$ is the rising factorial. One also
has $\Delta^l[\binom tk f(t)](0)=\binom lk\Delta^{l-k}f(k)$. By Lemma~\ref{lem:interp} a solution is a pair
$(\mathcal N,\mathcal D)$ with $\mathcal N=\mathcal L_{\mathcal A}\mathcal D$ on $\mathcal Z$. Since $\mathcal N$ has degree
at most $n$, this means $\Delta^l(\mathcal L_{\mathcal A}\mathcal D)(0)=0$ for $n<l\le2n$. Write
$\mathcal D=\sum_k\mathsf d_k\binom tk$ and insert the two formulas. After removing nonzero factors of the rows and
columns, these $n$ equations become a system for the coefficients $\mathsf d_k$ with $k<n$. Its matrix is the Cauchy
matrix $\bigl(1/(l-k)\bigr)_{n<l\le2n,\,0\le k<n}$, and its right-hand side comes from $\mathsf d_n=n!$. The Cauchy matrix
is nonsingular. So $\mathcal D$ is unique, which is the nonsingularity.

The same computation shows that $\mathsf d_k/(\mathcal A+k)_{n-k}$ does not depend on $\mathcal A$. For $k<n$,
$\Delta^{n-k}\mathcal L_{\mathcal A}(k)$ is a constant multiple of $1/(\mathcal A+k)_{n-k}$. Hence
$\Theta=\Delta^n(\mathcal L_{\mathcal A}\mathcal D)(0)/n!=\mathcal L_{\mathcal A}(n)+\mathsf c_n$ with
$\mathsf c_n$ independent of $\mathcal A$. For the harmonic data on the quotients $\beta+t$ we have
$H_{\beta+t}=H_\beta+\mathcal L_{\beta+1}(t)$. A constant added to $\mathcal L$ is added to $\Theta$. So the value at infinity is
$H_\beta+\mathcal L_{\beta+1}(n)+\mathsf c_n=H_{\beta+n}+\mathsf c_n$.
\end{proof}

\begin{remark}\label{rem:hahn}
We note without proof that the interpolation problem of Lemma~\ref{lem:harmonic} can be solved in closed form. Its denominator is the polynomial
$\mathcal D_n(t)=\sum_{k=0}^n\binom nk\binom{2n-k}{n-k}(\mathcal A+k)_{n-k}\,t(t-1)\cdots(t-k+1)$, of Hahn type \cite{KLS}.
The constant is $\mathsf c_n=2H_n$. The determinant of the bordered system is
$\operatorname{sf}(n)^2\operatorname{sf}(n-1)^2\big/\bigl(\prod_{x\in X,y\in Y}|x-y|\cdot\prod_{i<n}(\mathcal A+i)_{n+1}\bigr)$,
with $\operatorname{sf}(n)=\prod_{i\le n}i!$. All its prime factors are at most $2n$ or divide some $\mathcal A+i$. These
closed forms are not used in the proof and are not part of the formalization.
\end{remark}

\emph{Separation for $n\ge1$.} Between a remaining border node and the reference node of the window lies a cut. Suppose
first that the cut is a pole of the second digamma term. Deform the shift to $s+pY$, with an indeterminate $Y$. Evaluate
at the value of $Y$ at which that pole becomes central. After multiplication by the vanishing factor, the bordered systems
of the two classes become block systems built from Cauchy matrices on the quotients. The square blocks are nonsingular
by Cauchy's determinant formula. A rectangular Cauchy matrix with $k+1$ rows and $k$ columns has a left kernel vector
with nonzero coordinate sum. Otherwise the rational function $\sum_iy_i/(T_i-T)$, formed from a kernel vector $(y_i)$
and the row nodes $T_i$, would vanish at the $k$ column nodes while its numerator has degree less than $k$. This gives the
two values at infinity the values $0$ and the weight of the term, which differ.

Suppose next that the cut is a multiple of $p$. Take instead the leading coefficient in $Y$. Every fractional pole term
tends to $0$, and the data become the harmonic numbers. The two classes have $\beta$ and $\beta+1$ common nodes.
Lemma~\ref{lem:harmonic} gives values at infinity that differ by $1/(\beta+n+1)$. This is a unit because $\beta+2n+1<p$, by
$q(r+2m)<p^2$.

In both cases the comparison is made on the cleared numerators of the original determinants, not on inverses. The result
returns to $Y=0$ by Gauss's lemma. The cleared denominators are products of the elementary denominators of the entries,
which are units at $Y=0$. So a lower bound for the Gauss valuation of the deformed determinant gives the same lower bound
for every coefficient of the original one. With these separations, the count and the treatment of the members are those
of the case $n=0$.

\subsection{Profiles}\label{ssec:profiles}
Let $\mathcal E$ be the set of integer expressions in $r,p,m,k$ built from integer constants with the following
operations: addition, multiplication by integer constants, truncated subtraction $(X-Y)_+$, $\min$, $\max$, and the
distance $\|X\|_p$ of an expression $X$ to $p\Z$. The quantities $p\lfloor r/p\rfloor$ and $r\bmod p$ are also allowed.
Every bound of Theorem~\ref{thm:local} lies in $\mathcal E$. For (R) and (S) this is \eqref{eq:PiR} and \eqref{eq:PiS}.
The ends of the intervals $\mathcal K_{k,\iota}$ are $kp=p\lfloor r/p\rfloor+(k-k_0)p$ plus $0$, $k_p$, $k_p-1$, $p-1$ or
$r_p-1$. For (U$_n$) this is \eqref{eq:PiU} with $d=\|m\|_p$ and $Z_i=p\lfloor r/p\rfloor+(n+i)p$. For (W) the window
ends are the cuts nearest to the ends of the window range, which are expressions of the same kind.

The \emph{homogenisation} $\hat\tau(\theta)$ of $\tau\in\mathcal E$ replaces $r,p,m,k$ by $1,\theta,\alpha,\kappa\theta$.
It replaces every constant by $0$, $\|X\|_p$ by $\theta\|\hat X/\theta\|$ and $p\lfloor r/p\rfloor$ by
$\theta\lfloor1/\theta\rfloor$. It is piecewise affine with rational breakpoints, finitely many in every interval bounded
away from $0$.

\begin{lemma}[homogenisation]\label{lem:homog}
For each $\tau\in\mathcal E$ there is an explicit constant $\err(\tau)$ such that
$|\tau(r,p,m(r),k_p)-r\hat\tau(p/r)|\le\err(\tau)$ for all $r,p\ge1$. It is computed recursively from
$\err(m)=\frac12$, $\err(k)=1-\frac1q$ and the rules $\err(\tau+\tau')=\err(\tau)+\err(\tau')$ and
$\err(\min(\tau,\tau'))\le\max(\err(\tau),\err(\tau'))$.
\end{lemma}
\begin{proof}
The real version of $\tau$, with the constants dropped, is positively homogeneous of degree one.
The recursive Lipschitz bounds for the operations give the stated error rules. The inputs differ from their
homogeneous values by $|m-\alpha r|\le\frac12$ and $|k_p-\kappa p|\le1-\frac1q$.
The quotient and remainder terms are unchanged, since $r$ and $p$ are exact inputs. Induct on $\tau$.
\end{proof}

The conditions of Theorem~\ref{thm:local} are linear inequalities in $r,p,m,k$, strict or not. They homogenise to
intervals of $\theta$. At an endpoint the error of such an inequality is a combination of $m-\alpha r$ and $k_p-\kappa p$.
With the rounding $m=\lceil\alpha r-\frac12\rceil$ two endpoints are \emph{exact}. These are $\theta=2\alpha$, from
$2m<p$, and $\theta=(1+2\alpha)/(1+\kappa)$, from $\bar N\le p+k$. At an exact endpoint the condition holds for every prime on
the correct side. The other endpoints are exact, or hold outside a strip of primes of bounded width around the endpoint.
On that strip another bound must be used.

\subsection{Tables for $\Lambda$ and the arithmetic estimate}\label{ssec:checker}
For the root class $j$ let $\mathcal P_j(\theta)$ be the minimum of the homogenised bounds $\hat\tau(\theta)$ over the
bounds $\tau$ of Theorem~\ref{thm:local} valid at $\theta$. A \emph{table for $\Lambda$}, for the function $F_s$ and
the geometry of parameter $c$, consists of the parameters $(q,\alpha,K)$ and the following data for every root class $j$:
\begin{itemize}
\item breakpoints $0<\theta_0<\theta_1<\dots<\theta_{\rm end}$;
\item on each interval $(\theta_{i-1},\theta_i]$, an affine function $\ell_i$, a constant $\err_i\ge0$ and a local bound
 $\tau_i$ of Theorem~\ref{thm:local}, with a second bound at each inexact endpoint of the range of $\tau_i$;
\item a constant $\ell_0$ for the initial interval $(0,\theta_0]$;
\end{itemize}
together with a rational number $\Lambda_{\rm fin}$. We call the table \emph{admissible} if it satisfies the following
conditions.
\begin{enumerate}[label=(C\arabic*),leftmargin=*]
\item For each shift of the table, every unit class modulo the modulus $q^*$ of the prime number theorem used is assigned
 a root class with a table.
\item On each piece $\ell_i$ is nonnegative, and the piece lies in the validity interval of its bound. Moreover
 $\hat\tau$ lies below $\ell_i$ at both ends and at both one-sided limits of each breakpoint inside the piece.
\item At each inexact endpoint the second bound is valid on both sides and lies below $\ell_i$ there. The constant
 $\err_i$ exceeds the error constants of Lemma~\ref{lem:homog}, the numbers $\epsilon_\tau K$, the strip widths times the slopes,
 and the trivial bound at the scales below an explicit threshold.
\item $\ell_0\ge2+2\alpha$ and $0<\theta_0\le1$. Also $\theta_{\rm end}\ge\max(q(1+2\alpha),p_0/2)$ and
 $\kappa_j\theta_{\rm end}\ge1+2\alpha$.
\item $\frac1{\varphi(q)}\sum_j\bigl(\ell_0\theta_0+\sum_i\int_{\theta_{i-1}}^{\theta_i}\ell_i(\theta)\,d\theta\bigr)
 =\Lambda_{\rm fin}$.
\end{enumerate}
Each condition is a finite set of comparisons of rational numbers.

\begin{theorem}[denominators]\label{thm:content}
Let $0<c\le1$, and let $F_s$ be the function with shift $s$ of denominator $q$. Suppose that an admissible table for $\Lambda$ of
depth $K$ has $s$ among its shifts. Then for every even $r$ and every member with $|I|\le K$,
\[
 \log\den P_{r,I}\le(\Lambda_{\rm fin}+o(1))\,r^2 .
\]
\end{theorem}
\begin{proof}
By definition $\den P_{r,I}=\prod_pp^{e_p(r,I)}$. Fix a piece $(\theta_{i-1},\theta_i]$ of the root class $j$. Let $p$ be
a prime in a unit class assigned to $j$, with $\theta_{i-1}r<p\le\theta_ir$. Let $r$ be beyond the threshold of (C3).
Then the conditions of the bound $\tau_i$ hold, either exactly or outside a strip where the second bound applies.
Lemma~\ref{lem:homog} with (C2) and (C3) gives $e_p(r,I)\le r\,\ell_i(p/r)+\err_i$. Below the threshold the trivial bound
is at most $\err_i$.

For $p\le\theta_0r$ the bound (T1) gives $e_p\le\ell_0r+O(1)$. The primes with $p^2\le q(r+2m)$, the prime powers and the
finitely many primes below $p_0$ contribute $O(r^{3/2}\log r)$. For $p>\theta_{\rm end}r$, (C4) gives $\bar N\le p$ and
$k_p\ge \bar N$, and (T5) gives $e_p=0$.

Fix a unit class modulo $q^*$. By the prime number theorem in arithmetic progressions,
\[
 \sum_{\substack{\theta_{i-1}r<p\le\theta_ir\\ p\text{ in the class}}}r\,\ell_i(p/r)\log p
 =\frac{r^2}{\varphi(q^*)}\int_{\theta_{i-1}}^{\theta_i}\ell_i(\theta)\,d\theta+o(r^2).
\]
The class $j$ receives $\varphi(q^*)/\varphi(q)$ unit classes modulo $q^*$, because the map that sends a unit to $qs$
times its inverse permutes the units modulo $q$. Summing and using (C5) gives the theorem. The constants $\err_i$
contribute $O(r)$.
\end{proof}

The tables of this paper are generated from the functions $\mathcal P_j$ themselves. The pieces are the maximal intervals
on which $\mathcal P_j$ is affine and attained by one bound. So $\Lambda_{\rm fin}=\frac1{\varphi(q)}\sum_j\int\mathcal P_j$
up to the initial interval. Every bound of Theorem~\ref{thm:local} is available to the tables: (T1)--(T5), (LP1), (LP2), (R), (S),
the windows (W) and the bounds (U$_n$). The windows with $n=0$ are used for $m<p$, between consecutive cuts.

On $(0,\alpha]$, that is for $p\le m$, the only other bounds are (T1), (T1$'$) and (U$_n$). With (T1$'$) alone the
profile there is the sawtooth $2+2\alpha-\theta\|\alpha/\theta\|$. Its integral is
\[
 \int_0^\alpha\Bigl(2+2\alpha-\theta\Bigl\|\frac\alpha\theta\Bigr\|\Bigr)d\theta=2\alpha+\frac{\alpha^2}2+2\alpha^2\log2,
\]
since $\int_1^\infty\|y\|y^{-3}\,dy=\frac32-2\log2$. The windows with $n=\lfloor m/p\rfloor\ge1$ lower this profile on the
strips $\alpha/(n+1)<\theta\le\alpha/n$. The tables use them for $n\le8$, again with each window running between two
consecutive cuts. For $q=3,4,5,7$ the tables also use (U$_0$) on $(\alpha,2\alpha]$ and (U$_n$) on the strips with
$1\le n\le24$. The table for $q=2$ uses only the other bounds. Beyond the strips used, a table resolves the sawtooth on each
interval $(\alpha/(n+1),\alpha/n]$ with $n<n_0$. It ends with a constant piece on $(0,\alpha/n_0]$, which costs a rational multiple of $\alpha^2$, at
most $\alpha^2/(4n_0^2)$. The number $\Lambda_{\rm fin}$ is then rational, and (C5) is an identity between rational numbers.
The bounds depend on the shift $s$ only through the root class, and their profiles only through $(q,j,\alpha)$. So one
table serves all shifts with denominator $q$.

On small $\theta$ the pieces of a table repeat with a period in $1/\theta$. Write $\alpha=a/b$ in lowest terms, and
call $T_\nu(r,p,m,k)=(r+\nu bp,\,p,\,m+\nu ap,\,k)$ the \emph{translation of order} $\nu\ge0$. It keeps $p$, $k$ and $m-\alpha r$, and hence the rounding of $m$. A list of local bounds is \emph{closed
under translation}, with constant $K_0$, if for every bound $\tau$ of the list and every $\nu$ there is a bound $\tau'$
of the list with $\tau'(T_\nu y)=\tau(y)+\nu K_0bp$ for all $y=(r,p,m,k)$, whose
conditions hold at $T_\nu y$ whenever those of $\tau$ hold at $y$.

\begin{theorem}[periodic tables]\label{thm:periodic}
Let a list of local bounds be closed under translation with constant $K_0$. Suppose that for every $r\ge R$ and every
prime $p$ with $\theta_-r<p\le\theta_+r$ some bound $\tau$ of the list has its conditions satisfied at
$y=(r,p,m(r),k_p)$ and $\tau(y)\le Ar+Bp+C$. Let $1/\theta_{-,\nu}=1/\theta_-+\nu b$ and $1/\theta_{+,\nu}=1/\theta_++\nu b$.
Then for every member at a scale $r\ge R\theta_+/\theta_{+,\nu}$ and every prime $p$ with $\theta_{-,\nu}r<p\le\theta_{+,\nu}r$,
\[
 e_p(r,I)\le Ar+\bigl(B+(K_0-A)\nu b\bigr)p+C .
\]
\end{theorem}
\begin{proof}
Put $r'=r-\nu bp$ and $m'=m(r)-\nu ap$. Then $r'/p=r/p-\nu b$, so $\theta_-<p/r'\le\theta_+$,
and $r'\ge r\,\theta_{+,\nu}/\theta_+\ge R$. Also $m'=m(r')$, since $m'-\alpha r'=m(r)-\alpha r$. So the hypothesis
gives a bound $\tau$ whose conditions hold at $y=(r',p,m',k_p)$, with $\tau(y)\le Ar'+Bp+C$. The conditions of its
translate $\tau'$ hold at $T_\nu y=(r,p,m(r),k_p)$. Since $\tau'$ is a local
bound, $e_p(r,I)\le\tau(y)+\nu K_0bp\le A(r-\nu bp)+Bp+C+\nu K_0bp$.
\end{proof}

So a table for $\Lambda$ on a range where its bounds are closed under translation needs to be checked on one period of
$1/\theta$ only. The pieces of the other periods are its translates, and their integrals are again rational numbers.
The finitely many scales below the thresholds take the trivial bound, as in (C3).

\section{Nonvanishing}\label{sec:nonvanishing}

The deduction needs, for every rational $x_0$ and every large scale, one member of the family that does not vanish at
$x_0$. We prove this in characteristic zero for every frame of \S\ref{ssec:frames}. The number of deleted common nodes
is at most half the number of poles of $F$ in a period, counted with order. The proof has three steps. The kernel of
the matrix is a space of solutions of a Hermite interpolation problem. A discrete Wronskian bounds its dimension. The
values of the solutions at the common nodes then tell us which nodes to delete.

Throughout this section $F$ is a frame with $d$ poles per period, counted with order, and $\mathcal G(r,m)$ is a
geometry with $r\ge1$. Shifts of order $0$ play no role here, since removing them from $S$ does not change $F$. By the
balance $d\ge2$. Fix $x_0\in\Q$ and put $\vartheta_t=x_0-e_t$. Then $\Phi_{\mathcal G}(x_0)$ has the entries
$(f_{t'}-f_t)/(t'-t)$ for $t\ne t'$ and $\vartheta_t$ on the diagonal of the common block. Put $n=r+m$, and let
$Z=[0,\bar N)$ be the set of all nodes and $C=[0,r)$ the set of common nodes. So $|R|=|Q|=n$ and $|Z|+|C|=2n$.

\subsection{The kernel as an interpolation space}\label{ssec:selection}
Let $\mathcal V$ be the space of pairs $(\mathsf u,\mathsf w)$ of polynomials over $\Q$ of degree less than $n$ that
satisfy the \emph{value conditions} and the \emph{jet conditions}
\[
 \mathsf w(t)=f_t\,\mathsf u(t)\quad(t\in Z),\qquad
 \mathsf w'(t)=f_t\,\mathsf u'(t)+\vartheta_t\,\mathsf u(t)\quad(t\in C).
\]
For a finite set $T$ of integers write $\omega_T(z)=\prod_{t\in T}(z-t)$.

\begin{lemma}[kernel]\label{lem:kernelpairs}
The map that sends $(\mathsf u,\mathsf w)\in\mathcal V$ to the vector $\mathbf y$ with
$y_t=\mathsf u(t)/\omega_Q'(t)$ for $t\in Q$ is an isomorphism of $\mathcal V$ onto the right kernel of
$\Phi_{\mathcal G}(x_0)$. The same holds for the left kernel, with $R$ in place of $Q$. In any pair of $\mathcal V$,
$\mathsf u=0$ implies $\mathsf w=0$.
\end{lemma}
\begin{proof}
Let $\mathbf y$ be a vector indexed by $Q$, and put
\[
 \mathsf u(z)=\sum_{t'\in Q}y_{t'}\frac{\omega_Q(z)}{z-t'},\qquad
 \mathsf w(z)=\sum_{t'\in Q}y_{t'}f_{t'}\frac{\omega_Q(z)}{z-t'} .
\]
By Lagrange interpolation at the $n$ nodes of $Q$, this is a bijection between vectors $\mathbf y$ and pairs of
degree less than $n$ that satisfy the value conditions on $Q$, with inverse $y_t=\mathsf u(t)/\omega_Q'(t)$. Let
$t\in X'$ be a border row. Since $\mathsf u(t)/\omega_Q(t)=\sum_{t'}y_{t'}/(t-t')$, and likewise for $\mathsf w$,
\[
 \bigl(\Phi_{\mathcal G}(x_0)\mathbf y\bigr)_t=\sum_{t'\in Q}y_{t'}\frac{f_{t'}-f_t}{t'-t}
 =-\frac{\mathsf w(t)-f_t\mathsf u(t)}{\omega_Q(t)} .
\]
Let $t\in C$ be a common row, and put $\mathsf v=\mathsf w-f_t\mathsf u$. The term $t'=t$ of $\mathsf v$ vanishes. Each
other term vanishes at $t$ with derivative $y_{t'}(f_{t'}-f_t)\,\omega_Q'(t)/(t-t')$. Since
$\mathsf u(t)=y_t\,\omega_Q'(t)$,
\[
 \mathsf w'(t)-f_t\mathsf u'(t)-\vartheta_t\mathsf u(t)=\mathsf v'(t)-\vartheta_t\mathsf u(t)
 =-\omega_Q'(t)\bigl(\Phi_{\mathcal G}(x_0)\mathbf y\bigr)_t .
\]
So $\mathbf y$ lies in the right kernel exactly when the value conditions on $X'$ and the jet conditions on $C$ hold.
As $Z=Q\sqcup X'$, these are the conditions defining $\mathcal V$. The matrix $M$ is symmetric. So the transpose of
$\Phi_{\mathcal G}(x_0)$ is the matrix of the same nodes with the roles of $R$ and $Q$ exchanged. This exchange leaves
$Z$ and $C$ unchanged, and with them $\mathcal V$. This gives the left kernel. Finally, if $\mathsf u=0$ then
$\mathsf w$ vanishes on $Z$. As $|Z|\ge n>\deg\mathsf w$, this gives $\mathsf w=0$.
\end{proof}

\subsection{The corank}
Put
\[
 \mathsf D(z)=\prod_{s\in S}(z+s)^{\nu_s},\qquad \mathsf A=\mathsf D\,\delta ,
\]
where $\nu_s$ is the order of $s$. Then $\mathsf D$ has degree $d$, and $\mathsf A$ is a polynomial of degree at most
$d-2$, since $\delta(z)=O(|z|^{-2})$ by the balance $\sum_sw_s=0$. Differentiating $\mathsf D\delta=\mathsf A$ gives
$\mathsf D'\delta+\mathsf D\delta'=\mathsf A'$. For integers $k\ge0$ we have $\mathsf D(k)\ne0$, $f_{k+1}-f_k=\delta(k)$
and $\vartheta_{k+1}-\vartheta_k=\delta'(k)$.

\begin{lemma}[cross product]\label{lem:cross}
For two pairs $(\mathsf u_1,\mathsf w_1)$ and $(\mathsf u_2,\mathsf w_2)$ of $\mathcal V$ one has
$\mathsf w_1\mathsf u_2=\mathsf w_2\mathsf u_1$.
\end{lemma}
\begin{proof}
The polynomial $\Pi=\mathsf w_1\mathsf u_2-\mathsf w_2\mathsf u_1$ has degree at most $2n-2$. The value conditions give
$\Pi(t)=0$ for $t\in Z$. At $t\in C$ the value and jet conditions give
\[
 \Pi'(t)=(f_t\mathsf u_1'+\vartheta_t\mathsf u_1)\mathsf u_2+f_t\mathsf u_1\mathsf u_2'
 -(f_t\mathsf u_2'+\vartheta_t\mathsf u_2)\mathsf u_1-f_t\mathsf u_2\mathsf u_1'=0,
\]
with all polynomials evaluated at $t$. So $\Pi$ has at least $|Z|+|C|=2n$ zeros, counted with multiplicity, and
$\Pi=0$.
\end{proof}

The next lemma is the heart of the argument. It is used twice, with all the conditions and with the value conditions
only.

\begin{lemma}[no short pairs]\label{lem:noshort}
Let $N_0\ge1$ and $0\le c_0\le N_0$ be integers, and let $\mathsf u$, $\mathsf w$ be polynomials of degree at most
$\ell$ that satisfy the value conditions on $[0,N_0)$ and the jet conditions on $[0,c_0)$. If
\[
 2\ell+d-2<(N_0-1)+\max(c_0-1,0),
\]
then $\mathsf u=0$.
\end{lemma}
\begin{proof}
Suppose that $\mathsf u\ne0$. Put $\mathsf W(z)=\mathsf w(z+1)\mathsf u(z)-\mathsf w(z)\mathsf u(z+1)$ and
\[
 \mathsf E(z)=\mathsf D(z)\,\mathsf W(z)-\mathsf A(z)\,\mathsf u(z)\,\mathsf u(z+1).
\]
By Taylor's formula $\mathsf W=\sum_{j\ge1}(\mathsf w^{(j)}\mathsf u-\mathsf w\mathsf u^{(j)})/j!$. The term $j=1$ has
degree at most $2\ell-2$, because the coefficients of $z^{2\ell-1}$ in $\mathsf w'\mathsf u$ and in $\mathsf w\mathsf u'$
are both $\ell$ times the product of the leading coefficients. The terms with $j\ge2$ have degree at most $2\ell-2$ too.
Hence $\deg\mathsf E\le2\ell+d-2$.

Now we count zeros. Let $k\ge0$ with $k+1<N_0$, and put $U(z)=\mathsf u(z)\mathsf u(z+1)$. The value conditions at $k$
and $k+1$ give $\mathsf W(k)=\delta(k)U(k)$, so $\mathsf E(k)=(\mathsf D\delta-\mathsf A)(k)\,U(k)=0$. Let moreover
$k+1<c_0$. The jet conditions at $k$ and $k+1$ give $\mathsf W'(k)=\delta(k)U'(k)+\delta'(k)U(k)$. Hence
\[
 \mathsf E'(k)=(\mathsf D'\delta+\mathsf D\delta'-\mathsf A')(k)\,U(k)+(\mathsf D\delta-\mathsf A)(k)\,U'(k)=0 .
\]
So $\mathsf E$ has at least $(N_0-1)+\max(c_0-1,0)$ zeros, counted with multiplicity. This exceeds its degree, and
$\mathsf E=0$.

Let $\mathsf g$ be the greatest common divisor of $\mathsf u$ and $\mathsf w$, and write $\mathsf u=\mathsf g\mathsf u_1$
and $\mathsf w=\mathsf g\mathsf w_1$. Then $\mathsf E=\mathsf g(z)\mathsf g(z+1)\mathsf E_1$, where $\mathsf E_1$ is the
same expression for $(\mathsf u_1,\mathsf w_1)$. So $\mathsf E_1=0$, with $\mathsf u_1\ne0$ and $\mathsf u_1$,
$\mathsf w_1$ coprime. Take a shift $s_0$ of positive order and put $a=-s_0$. Then $\mathsf D(a)=0$, and $\mathsf A(a)$
is $w_{s_0}$, $-w'_{s_0}$ or $2w''_{s_0}$, according to the order, times $\prod_{s\ne s_0}(s-s_0)^{\nu_s}$. So $\mathsf A(a)\ne0$.
The points $a+j$ with $j\in\Z\setminus\{0\}$ are not roots of $\mathsf D$, since distinct shifts in $(0,1]$ differ by
less than $1$. Evaluating $\mathsf E_1=0$ at $a$ gives $\mathsf A(a)\mathsf u_1(a)\mathsf u_1(a+1)=0$.

Suppose first that $\mathsf u_1(a+j)=0$ for some $j\ge1$. Evaluating $\mathsf E_1=0$ at $a+j$ gives
$\mathsf D(a+j)\mathsf w_1(a+j)\mathsf u_1(a+j+1)=0$. Here $\mathsf w_1(a+j)\ne0$ by coprimality, so
$\mathsf u_1(a+j+1)=0$. If $\mathsf u_1(a+1)=0$, induction gives infinitely many roots of $\mathsf u_1$. Suppose next
that $\mathsf u_1(a-j)=0$ for some $j\ge0$. Evaluating $\mathsf E_1=0$ at $a-j-1$ gives
$\mathsf D(a-j-1)\mathsf w_1(a-j)\mathsf u_1(a-j-1)=0$, so $\mathsf u_1(a-j-1)=0$. If $\mathsf u_1(a)=0$, induction
again gives infinitely many roots. Both cases contradict $\mathsf u_1\ne0$.
\end{proof}

\begin{proposition}[corank]\label{prop:corank}
$\dim\mathcal V\le\lfloor d/2\rfloor$. Hence $\corank\Phi_{\mathcal G}(x_0)\le\lfloor d/2\rfloor$.
\end{proposition}
\begin{proof}
Put $\varsigma=\lfloor d/2\rfloor$. If $\varsigma\ge n$ there is nothing to prove, since the right kernel has dimension
at most $n$. Let $\varsigma<n$. By Lemma~\ref{lem:kernelpairs} every nonzero pair has $\mathsf u\ne0$. By
Lemma~\ref{lem:cross} the difference $\deg\mathsf w-\deg\mathsf u$, with $\deg0=-\infty$, is the same for all nonzero
pairs. So one of the two coordinates has the larger degree in every pair. Map each pair to the
coefficients of $z^{n-\varsigma},\dots,z^{n-1}$ in that coordinate. This is a linear map to $\Q^\varsigma$. A pair in its
kernel has both coordinates of degree at most $n-\varsigma-1$. Apply Lemma~\ref{lem:noshort} with $N_0=\bar N$,
$c_0=r$ and $\ell=n-\varsigma-1$. Its condition reads $2n-2\varsigma+d-4<2n-2$, that is $d-2<2\varsigma$, which holds
since $2\lfloor d/2\rfloor\ge d-1$. So $\mathsf u=0$, and the pair is zero. The map is injective, and
$\dim\mathcal V\le\varsigma$. The second statement follows from Lemma~\ref{lem:kernelpairs}.
\end{proof}

\subsection{The choice of the deleted nodes}\label{ssec:nvgeneral}
It remains to see the kernel on the common nodes. At a common node $t$ the coordinates of a right and of a left kernel
vector are $\mathsf u(t)/\omega_Q'(t)$ and $\mathsf u(t)/\omega_R'(t)$, by Lemma~\ref{lem:kernelpairs}.

\begin{lemma}[visibility]\label{lem:visible}
Let $r\ge d-2$. If a pair of $\mathcal V$ has $\mathsf u(t)=0$ for every $t\in C$, then it is zero.
\end{lemma}
\begin{proof}
The value conditions give $\mathsf w(t)=0$ for $t\in C$. So $\omega_C$ divides $\mathsf u$ and $\mathsf w$. Write
$\mathsf u=\omega_C\mathsf u_0$ and $\mathsf w=\omega_C\mathsf w_0$, with degrees less than $n-r=m$. If $m=0$ then
$\mathsf u_0=0$. Let $m\ge1$. For $t\in Z\setminus C$ we have $\omega_C(t)\ne0$, so $\mathsf w_0(t)=f_t\mathsf u_0(t)$.
For $t\in C$ we have $\mathsf u(t)=0$, $\mathsf u'(t)=\omega_C'(t)\mathsf u_0(t)$ and $\mathsf w'(t)=\omega_C'(t)\mathsf
w_0(t)$, with $\omega_C'(t)\ne0$. So the jet condition at $t$ reads $\mathsf w_0(t)=f_t\mathsf u_0(t)$. The pair
$(\mathsf u_0,\mathsf w_0)$ therefore satisfies the value conditions on all of $Z$. Apply Lemma~\ref{lem:noshort} with
$N_0=\bar N=r+2m$, $c_0=0$ and $\ell=m-1$. Its condition reads $2m+d-4<r+2m-1$, that is $r\ge d-2$. So
$\mathsf u_0=0$. Then $\mathsf u=0$, and the pair is zero by Lemma~\ref{lem:kernelpairs}.
\end{proof}

\begin{theorem}[nonvanishing for frames]\label{thm:nvframe}
Let $F$ be a frame, and let $r\ge\max(1,d-2)$ and $m\ge0$. For every $x_0\in\Q$ some member $P_{r,I}$ with
$|I|\le\lfloor d/2\rfloor$ satisfies $P_{r,I}(x_0)\ne0$.
\end{theorem}

\begin{proof}
Let $k$ be the corank of $\Phi_{\mathcal G}(x_0)$. Then $k=\dim\mathcal V\le\lfloor d/2\rfloor$ by
Proposition~\ref{prop:corank}. The map $(\mathsf u,\mathsf w)\mapsto(\mathsf u(t))_{t\in C}$ is injective on
$\mathcal V$, by Lemma~\ref{lem:visible}. Its image is a subspace of $\Q^C$ of dimension $k$. So there is a set
$I\subseteq C$ with $|I|=k$ such that the coordinates in $I$ already determine the pair. By the remark before
Lemma~\ref{lem:visible}, no nonzero right kernel vector and no nonzero left kernel vector vanishes on $I$.

Write $\Phi=\Phi_{\mathcal G}(x_0)$, of size $n$ and rank $n-k$. A linear relation among the columns $Q\setminus I$
is a right kernel vector that vanishes on $I$. So these $n-k$ columns are independent, and they span the column space.
In the same way the rows $R\setminus I$ span the row space. Let $\mathbf z$ be a vector on $Q\setminus I$ with
$\Phi[R\setminus I,Q\setminus I]\,\mathbf z=0$. Every row of $\Phi$ is a combination of the rows $R\setminus I$, so
$\Phi[R,Q\setminus I]\,\mathbf z=0$, and $\mathbf z=0$ by the independence of the columns. Hence
$P_{r,I}(x_0)=\det\Phi[R\setminus I,Q\setminus I]\ne0$.
\end{proof}

For the frames of the first plane $d\le3$, and one deleted node suffices. For the frames $F^{(2)}_{\gamma_2,\gamma_1}$ with $\gamma_1\gamma_2\ne0$
we have $\mathsf D=(z+1)^2(z+\frac12)$ and $\mathsf A=-(\gamma_2+\frac{\gamma_1}2)z-\frac{\gamma_2+\gamma_1}2$, with
$\mathsf A(-1)=\frac{\gamma_2}2\ne0$. For $\gamma_2=0$ we have $\mathsf D=(z+1)(z+\frac12)$ and
$\mathsf A=-\frac{\gamma_1}2$. For $\gamma_1=0$ we have $\mathsf D=(z+1)^2$ and $\mathsf A=-\gamma_2$. So again one
deleted node suffices. For the frames $F^{(3)}_{\gamma_2,\gamma_3}$ of the third plane we have $\mathsf D=(z+1)^3$ and
$\mathsf A=-\gamma_2(z+1)+2\gamma_3$, with $\mathsf A(-1)=2\gamma_3\ne0$ and $d=3$. One deleted node suffices here too.
The formal proof uses the same interpolation argument for every frame, with poles of any finite order.

\subsection{The functions of \eqref{eq:frames}}
\begin{theorem}[selection]\label{thm:selection}
Let $F$ be a function of \eqref{eq:frames}, and consider the alternating geometry of parameter $c$. There is $K$, depending
only on $|\mathcal T|$, with the following property. For every large even $r$ and
every $x_0\in\Q$ some member $P_{r,I}$ with $|I|\le K$ satisfies $P_{r,I}(x_0)\ne0$.
\end{theorem}
\begin{proof}
The function $F_s$ is $\omega$ times the frame on $\{s,1\}$ with $w_1=1$ and $w_s=-1$, so $d=2$. The function $F_\chi$
is $-\frac16F^+_{(2,-3,1)}$, with $d=3$. Multiplying a frame by $\omega\ne0$ multiplies $M$ by $\omega$. So the matrix
$\Phi_{\mathcal G,I}(x_0)$ of $\omega F$ is $\omega$ times that of $F$ at $x_0/\omega$. Theorem~\ref{thm:nvframe} gives the
claim with $K=\lfloor|\mathcal T|/2\rfloor=1$ for $r\ge2$.
\end{proof}

The formal proof of Theorem~\ref{thm:selection} uses a coarser count of the same kind, with $K\le64$. The deduction
needs only that the depth is bounded.

\section{Analytic decay}\label{sec:decay}

In this section we bound $|P_{r,I}(x)|$ for $x$ near $\xi$. The argument is that of OpenAI \cite{OpenAI2026} for square
determinants, with three changes. The determinant has two families of nodes, one for the rows and one for the columns.
The comparison measure is a density on finitely many segments rather than an explicit equilibrium measure. The
inequalities that remain are verified on a finite cover by cells. The result is one theorem for every geometry parameter
$c\le1$ and every function of \eqref{eq:frames}.

\subsection{A contour representation}
Hermite's formula gives $\Lw_F[t,t']=\frac1{2\pi i}\oint F(z)\upsilon_t(z)\upsilon_{t'}(z)\,dz$ with
$\upsilon_t(z)=1/(z-t)$. The contour encloses the nodes and no pole of $F$. Write
$F=\sum_{\varsigma\in\mathcal T}w_\varsigma\psi(z+\varsigma)$ as in \S\ref{sec:construction}. The reflection formula
$\psi(w)=\psi(1-w)-\pi\cot\pi w$ splits $F=\tilde F+E$. Here $\tilde F$ is analytic in the left half-plane and
$O(1/|z|)$ there, and
\[
 E(z)=-\pi\sum_{\varsigma\in\mathcal T}w_\varsigma\cot\pi(z+\varsigma).
\]
The function $E$ is $1$-periodic. Since the weights sum to zero, $E(z)=O(e^{-2\pi|\Im z|})$ for $|\Im z|\ge1$. For
$F_s$ one has $E(z)=\pi[\cot\pi(z+s)-\cot\pi z]$.

Let $\Gamma$ be a polygonal path, symmetric under complex conjugation. It crosses the real axis at a point $x^*<0$ that
is not a pole of $F$, runs through the left half-plane and ends in two rays. The poles of $F$ are the points
$-(i+\varsigma)$ with $i\ge0$ and $\varsigma\in\mathcal T$. Moving the contour to $\Gamma$ picks up the residues of $F$
at the poles in $(x^*,0)$. The part of the integrand with $\tilde F$ integrates to $0$ over $\Gamma$. Hence, for all
integers $t,t'\ge0$,
\begin{equation}\label{eq:gram}
 \Lw_F[t,t']=\int\upsilon_t\upsilon_{t'}\,d\Omega .
\end{equation}
Here $\Omega$ is the complex measure with the mass $-\operatorname{res}_y(F)$ at each pole $y\in(x^*,0)$ of $F$ and the
density $(2\pi i)^{-1}E(z)\,dz$ on $\Gamma$. This is a Gram representation with respect to a measure with finitely many
atoms and an exponentially small density on $\Gamma$. After scaling by $r$, the atoms lie on a segment $[-r_0,0]$ with
density $|\mathcal T|$. The separation condition on $x^*$ is a finite check on the fractional parts of $\varsigma-x^*$
for $\varsigma\in\mathcal T$.

\subsection{Two-family Andr\'eief bound}
For a set $C''\subseteq C$ of common nodes put $\mathcal M_{C''}=\omega\,\Lw_F[C''\sqcup X',C''\sqcup Y']$. Consider a
member with common nodes $C'=C\setminus I$. Put $R'=C'\sqcup X'$, $Q'=C'\sqcup Y'$ and $n_*=|C'|+m$. By multilinearity in
the diagonal,
\begin{equation}\label{eq:expand}
 P_{r,I}(\xi+h)=\sum_{C''\subseteq C'}h^{|C'|-|C''|}\det\mathcal M_{C''} .
\end{equation}
Andr\'eief's identity \cite{Forrester2018Andreief} for the two families $(\upsilon_t)_{t\in R'}$ and
$(\upsilon_{t'})_{t'\in Q'}$ gives
\[
 \det\Lw_F[R',Q']=\frac1{n_*!}\int\det[\upsilon_t(z_i)]\,\det[\upsilon_{t'}(z_i)]\prod_{i=1}^{n_*}d\Omega(z_i).
\]
Cauchy's determinant formula evaluates both factors. We take absolute values. The logarithmic potential theory behind
what follows is in \cite{SaffTotik}. We obtain
\begin{multline*}
 |\det\Lw_F[R',Q']|\le\frac1{n_*!}\int\prod_{i<i'}|z_i-z_{i'}|^2\,\\
 \prod_{\mathcal F\in\{R',Q'\}}\frac{\prod_{t<t'\in\mathcal F}|t'-t|}{\prod_{i,\,t\in\mathcal F}|z_i-t|}\
 \prod_id|\Omega|(z_i).
\end{multline*}
The integrand is the exponential of minus a discrete logarithmic energy. The free points $z_i$ repel each other with
weight $1$. Each node family repels itself with weight $\frac12$ and attracts the free points with weight $1$. The
density $|E|\approx e^{-2\pi|\Im z|}$ acts as an external field. The rows and columns differ only in the interleaved
border. So the two node families have the same macroscopic density. After scaling by $r$, both are
\[
 \nu_c=\mathrm{Leb}|_{[0,1]}+\tfrac12\mathrm{Leb}|_{[1,1+c]},
\]
of mass $|\nu_c|=1+c/2$.

\subsection{The energy certificate}
For a regularisation radius $\epsilon>0$ let $k_\epsilon(z,w)=-\frac12\log(|z-w|^2+\epsilon^2)$. Then $k_\epsilon(z,w)\le-\log|z-w|$.

\begin{lemma}[conditional positive definiteness]\label{lem:cpd}
Let $z_i\in\C$ be finitely many points and $y_i$ real numbers with $\sum_iy_i=0$. Then
$\sum_{i,j}y_iy_jk_\epsilon(z_i,z_j)\ge0$.
\end{lemma}
\begin{proof}
We use Frullani's integral $\log T=\int_0^\infty(e^{-u}-e^{-Tu})\,du/u$ for $T>0$. Together with $\sum_iy_i=0$ it gives
$\sum_{i,j}y_iy_j(-\log(|z_i-z_j|^2+\epsilon^2))=\int_0^\infty\frac{e^{-u\epsilon^2}}u\sum_{i,j}y_iy_je^{-u|z_i-z_j|^2}du$.
Gaussian kernels are positive definite. Indeed, expanding $e^{2u\langle z,z'\rangle}$ in powers and using the binomial
theorem writes the inner sum as a convergent sum of squares.
\end{proof}

A \emph{trial measure} is a probability measure $\sigma$, symmetric under conjugation, carried by finitely many
segments $\mathcal S_i\subset\Gamma\cup[-r_0,0]\cup[0,1]$ with rational endpoints. On each segment it has a density
$\sigma_i(y)\,dy$ in the parameter $y\in[0,1]$ of the segment. Here $\sigma_i$ is a polynomial with rational coefficients,
and $0\le\sigma_i\le\bar\sigma_i$ for a rational $\bar\sigma_i$. We write $\Theta_\sigma=\sum_i\bar\sigma_i/|\mathcal S_i|$
for the sum of the bounds of its densities with respect to arclength.

We compare the free points and the deleted nodes with $|\nu_c|\sigma$ through Lemma~\ref{lem:cpd}. This bounds the
free--free energy from below by a sum of one-point terms and the constant $|\nu_c|^2\cI(\sigma)$. Riemann-sum comparisons
replace the node sums by the potential $U^{\nu_c}$ and the node self-energy by $\cI(\nu_c)$, up to $O(r\log r)$. With the
external field one arrives at the function
\[
 \Upsilon(z)=|\nu_c|\,U^\sigma(z)-U^{\nu_c}(z)+(1-\varepsilon_0)\pi|\Im z|
\]
for a small fixed $\varepsilon_0>0$. Here $U^\sigma(z)=\int\log\frac1{|z-w|}\,d\sigma(w)$ is the logarithmic potential of
$\sigma$, and $U^{\nu_c}$ is that of $\nu_c$. A \emph{certificate} consists of $\sigma$ and rational numbers
$\Upsilon_\Gamma$, $\Upsilon_0$, $J$, $\cI_\sigma$, $\cI_\nu$ with the following properties.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\Upsilon\ge\Upsilon_\Gamma$ on $\Gamma$.
\item $\Upsilon\ge\Upsilon_0$ on $[0,1]$, the scaled position of the deleted common nodes.
\item $J\le\int_{-r_0}^0\min(\Upsilon(x)-\Upsilon_\Gamma,0)\,dx$.
\item $\cI(\sigma)\le\cI_\sigma$ and $\cI(\nu_c)\ge\cI_\nu$.
\end{enumerate}

\begin{theorem}[decay on a neighbourhood]\label{thm:decay}
Let $0<c\le1$. Let $F$ be a function of \eqref{eq:frames} whose poles are separated from $x^*$. Let
$(\sigma,\Upsilon_\Gamma,\Upsilon_0,J,\cI_\sigma,\cI_\nu)$ be a certificate for $\Gamma$ and $\nu_c$. Let $\epsilon>0$,
$\delta_\epsilon\ge\pi\epsilon\,\Theta_\sigma$, $\delta_{\rm m}>0$ and $\delta_J>0$ be rational, and put
\[
 \delta=3|\nu_c|^2\delta_\epsilon+4|\nu_c|^2\delta_{\rm m}+2|\mathcal T|\,\delta_J .
\]
Let $D$ and $\rho$ be rational numbers with
\[
 D\le2(|\nu_c|\Upsilon_\Gamma+|\mathcal T|J)-|\nu_c|^2\cI_\sigma+\cI_\nu-\delta,\qquad
 \rho\ge2(\Upsilon_\Gamma-\Upsilon_0).
\]
Then for every depth $K$, every member of the alternating geometry of parameter $c$ and every real $h$ with
$|h|\le e^{-\rho r}$,
\[
 |P_{r,I}(\xi+h)|\le\exp\bigl(-(D-o(1))r^2\bigr).
\]
\end{theorem}

The loss $\delta$ comes from replacing $\sigma$ by finitely many atoms in the comparison with the free points. The
regularisation radius $\epsilon$ of Lemma~\ref{lem:cpd} and the mesh of the atoms lower $\Upsilon_\Gamma$ by
$|\nu_c|(\delta_\epsilon+\delta_{\rm m})$. They raise $\cI_\sigma$ by $\delta_\epsilon+2\delta_{\rm m}$. Darboux sums for the
integral in (c) lower $J$ by $\delta_J$. Inserted in the expression for $D$, these changes give $\delta$. The tolerances
$\delta_{\rm m}$ and $\delta_J$ may be any positive rational numbers, since the atoms can be taken as fine as needed. In
the certificates of this paper $\epsilon=10^{-12}$ and $\delta<10^{-9}$.

The node energy $\cI(\nu_c)$ is a finite rational combination of the values $\mathcal H(y_k)$, where
$\mathcal H(y)=\frac12y^2\log|y|-\frac34y^2$ and the $y_k$ are the rational differences of the endpoints of the two pieces
of $\nu_c$. The lower bound $\cI_\nu$ is checked with rational enclosures of the logarithms. These come from the series of
$\operatorname{artanh}$ and a reduction to $[1,2)$. The energy $\cI(\sigma)$ is a finite sum of pair energies of
polynomial densities on segments. Each is a closed form of the type polynomial times logarithm plus arctangent, and is
bounded in the same way. The conditions (a)--(c) are statements about $\Upsilon$ on sets of positive measure. They are
proved on a cover by cells.

\subsection{The cover by cells}\label{ssec:slope-cert}
Each of the conditions (a)--(c) is checked on a finite cover by cells with exact rational arithmetic. On a cell, the
potential $U^\sigma$ is split into the contribution of the segments of $\sigma$ near the cell and the rest. A near segment
is bounded by a Taylor polynomial in the cell variable with an explicit remainder. For a cell that meets the line of a
segment beyond its end, the same bound is used for the segment with its orientation reversed. At a corner of $\Gamma$ the
two incident segments are treated together. Far segments are bounded by a multipole expansion with an explicit tail. The
potential $U^{\nu_c}$ is an explicit elementary function, and it is bounded above by monotonicity on the cell.

Some cells end at a breakpoint of $\sigma$, that is, at an endpoint of one of its segments or at a corner of $\Gamma$.
Let $s$ be the distance from the breakpoint along the cell, with $0<s\le S$. The potential of the segments that meet at
the breakpoint is then a polynomial in $s$ plus a term $\sum_mb_ms^m\log s$, up to an explicit remainder. In most cases
the logarithmic part is bounded in absolute value by $\sum_m|b_m|S^m|\log S|$. For the cells on $\Gamma$ of the shifts
$\frac k7$ we use a sharper bound. For $0<t\le1$ and an order $K\ge0$ write
\[
 -\log t=T_K(t)+R_K(t),\qquad T_K(t)=\sum_{k=1}^K\frac{(1-t)^k}k .
\]
Then $0\le R_K(t)\le(1-t)^{K+1}/((K+1)t)$, and the weighted inequality of arithmetic and geometric means gives
\[
 0\le t^mR_K(t)\le\frac{(m-1)^{m-1}(K+1)^K}{(m+K)^{m+K}}\qquad(m\ge1),
\]
with $0^0=1$. We put $t=s/S$ and write $\log s=\log S+\log t$. This bounds each term $b_ms^m\log s$ from below by a
polynomial of degree $m+K$ in $s$, minus a constant. Here $\log S$ is replaced by a rational number within $10^{-11}$ of
it, checked with the enclosures of the logarithm described above. The condition on the cell becomes an inequality for
one polynomial.

For (a) the cells are intervals of the arclength on each edge of $\Gamma$. The bound is proved on a horizontal
neighbourhood of the edge of fixed width. Beyond the last vertex the ray is handled by an analytic tail bound. For (b)
the cells are intervals of $[0,1]$. For (c) the positive part $(\Upsilon-\Upsilon_\Gamma)_+$ is bounded above on each
cell of $[-r_0,0]$ by a constant or a chord. A separate lower bound for $\int_{-r_0}^0\Upsilon(x)\,dx$, together with
$\min(t,0)=t-\max(t,0)$, then gives a lower bound $J$ for the integral in (c).

\begin{proposition}[certified constants]\label{prop:cert}
For each row of Table~\ref{tab:data} there is a trial measure $\sigma$ on a polygon $\Gamma$, with a cover by cells
satisfying the checks above, for which Theorem~\ref{thm:decay} gives the constants $D$ and $\rho$ of the table. For the
second plane the certificate is that of the reference frame of \S\ref{ssec:decaydouble}.
\end{proposition}

All inequalities are verified by the Lean kernel, as described in Section~\ref{sec:lean}. The certificate data are the
polygon, the density $\sigma$ and the cells. They were computed with floating-point optimisation and interval arithmetic
in Arb \cite{Arb}. Lean checks them with rational arithmetic only. The data play no role in the proof beyond satisfying these
checks.

\begin{remark}[how good a certificate can be]\label{rem:certlimit}
For an exponent $\mu_0$ the certificate meets $\mu_0$ exactly when $\mu_0(D-\Lambda)-\rho\ge0$. This quantity is a concave function
of $\sigma$. Its maximum over all probability measures on $\Gamma\cup[-r_0,0]\cup[0,1]$ is attained at a measure
$\sigma^*$. For this measure $|\nu_c|\sigma^*$ is the weighted equilibrium measure of the constrained energy problem on
this set, with the external field $(1-\varepsilon_0)\pi|\Im z|-U^{\nu_c}$ and the upper constraint $|\mathcal T|\,dx$ on
the segment \cite{SaffTotik}. Weak duality expresses the deficit of any certificate as a sum of nonnegative terms. The
first is the energy of $2\mu_0|\nu_c|(\sigma-\sigma^*)$. This is the difference between $2\mu_0|\nu_c|\sigma$ and the optimal
dual measure $2\mu_0|\nu_c|\sigma^*$. So a certificate close to the best possible one must be close to $\sigma^*$ in energy.
Then $\Upsilon-\Upsilon_\Gamma$ is a small ripple on the support of $\sigma^*$. This is why a pointwise verification on a
cover is needed. This remark is not used in any proof and is not part of the formalization.
\end{remark}

\subsection{Node removal and the neighbourhood}
The argument applies to every subset $C''\subseteq C'$ of the common nodes. Removing common nodes turns them into points
of the configuration that are not integrated over. Only common nodes can be removed. A node removed from one family only
would leave an uncancelled term of weight $\frac12$. By condition (b) one obtains
\[
 |\det\mathcal M_{C''}|\le\exp\bigl(-(D-o(1))r^2+\rho r\,|C'\setminus C''|\bigr),
\]
uniformly in $C''$. Insert this into \eqref{eq:expand} with $|h|e^{\rho r}\le1$. The sum has at most
$2^{|C'|}=e^{O(r)}$ terms, each at most $e^{-(D-o(1))r^2}$. This gives Theorem~\ref{thm:decay}. The deletion of at most
$K$ common nodes in a member changes the energy by $O(r)$.

\subsection{Frames with several terms and multiple poles}\label{ssec:decaydouble}
For a frame of \S\ref{ssec:frames} with all orders at most $1$ the argument above applies verbatim, with $|\mathcal T|=|S|$.
It reads the frame only through the source bound $|E(z)|\le C_Ee^{-2\pi|\Im z|}$ on $\Gamma$, through the positions of
the poles and through the bound on the atom masses. The weights enter only through $C_E$ and the atom masses. A change of
these constants multiplies each term of Andr\'eief's integral by at most $e^{O(r)}$, which is $e^{o(r^2)}$. So a
certificate for a set of shifts serves every frame on those shifts.

This includes the frames with a shift of order $0$. The heads of such a shift carry atoms of mass zero. The integrand
of the bound for $|\det\Lw_F[R',Q']|$ is nonnegative, and the integral over $|\Omega|$ only loses the terms in which a
free point sits at one of these heads. So the bound obtained with all $|S|$ shifts still holds. The construction itself
is unchanged. Only the number $\xi$ loses the term of that shift. We use this for the first plane in
Section~\ref{sec:plane1}, and for the second plane at the multiples of $\zeta(3)$ and of $\pi^2$.

At a pole of higher order the Gram representation carries derivatives. Write
\[
 E(z)=-\pi\sum_sw_s\cot\pi(z+s)+\pi^2\sum_s\frac{w'_s}{\sin^2\pi(z+s)}-2\pi^3\sum_s\frac{w''_s\cos\pi(z+s)}{\sin^3\pi(z+s)},
\]
and let $\Gamma$ cross the negative axis at $x^*$, with heads $x_{s,n}=-s-n>x^*$.

\begin{lemma}[Gram formula]\label{lem:gramjet}
For nonnegative integers $t,t'$, with $g=\upsilon_t\upsilon_{t'}$,
\[
 \Lw_F[t,t']=\frac1{2\pi i}\int_\Gamma g\,E\,dz-\sum_{s,n}\bigl(w'_sg'(x_{s,n})-w_sg(x_{s,n})-w''_sg''(x_{s,n})\bigr).
\]
\end{lemma}
\begin{proof}
Put $\tilde F(z)=\sum_s(w_s\psi(1-s-z)-w'_s\psi'(1-s-z)+w''_s\psi''(1-s-z))$. The reflection formula
$\psi(1-w)=\psi(w)+\pi\cot\pi w$ and its first two derivatives give $F=\tilde F+E$. The residues of
$F\upsilon_t\upsilon_{t'}$ at $t$ and $t'$ give the L\"owner entry, also for $t=t'$. At a head, $\psi$ has residue $-1$,
$\psi'$ has principal part $(z-x_{s,n})^{-2}$ and $\psi''$ has principal part $-2(z-x_{s,n})^{-3}$. This gives the atom
terms. The function $\tilde F$ is holomorphic to the left of $\Gamma$ and $O(1/|z|)$ there by the balance, so its
integral against $\upsilon_t\upsilon_{t'}$ vanishes. The function $E$ decays like $e^{-2\pi|\Im z|}$, again by the
balance.
\end{proof}

The atom term at a double head is a symmetric bilinear form of rank two in the row and column functions, and it splits
into two rank-one terms. For functions $g$ and $h$ put $\hat g=g'-\frac{w_s}{2w'_s}g$ and define $\hat h$ likewise. Then
\begin{equation}\label{eq:rankone}
 -w'_s(gh)'+w_sgh=-\frac{w'_s}2\bigl[(g+\hat g)(h+\hat h)-(g-\hat g)(h-\hat h)\bigr].
\end{equation}
So the measure $\Omega$ of \eqref{eq:gram} is replaced by a real measure on a parameter space with two labels at each
double head, carrying the weights $-w'_s/2$ and $w'_s/2$, and one label at each simple head. Andr\'eief's identity holds on any
measure space, so it writes every minor of $\Lw_F$ as an integral of products of two determinants. A repeated label
gives two equal rows, so its term vanishes.

The same holds at a head of order $w=3$. Write the principal part of $F$ at the head as $\sum_{j\le w}c_j(z-x)^{-j}$.
The atom term is then $-\sum_{i,j\ge0}B_{ij}\,g^{(i)}(x)h^{(j)}(x)$ with $B_{ij}=c_{i+j+1}/(i!\,j!)$ and $c_j=0$ for $j>w$.
The symmetric matrix $B$ of size $w$ vanishes below its antidiagonal, and its antidiagonal entries are nonzero
multiples of $c_w$. So $\det B\ne0$, and over $\Q$ the form $B$ is a sum $\sum_{l=1}^w\lambda_l\,\ell_l\ell_l^{\top}$ of
$w$ rank-one terms, with $\lambda_l\ne0$. This gives $w$ labels at the head, with the functions
$\sum_j\ell_{l,j}g^{(j)}(x)$ and the weights $-\lambda_l$. For the frames of the third plane the head $-n$ has
$c_1=0$, $c_2=\gamma_2$ and $c_3=-2\gamma_3$, so
\[
 B=\begin{pmatrix}0&\gamma_2&-\gamma_3\\ \gamma_2&-2\gamma_3&0\\ -\gamma_3&0&0\end{pmatrix},\qquad \det B=2\gamma_3^3\ne0 .
\]
For $w=2$ this is \eqref{eq:rankone}.

The determinants now contain derivatives of Cauchy kernels at the heads of order at least $2$, which we call
\emph{multiple heads}. We compare them with a frame that has only simple poles. A \emph{reference frame} for $F$ is a
frame $\mathcal R$ with simple poles on a set of shifts $S_{\mathcal R}$ with the following properties. It contains every
shift of $F$ of positive order. For each shift $s$ of order $w\ge2$ it contains $w-1$ further shifts, the \emph{helpers}
of $s$. Their heads lie on the same side of $x^*$ as those of $s$, at distances $\delta$ from them with
$\frac14\le\delta\le\frac12$, and at mutual distances at least $\frac14$. It may contain further shifts. The poles of
$S_{\mathcal R}$ are separated from $x^*$. For every frame $F^{(2)}_{\gamma_2,\gamma_1}$ we take the shifts $1$,
$\frac34$, $\frac12$, with heads $-n$, $-n+\frac14$, $\frac12-n$ for $n\ge1$, and the helper $\frac34$ of the shift
$1$. This also serves $\gamma_2=0$, where all orders are at most $1$, and $\gamma_1=0$, where the shift $\frac12$ has
order $0$. For the frames $F^{(3)}_{\gamma_2,\gamma_3}$ of the third plane we take the same shifts $1$, $\frac34$,
$\frac12$. Now $\frac34$ and $\frac12$ are both helpers of the shift $1$, at distances $\frac14$ and $\frac12$. In the
separate proof for $\zeta(3)$ in \S\ref{ssec:zeta3} we take for $F^{(2)}_{1,0}$ the shifts $1$, $\frac12$ of the
function $F_{1/2}$, with the helper $\frac12$.

Each label of Andr\'eief's integral now has a \emph{reference point}. For a point of $\Gamma$ it is the point itself.
For a simple head it is the head, which is a head of $\mathcal R$. For the $w$ labels at a multiple head $x_{s,n}$ they
are $x_{s,n}$ and the heads $x_{s^*,n}$ of the helpers $s^*$ of $s$. Distinct labels have distinct reference points. In
our frames the only shift of order at least $2$ is $1$, so the multiple heads are the points $-n$ with $n\ge1$.

\begin{lemma}[jets]\label{lem:jet}
Let $k=O(r)$. Let $t_1,\dots,t_k$ be distinct integers in $[0,\bar N)$, and let $z_1,\dots,z_k$ be an injective list of
labels. Each label is a point of $\Gamma$ or a head of $F$ in $[x^*,0]$, and each multiple head may occur with any of
its labels. Let $\phi_l$ be the function attached to $z_l$, that is $\upsilon_t(z_l)$ for a point of $\Gamma$ or a
simple head, and the combination $\sum_j\ell_{l,j}\upsilon_t^{(j)}$ at the head for a label of a multiple head. Let
$x^0_l$ be the reference point of $z_l$. Then
\[
 \bigl|\det[\phi_l(t_i)]\bigr|\le e^{O(r\log r)}\,\bigl|\det[(x^0_l-t_i)^{-1}]\bigr| ,
\]
where the implied constant depends only on $\Gamma$, on $\mathcal R$ and on the weights of $F$.
\end{lemma}
\begin{proof}
A row at a multiple head is $\sum_j\ell_{l,j}\upsilon_t^{(j)}$ at the head, with fixed rational coefficients
$\ell_{l,j}$ and $j\le2$. Give each label of a multiple head its own variable $y_l$, and keep the other labels fixed at
their points. By multilinearity the determinant is $\prod_l\bigl(\sum_j\ell_{l,j}\partial_{y_l}^j\bigr)$, over these labels,
applied to the Cauchy determinant $\det[(y_l-t_i)^{-1}]$ and evaluated at the heads. The multiple heads are at
distance at least $1$ from the nodes. So Cauchy's estimate on circles of radius $\frac18$, one variable at a time,
bounds the determinant by $\prod_l\sum_j|\ell_{l,j}|\,j!\,8^j=e^{O(r)}$ times the supremum of the Cauchy determinant over
the polydisc. On the polydisc a label of a multiple head is within $e_l$ of its reference point, where $e_l=\frac18$ for
the label at $x_{s,n}$ and $e_l=\delta+\frac18$ for the label at a helper head at distance $\delta$. So
$e_l\le\frac58$. All other labels have $e_l=0$.

Compare each factor of Cauchy's product formula
\[
 \bigl|\det[(y_l-t_i)^{-1}]\bigr|=\frac{\prod_{l<l'}|y_l-y_{l'}|\prod_{i<i'}|t_i-t_{i'}|}{\prod_{l,i}|y_l-t_i|}
\]
with its value at the reference points. The labels of one multiple head stay at mutual distance at most $\frac14$,
and their reference points are at mutual distance at least $\frac14$. So their factors do not increase. For any other pair of
labels put $d_{ll'}=|x^0_l-x^0_{l'}|>0$. Then $|y_l-y_{l'}|\le d_{ll'}(1+e_l/d_{ll'})(1+e_{l'}/d_{ll'})$. For a node
$t_i$ we have $|x^0_l-t_i|\le|y_l-t_i|(1+e_l/|y_l-t_i|)$, and $|y_l-t_i|\ge t_i+\frac78$. Hence the logarithm of the
ratio is at most the sum of $e_l/d_{ll'}$ over pairs, plus the sum of $e_l/(t_i+\frac78)$ over the moved labels $l$ and
the nodes. Fix a moved label $l$. The reference heads are distinct points of a lattice $\frac1{q_{\mathcal R}}\Z$ in an
interval of length $O(r)$. So the sum of $1/d_{ll'}$ over head labels $l'$ is $O(\log r)$, and so is the sum over the
nodes. Now fix a label at a point $z$ of $\Gamma$. The heads lie at distance at least a constant $\delta_0>0$ from
$\Gamma$, by the separation of the poles from $x^*$. So the sum of $e_l/|x^0_l-z|$ over the moved labels $l$ is again
$O(\log r)$. This is the case of mixed configurations, of heads with free points on $\Gamma$. A bound by a constant
factor for each such pair would give $e^{O(r^2)}$, so the logarithmic sum matters here. In total the exponent is
$O(k\log r)=O(r\log r)$.
\end{proof}

\begin{theorem}[decay for frames]\label{thm:decayframe}
Let $F$ be a frame and $\mathcal R$ a reference frame for it. If all orders of $F$ are at most $1$, $\mathcal R$ may be
$F$ itself. Suppose that $\mathcal R$ has a certificate for $\Gamma$ and $\nu_c$ as in Theorem~\ref{thm:decay}, with
$|\mathcal T|$ the number of shifts of $\mathcal R$. Then the conclusion of Theorem~\ref{thm:decay} holds for every
member of the alternating geometry of parameter $c$ for $F$, with the same $D$ and $\rho$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:gramjet}, the rank-one splittings and Andr\'eief's identity, each minor is an integral over the labels of
products of two determinants, one for the rows and one for the columns. Lemma~\ref{lem:jet} bounds each of them by the
Cauchy determinant at the reference points, at a cost $e^{O(r\log r)}=e^{o(r^2)}$. The label weights are bounded and
$|E|\le C_Ee^{-2\pi|\Im z|}$. Distinct labels have distinct reference points, all of them heads of $\mathcal R$ or points
of $\Gamma$. So the integral is at most $e^{o(r^2)}$ times the integral of the energy argument above for $\mathcal R$, in
which every head of $\mathcal R$ carries an atom of bounded mass. Those are the only inputs of that argument.
\end{proof}

The certificate of the second plane is that of the reference frame $(1,\frac34,\frac12)$, with $|\mathcal T|=3$. It serves
every frame $F^{(2)}_{\gamma_2,\gamma_1}$, including $\gamma_2=0$ and $\gamma_1=0$. The certificate of the third plane
is another certificate for the same reference frame, for its own geometry parameter. The certificate of the separate
proof for $\zeta(3)$ is that of the function $F_{1/2}$, with $|\mathcal T|=2$. It is the certificate of the row for
$\pi^2$.

\section{The first plane}\label{sec:plane1}

In this section we prove Theorem~\ref{thm:plane1} and parts (iii)--(v) of Theorem~\ref{thm:points1}. We use the frames
$F^\pm_{\vec w}$ of \S\ref{ssec:frames} with the alternating geometry of parameter $c=\frac16$, so $\alpha=\frac1{12}$
and $m=\lceil r/12-\frac12\rceil$. The only exception is the pair $\Lt\pm\frac{\pi^2}{18}$, for which we take
$c=\frac14$. The point of the section is that the denominator exponent and the decay certificate do not depend on the
weights $\vec w$, and that a weight zero is allowed. Nonvanishing is Theorem~\ref{thm:nvframe} with $d\le3$, so one
deleted node suffices.

\subsection{Polar data}
Fix a frame $F^\pm_{\vec w}$ with integer weights. Let $\varrho=2$ on $S^+$ and $\varrho=1$ on $S^-$. For $j\ge1$ the
increment is
\[
 \delta(j-1)=\frac{3w_\pm}{3j-\varrho}+\frac{2w_{1/2}}{2j-1}+\frac{w_1}j ,
\]
and $-\delta'(j-1)=\frac{9w_\pm}{(3j-\varrho)^2}+\frac{4w_{1/2}}{(2j-1)^2}+\frac{w_1}{j^2}$. Let $p\ge5$ be a prime with
$3\bar N<p^2$. Call an integer $t$ \emph{singular} at $p$ if $p$ divides $t(3t-\varrho)(2t-1)$. The singular integers form
the three lattices $p\Z$, $k_A+p\Z$ and $k_B+p\Z$, where $k_A\in[1,p)$ solves $3k_A\equiv\varrho\pmod p$ and
$k_B=\frac{p+1}2$. We write $k_p=\min(k_A,k_B)$ for the first singular index. Then $k_A/p\to\kappa_A$ with
\[
 \kappa_A=\tfrac13\ \text{on } S^+,\ p\equiv1\ (6)\ \text{and on } S^-,\ p\equiv5\ (6),\qquad
 \kappa_A=\tfrac23\ \text{otherwise},
\]
and $\kappa_B=\frac12$. Passing from $S^+$ to $S^-$ exchanges the two classes of primes modulo $6$.

\begin{lemma}[polar data]\label{lem:poledata}
For every frame on $S^\pm$ with integer weights and every $1\le j\le\bar N$, the increment above has $p$-adic valuation at
least $-1$, and its derivative at least $-2$. If $j$ is not singular, both are $p$-integral.
\end{lemma}
\begin{proof}
Each of $j$, $3j-\varrho$ and $2j-1$ is smaller than $3\bar N<p^2$. So its valuation is at most $1$, and it is $0$ if $j$ is
not singular. The weights are integers.
\end{proof}

The lemma uses nothing about the weights but their integrality. If $p$ divides a weight, the corresponding pole may
disappear, and the lemma still holds since it gives only lower bounds. A weight zero, as for the frames with $w_\pm=0$, is
the case where $p$ divides the weight for every $p$. The singular indices of that shift are still counted, which only
weakens the bounds below. Rational weights are cleared first. Multiplying a
frame by a nonzero integer multiplies $\xi$ by that integer, which does not change $\mu$.

\subsection{Local bounds for every frame}
For distinct nodes $t$ and $t'$ put
\[
 W(t,t')=\mathbf 1[\text{a singular index lies in }(\min(t,t'),\max(t,t')]]+\mathbf 1[p\mid t-t'],
\]
and put $W(t,t)=2\cdot\mathbf 1[t\ge k_p]$. By Lemma~\ref{lem:poledata}, the entry of $\Phi_{r,I}$ at $(t,t')$ has Gauss
valuation at least $-W(t,t')$. Lemma~\ref{lem:trop} then applies with this $W$. We use four facts about $W$: $W\le2$,
$W(t,t')\le1$ if $t\ne t'$ and $p\nmid t-t'$, $W(t,t')=0$ if $t\ne t'$ are both below $k_p$, and $W(t,t)=0$ if
$t<k_p$.

\begin{proposition}\label{prop:planelocal}
Let $p\ge5$ be a prime with $3\bar N<p^2$. For every frame on $S^\pm$ and every member, $e_p(r,I)$ is at most each of
the following, under its condition.
\begin{center}
{\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lp{0.55\textwidth}p{0.25\textwidth}@{}}
\toprule
 & bound & condition\\
\midrule
(T1) & $2r+2m$ & none\\
(T1$'$) & $2r+2m-\|m\|_p$ & none\\
(D2) & $2r-2(k_p+p-r)_++2m+(\min(\bar N,p+k_p)-r)_+$ & $2m<p\le r$\\
(D4) & $2(r-\min(k_p,r))+2m+(\bar N-p)_+$ & $p>r$\\
(D6) & $(\bar N-k_p)_+$ & $p\ge\bar N$, $k_p\ge r$\\
(W) & $2r+2m-(t_2-t_1)$ for each window of Theorem~\ref{thm:window} & as there\\
\bottomrule
\end{tabular}}
\end{center}
In (W) the cuts are the three lattices of singular indices and the residue of $r$.
\end{proposition}
\begin{proof}
(T1) and (T1$'$) are proved as in \S\ref{sssec:trop}. For the others we give potentials, with one function $u$ used on
rows and on columns. For (D2), $u=0$ on the common nodes $t<k_p$ with $t+p\ge r$, $u=1$ on the other common nodes,
and $u(t)=1+\mathbf 1[t-p<k_p]$ on the border. For (D4), $u(t)=\mathbf 1[t\ge k_p]$ on the common nodes and
$u(t)=1+\mathbf 1[t\ge p]$ on the border. For (D6), $u=0$ on the common nodes and $u(t)=\mathbf 1[t\ge k_p]$ on the
border. In each case the four facts give $W\le u\oplus u$ entrywise, and the sums are the stated values. For (W), the
proof of Theorem~\ref{thm:window} uses the function only through Lemma~\ref{lem:poledata} and the cuts. Between two
consecutive cuts the step function $V$ and the diagonal residues are constant, which is what the translation of
kernel vectors needs. No relation among the weights is used.
\end{proof}

None of these bounds reads the weights. They depend on $(r,m,p)$ and on the class of $p$ modulo $6$ only.

\subsection{The denominator exponent}
Homogenise as in \S\ref{ssec:profiles}, with $k_A\mapsto\kappa_A\theta$, $k_B\mapsto\kappa_B\theta$ and $\theta=p/r$. Let
$\varphi_1$ and $\varphi_2$ be the minima of the homogenised bounds of Proposition~\ref{prop:planelocal} for
$\kappa_A=\frac13$ and $\kappa_A=\frac23$, with the windows for $n\le32$. Put $t_0=\alpha/33$ and
\[
 \Lambda^*=(2+2\alpha)\,t_0+\frac12\int_{t_0}^{9}(\varphi_1+\varphi_2)\,d\theta .
\]
On the strips $(\frac\alpha{n+1},\frac\alpha n]$ with $1\le n\le32$ only (T1), (T1$'$) and the windows with
$n=\lfloor m/p\rfloor$ act. There the profile has the closed form described after Theorem~\ref{thm:planecontent}. On
$(\alpha,9]$ it is piecewise affine with finitely many pieces. So $\Lambda^*$ is a rational number, and
\[
 \Lambda^*=3.22274274961\ldots
\]
Primes of the classes $1$ and $5$ modulo $6$ each have density $\frac12$, and $S^-$ exchanges them. So $\Lambda^*$ serves
the frames on both shift sets $S^+$ and $S^-$. Above $\theta=\frac72$ both profiles vanish.

\begin{theorem}[denominators on the first plane]\label{thm:planecontent}
For every frame on $S^\pm$, every $\epsilon>0$ and every even $r\ge R(\epsilon)$, every member satisfies
$\log\den P_{r,I}\le(\Lambda^*+\epsilon)r^2$. The threshold $R(\epsilon)$ does not depend on the frame.
\end{theorem}
\begin{proof}
Take the product over primes of the bounds of Proposition~\ref{prop:planelocal}. For the primes with $p^2\le3\bar N$, and for
$2$ and $3$, every entry has valuation at least $-2\log(3\bar N)/\log p$. These primes contribute $O(r^{3/2})$. Each
bound is built from affine functions of $r$, $m$, $p$, $k_A$, $k_B$ and $p\lfloor r/p\rfloor$ by $\max$, $\min$ and
truncation, with bounded coefficients. So it differs from $r$ times its homogenisation by a bounded amount. Each
integer condition differs from its homogenised form only for $p$ in an interval of bounded length, where (T1) costs
$O(r\log r)$. The prime number theorem in progressions modulo $6$ then gives the claim, as in
Theorem~\ref{thm:content}. For the primes $p\le t_0r$ we use (T1), which gives $(2+2\alpha)t_0r^2$. On the strips
$\theta\le\alpha$ the content is an instance of Theorem~\ref{thm:periodic} for $\alpha=\frac1{12}$, with $K_0=2+2\alpha$. The
bounds acting there are closed under translation: (T1) and (T1$'$) grow by $12\nu K_0p$ under the translation of order
$\nu$, and it takes the window with $n=\lfloor m/p\rfloor$ to the window with $n+\nu$. So the table is checked on one
period of $1/\theta$, and its translates give the pieces of the other strips.
\end{proof}

On $\theta\le\alpha$ the profile has a closed form. Only (T1), (T1$'$) and the windows act there. Put $s=1/\theta$. Then
$\varphi(\theta)=2+2\alpha-\theta\,\Gamma_\kappa(s)$. Here $\Gamma_\kappa(s)$ is the larger of $\|\alpha s\|$ and the
longest gap of the lattice $\{0,\kappa_A,\kappa_B\}+\Z$ inside a window. The window is determined by the fractional
parts of $s$ and $\alpha s$. This function has period $12$ in $s$, as Theorem~\ref{thm:periodic} predicts. The table
has $82$ cells per class on one period.

\subsection{Decay}
Let $\Gamma$ be the polygon of the formal proof for the alternating geometry of parameter $\frac16$. It crosses the real
axis at a point $x^*$ with $x^*\equiv\frac14\pmod1$ for the frames on $S^+$ and $x^*\equiv\frac34\pmod1$ for those on
$S^-$. In both cases $x^*$ is at distance at least $\frac14$ from the poles of the shifts. The scaled cover is the same
for both.

\begin{proposition}\label{prop:planecert}
There is a trial measure with $25$ polynomial pieces on $\Gamma$, with a cover by cells satisfying the checks of
\S\ref{ssec:slope-cert} with $\varepsilon_0=10^{-6}$ and $|\mathcal T|=3$, for which Theorem~\ref{thm:decay} gives
\begin{gather*}
 D=\frac{99853629795114224867}{28125000000000000000}=3.55035\ldots,\\
 \rho=\frac{33845462710966783}{5\cdot10^{15}}=6.76909\ldots
\end{gather*}
\end{proposition}

The certificate contains no weight. By \S\ref{ssec:decaydouble} the decay estimate therefore holds for every frame on
$S^+$ and on $S^-$ with these $D$ and $\rho$, also when one weight is zero. The weights change only the threshold in $r$.

\subsection{Proof of Theorem~\ref{thm:plane1}}
Let $a$ and $b$ be rationals, not both zero. By Lemma~\ref{lem:planeconst} there is a frame on $S^+$ or $S^-$ whose
number $\xi$ is a nonzero rational multiple of $a\Lt+b\pi^2$. For $a=0$ it is the frame $F^+_{(0,3,-3)}$, whose shift
$\frac13$ has weight zero. Theorem~\ref{thm:planecontent} gives the denominators with $\Lambda^*$, and
Proposition~\ref{prop:planecert} gives the decay. Both hold for every frame on $S^\pm$, including those with a weight
zero. Theorem~\ref{thm:nvframe} gives nonvanishing with one deleted node, since $d\le3$. For $a=0$ the frame has two
poles per period, and the argument is that of two digamma terms. The deduction of Theorem~\ref{thm:deduction} at the
even scales gives
\[
 \mu(\xi)\le\frac\rho{D-\Lambda^*}=20.66213\,7\ldots<\MuPlaneA .
\]
The strict inequality gives the bound $|a\Lt+b\pi^2-p/q|>q^{-\MuPlaneA}$ for all large $q$, and in particular the
irrationality.\qed

The thresholds depend on $(a,b)$ through the height of the weights. No uniformity in $(a,b)$ is claimed.

\subsection{Level returns}\label{ssec:levels}
At special weights the partial sums of the increment return to an earlier level, and then more entries are
$p$-integral than Proposition~\ref{prop:planelocal} uses. Fix a frame on $S^\pm$, a class of primes modulo $6$, and a prime
$p\ge7$ with $3\bar N<p^2$ and $2m<p$. Every singular index $t\le\bar N$ has $3t-\varrho$, $2t-1$ or $t$ equal to $p$ times an
integer prime to $p$ and smaller than $p$. Hence
\[
 f_t=\frac{V(t)}p+(\text{a $p$-integer}),\qquad M[t,t]=\frac{U(t)}{p^2}+(\text{a $p$-integer}),
\]
where the \emph{level} $V(t)$ and $U(t)$ are rational numbers. They are sums of the terms
$\frac{3w_\pm}{3l+n}$, $\frac{2w_{1/2}}{2l+1}$, $\frac{w_1}{l+1}$, respectively of their squared analogues with a
sign, over the singular indices up to $t$. Here $n\in\{1,2\}$ is fixed by the class. So $V$ and $U$ are
constant between consecutive singular indices, and they depend on $p$ only through the class. Along the first period
$V$ steps by the residues at the three poles. On $S^+$, for $p\equiv1\pmod6$, the poles come in the order $k_A$, $k_B$,
$p$ with residues $3w_+$, $2w_{1/2}$, $w_1$, so the level after two poles is $3w_++2w_{1/2}$. It is $0$ exactly for the
frames whose number is a multiple of $\Lt$. For $p\equiv5\pmod6$ the order is $k_B$, $k_A$, $p$ with residues
$2w_{1/2}$, $\frac32w_+$, $w_1$. A frame for which a partial sum of these residues vanishes has a \emph{level return}.
The frames $(2,-1,-1)$, $(1,-2,1)$ and $(4,-3,-1)$ have level returns, with $w_{1/2}+\frac{w_+}2=0$,
$2w_++w_{1/2}=0$ and $2w_{1/2}+\frac32w_+=0$.

\begin{lemma}[period sums]\label{lem:periodsums}
Let $t'=t+sp$ with $1\le s<p$. Then $f_{t'}-f_t=(V(t')-V(t))/p+\Delta$ with $v_p(\Delta)\ge1$.
\end{lemma}
\begin{proof}
The polar terms give $(V(t')-V(t))/p$ exactly. For each shift, every block of $p$ consecutive indices runs once
through the residues modulo $p$. The nonpolar terms of a block therefore contribute a multiple of
$\sum_{v\in\F_p^\times}v^{-1}\equiv0\pmod p$.
\end{proof}

So two congruent nodes at the same level have a $p$-integral entry, not one of valuation $-1$. A second saving comes
from row operations inside a residue class. Let $t$ be a border node and $\hat t<t$ a common node with $t-\hat t=jp$.
Suppose that $V(t)\ne V(\hat t)$, $U(\hat t)\ne0$, and that
\[
 \lambda_t=\frac{V(t)-V(\hat t)}{j\,U(\hat t)}
\]
satisfies $\lambda_t\ne1$ and has no prime factor larger than $5$ in its denominator. Then $\lambda_t$ is $p$-integral.
We call $(t,\hat t)$ a \emph{pivot pair}, and we put $V^*(t)=(V(t)-\lambda_tV(\hat t))/(1-\lambda_t)$. Pivot pairs whose
border node is a column are defined in the same way. Each border node lies in at most one pivot pair, and $V^*=V$ on
the nodes in no pair. Define weights $W'$ on rows times columns as follows, for a row node $t$ and a column node $t'$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For $t\not\equiv t'\pmod p$, $W'(t,t')=\mathbf 1[V^*(t)\ne V^*(t')]$.
\item For a pivot pair, the entry at the border node and its common node has $W'=0$.
\item For other $t\equiv t'$, $W'(t,t')$ is the largest $W_0(t_1,t_1')$ with $t_1$ equal to $t$ or its common node and
 $t_1'$ equal to $t'$ or its common node. Here $W_0(t_1,t_1')=2\cdot\mathbf 1[V(t_1)\ne V(t_1')]$ for $t_1\ne t_1'$, and
 $W_0(t_1,t_1)=2\cdot\mathbf 1[U(t_1)\ne0]$.
\end{enumerate}

\begin{lemma}[levels]\label{lem:levels}
If nonnegative numbers $u$ on the rows and $u'$ on the columns satisfy $W'\le u+u'$ entrywise, then
$e_p(r,I)\le\sum u+\sum u'+2|I|$ for every member.
\end{lemma}
\begin{proof}
Subtract $\lambda_t$ times the row of $\hat t$ from the row of $t$ for every pivot pair, and likewise for columns. The
pivots are common nodes, which are never modified themselves, so these operations are unimodular and the determinant is
unchanged as a polynomial in the variable $x$. It suffices to bound the Gauss valuation of each new entry from below by
$-W'$. For congruent $t\ne t'$ without pivots, Lemma~\ref{lem:periodsums} gives
$M[t,t']=(V(t')-V(t))/(sp^2)+\Delta/(sp)$ with $t'-t=sp$, so the valuation is at least
$-2\cdot\mathbf 1[V(t)\ne V(t')]$. With pivots the entry is a combination of at most four such entries with
$p$-integral coefficients, which gives (iii). For a pivot pair the entry is $M[t,\hat t]-\lambda_t(M[\hat t,\hat t]+x)$.
The terms of order $p^{-2}$ cancel by the choice of $\lambda_t$, the rest is $p$-integral, and the variable has the
$p$-integral coefficient $-\lambda_t$. This is (ii). For $t'\not\equiv t$ write
$\frac1{t'-t}=\frac1{t'-\hat t}+\frac{jp}{(t'-\hat t)(t'-t)}$. Then
\[
 M[t,t']-\lambda_tM[\hat t,t']=\frac{(1-\lambda_t)(V(t')-V^*(t))}{p\,(t'-\hat t)}+(\text{a $p$-integer}),
\]
since $t'-\hat t$ and $t'-t$ are units. If $t'$ is pivoted too, the same identity applied to its column gives the leading
term $(1-\lambda_t)(1-\lambda_{t'})(V^*(t')-V^*(t))/(p(t'-\hat t))$. This is (i). Finally, let a common node be deleted.
Since $2m<p$, each residue class contains at most one border node. So the deleted node is the common node of at most one
pivot pair. That pair is undone. This raises the weights of the border line off its fibre by at most $1$, and does not
raise its weights in the fibre. Raising the potential of that line by $1$ restores $W'\le u+u'$. So each deleted node
costs at most $1$, within the allowance $2|I|$.
\end{proof}

The bound of Lemma~\ref{lem:levels} with no pivot pairs is already better than Lemma~\ref{lem:trop} at a level return.
The pivots add more. They are the assignment form of the rank of the reduction modulo $p$ on the fibres where the
level returns. For instance, take the frame $(2,-1,-1)$ on $S^+$ and $p\equiv5\pmod6$. The poles fall at about $\frac
p2$, $\frac{2p}3$, $p$, $\frac{3p}2$, with residues $-2$, $3$, $-1$, so $V$ returns to $0$ at $p$. A border node in
$[\frac{3p}2,\frac{5p}3)$ has level $-\frac23$. Its common node in $[\frac p2,\frac{2p}3)$ has level $-2$ and $U=4$. Then
$\lambda=\frac13$ and $V^*=0$, so after the row operation the border node behaves like a node at the returned level.

For the frame $(4,-3,-1)$ we use a longer border, and a simpler consequence of the level return. Let $\mathcal K$ be
the set of nodes $t<p$ with $V(t)=0$, and with $U(t)=0$ if $t$ is a common node. It contains every node below the
first singular index. At a level return after the second singular index $k'_p<p$ it also contains the border nodes in
$[k'_p,p)$. Two distinct nodes of $\mathcal K$ that are not congruent modulo $p$ have a $p$-integral entry, since
$f_t=V(t)/p$ up to a $p$-integer. The diagonal entry of a common node of $\mathcal K$ is $p$-integral too. Suppose that
$\bar N\le2p$. The potentials of Proposition~\ref{prop:chi3-local}(ii), with $\mathcal K$ in place of the regular
nodes, then give
\begin{equation}\label{eq:knownzero}
 e_p(r,I)\le2r+2m-n_{\mathcal K}.
\end{equation}
Here $n_{\mathcal K}$ is the number of pairs formed by a node $t\in\mathcal K$ and a side on which $t$ lies, row or
column, such that $t+p$ is not a node of the other side. The proof is that of Proposition~\ref{prop:chi3-local}(ii).

\begin{theorem}[the special points]\label{thm:dips}
For the frames $(2,-1,-1)$ and $(1,-2,1)$, on $S^+$ and on $S^-$, with $c=\frac16$, the minimum of the bounds of
Proposition~\ref{prop:planelocal} and Lemma~\ref{lem:levels} gives the denominator exponents
\[
 \Lambda=3.06683997\ldots\qquad\text{and}\qquad 3.10960617\ldots
\]
For the frame $(4,-3,-1)$, on $S^+$ and on $S^-$, with $c=\frac14$, the minimum of the bounds of
Proposition~\ref{prop:planelocal} and \eqref{eq:knownzero} gives the denominator exponent
\[
 \Lambda=3.41401753\ldots
\]
\end{theorem}
\begin{proof}
On each cell of the common refinement of the conditions, the nodes split into boundedly many classes by residue
interval, parity and period. Pivot pairs, $\lambda$ and $V^*$ are constant on these classes. Potentials constant on the
classes are affine in $\theta=p/r$, with a bounded rounding error per prime, as in Theorem~\ref{thm:planecontent}. The
potentials of the formal proof take half-integer values. They are verified on every pair of classes, and the minimum with
the plane bounds is integrated as there. A cell is fixed by the integer parts of $r/p$ and $\bar N/p$
and by the order of the residues of $k_A$, $k_B$, $r$ and $\bar N$ in a period. At a common endpoint $\theta_e$ of two
cells the bounds of the two sides take the same value. A prime with $p/r$ near $\theta_e$ may lie in neither cell, through
the rounding of $m$ or a coincidence of two residues. So on the window $|p/r-\theta_e|\le10^{-4}\theta_e$, in each class of primes
modulo $6$, we use the largest of the bounds of all cells that occur in the window. There are at most three. That one of
them applies to each $(r,p,m)$ in the window is a statement of linear integer arithmetic in $r$, $p$, $m$, $k_A$ and
$k_B$, and it is proved for every prime $p$. This bound is the second bound of (C3) at $\theta_e$. For the first two
frames all pivots used have $\lambda\in\Z[\frac1{30}]$, so every prime $p\ge7$ is admissible, and the level branches act
only for $\theta\ge\frac3{10}$. For the frame $(4,-3,-1)$ the bound \eqref{eq:knownzero} takes the place of
Lemma~\ref{lem:levels}, and no pivot is used. On the strips $\theta\le\alpha$ the content is again an instance of
Theorem~\ref{thm:periodic}. The frames on $S^-$ give the same profiles with the classes exchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:points1}(iii)--(v)]
The frame $(2,-1,-1)$ has $\tau=\frac2{27}$. On $S^+$ its number is $9(\Lt+\frac{2\pi^2}{27})=\frac12\Psi(\frac16,\frac13)$,
and on $S^-$ it is $-9(\Lt-\frac{2\pi^2}{27})=-\frac12\Psi(\frac23,\frac56)$. The frame $(1,-2,1)$ has $\tau=-\frac1{27}$
and gives $\Psi(\frac12,\frac23)$ on $S^+$ and $\Psi(\frac13,\frac12)$ on $S^-$, up to sign. The frame $(4,-3,-1)$ has
$\tau=\frac1{18}$ and gives $\Lt\pm\frac{\pi^2}{18}$. For the first two frames the decay is that of
Proposition~\ref{prop:planecert}. For the frame $(4,-3,-1)$ with $c=\frac14$, a trial measure on a polygon $\Gamma$, with
a cover by cells satisfying the checks of \S\ref{ssec:slope-cert} with $\varepsilon_0=10^{-6}$ and $|\mathcal T|=3$, gives
\begin{gather*}
 D=\frac{15243910584818244128783}{4\cdot10^{21}}=3.81097\ldots,\\
 \rho=\frac{34717183947859923}{5\cdot10^{15}}=6.94343\ldots
\end{gather*}
This certificate contains no weight either, so it serves the frame on $S^+$ and on $S^-$. With the denominator
exponents of Theorem~\ref{thm:dips} and Theorem~\ref{thm:nvframe}, the deduction gives
\[
 \frac\rho{D-\Lambda}=13.99986\,39\ldots,\qquad 15.35829\,31\ldots,\qquad 17.49152\,28\ldots,
\]
below $\MuDipA$, $\MuDipB$ and $\MuDipC$.
\end{proof}

The point $\tau=0$ is the frame $(2,-3,1)$, which has a level return after two poles in the class $p\equiv1\pmod6$. It is
treated with its own geometry in Section~\ref{sec:chi3-quarter}. The points $\tau=\pm\frac19$ are given by the
differences $F_{1/3}$ and $F_{2/3}$ of two digamma functions, with their own geometry, in Section~\ref{sec:proof}.

\section{The point \texorpdfstring{$\Lt$}{L(2,chi-3)} of the first plane}
\label{sec:chi3-quarter}

For $\Lt=\frac19\Psi(\frac13,\frac23)$ we use the function $F_\chi$ of \eqref{eq:frames}, which combines three digamma terms, with
the alternating geometry of parameter $c=\frac12$ at all even scales $r$. Then $\alpha=\frac14$ and
$m=\lceil r/4-\frac12\rceil$. The decay and nonvanishing estimates of Theorems~\ref{thm:decay} and~\ref{thm:selection}
apply unchanged. The denominators need more care. At a prime $p$ the increments $g(k)$ of \S\ref{sec:construction} have
poles in three residue classes instead of two, so the local bounds depend on two first poles. This section describes the
two poles, the bounds we use, and the resulting constant.

\subsection{The first poles}
Let $p>3$ be a prime. The increment $g(k)=\frac1{3k-2}-\frac1{2k-1}+\frac1{6k}$ has a pole modulo $p$ exactly when $p$
divides $k$, $3k-2$ or $2k-1$. Let $k_A$ and $k_B$ be the least $k\ge1$ with $p\mid3k-2$ and with $p\mid2k-1$. Then
\[
 k_B=\frac{p+1}2,\qquad
 k_A=\begin{cases}\frac{p+2}3,&p\equiv1\pmod6,\\[3pt]\frac{2p+2}3,&p\equiv5\pmod6.\end{cases}
\]
The residues of $p\,g(k)$ at $k_A$ and $k_B$ are $1$ and $-1$ if $p\equiv1\pmod6$, and $\frac12$ and $-1$ if
$p\equiv5\pmod6$. In the first case $k_A<k_B$ and the two residues cancel. So the partial sums $\sum_{k\le t}g(k)$ are
$p$-integral for $t<k_A$, and again for $k_B\le t<p$.

Both first poles are affine in one index. Define $k_p$ by $6k_p=jp+5$ with $0<j<6$. Then $j=1$ for $p\equiv1\pmod6$ and
$j=5$ for $p\equiv5\pmod6$, $k_p=\frac j6p+O(1)$, and
\[
 (k_A,k_B)=\begin{cases}(2k_p-1,\ 3k_p-2),&p\equiv1\pmod6,\\[2pt](2k_p-p-1,\ 3k_p-2p-2),&p\equiv5\pmod6.\end{cases}
\]
Thus $j$ plays the role of the root class of \S\ref{sec:content}, with $q$ replaced by $6$.

\subsection{The local bounds}
Fix a prime $p>6$ with $6\bar N<p^2$. Every pole below $\bar N$ is then simple. Call a node $t$ \emph{regular} if
$t<\min(k_A,k_B)$, or if $p\equiv1\pmod6$ and $t$ is a border node with $k_B\le t<p$. At a regular node the partial sum
of the increments up to $t$ is $p$-integral. When $t$ is a common node, its diagonal entry is $p$-integral too.

\begin{proposition}\label{prop:chi3-local}
Every member of the alternating geometry of parameter $\frac12$ for $F_\chi$ satisfies $e_p(r,I)\le\tau$ for each of the
following $\tau$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The bounds (T1) and (T1$'$), namely $2(r+m)$ and $2r+2m-\|m\|_p$.
\item If $\bar N\le2p$, the bound $2r+2m-n_{\rm reg}$. Here $n_{\rm reg}$ is the number of pairs formed by a regular node $t$
 and a side on which $t$ lies, row or column, such that $t+p$ is not a node of the other side.
\item If $\bar N<\min(k_A,k_B)$, the bound $0$.
\item The bound $2r+2m-(t_2-t_1)$ of Theorem~\ref{thm:window}, for every $n$ and every window $[t_1,t_2)$ as there, with
 the cuts $t\equiv0$, $t\equiv k_A$, $t\equiv k_B$ and $t\equiv r\pmod p$.
\end{enumerate}
\end{proposition}

\begin{proof}
The bounds (i) are proved as in \S\ref{sssec:trop}. For (ii) we apply Lemma~\ref{lem:trop} with the following potentials.
At a node that is not regular, the potential is $1$ on its row and on its column. At a regular node $t$, the potential on
its row is $1$ if $t+p$ is a column node, and $0$ otherwise. The potential on its column is $1$ if $t+p$ is a row node,
and $0$ otherwise. Their sum is $2(r+m)-n_{\rm reg}$, and they dominate the weights $W$. Indeed, a diagonal weight is $0$
at a regular common node and at most $2$ in general. Two nodes that are not congruent modulo $p$ have weight at most $1$,
since all poles are simple. Their weight is $0$ if both are regular. Two distinct congruent nodes have weight at most
$2$. Since $\bar N\le2p$ and regular nodes are smaller than $p$, at most one of them is regular. Suppose that the row node $t$
of such an entry is regular. Then its column node is $t+p$, so the potential on the row of $t$ is $1$. The case of a
regular column node is symmetric.

For (iii), the condition $\bar N<\min(k_A,k_B)$ implies $\bar N<p$. Then no index below $\bar N$ is a pole and no two nodes are
congruent modulo $p$, so every entry is $p$-integral. For (iv), the proof of Theorem~\ref{thm:window} uses $F$ only
through its poles. The step function $V$ and the diagonal residues are constant between consecutive cuts. This is what
the translation between the fibres of the window needs.
\end{proof}

The bounds (T2)--(T5), (LP1), (LP2), (R) and (S) of Theorem~\ref{thm:local} are not used for $F_\chi$.

\subsection{The denominators}
The tables for $\Lambda$ of \S\ref{ssec:checker} and Theorem~\ref{thm:content} apply to $F_\chi$ with $q$ replaced by $6$. The root
class is $j\in\{1,5\}$ as above, and the bounds are those of Proposition~\ref{prop:chi3-local}. These bounds are
expressions of the class $\mathcal E$ in $r,p,m,k_A,k_B$. On each class of primes modulo $6$ the substitution above makes
them expressions in $r,p,m,k_p$. Their homogenisations are taken with $\kappa=j/6$. The proof of
Theorem~\ref{thm:content} uses $F$ only through these bounds and the root class. It goes through with the bound
(iii) in place of (T5) beyond the end of the table.

The table of the formal proof starts at $\theta_0=\frac1{68}=\alpha/17$. Below it the trivial bound $\ell_0r$ with
$\ell_0=\frac52=2+2\alpha$ is used. On $(\alpha/17,\alpha]$ the table uses the bounds (i) and the windows (iv) with
$1\le n\le16$. Beyond $\alpha$ it uses (i), (ii), the windows (iv) with $n=0$ between consecutive cuts, and the bound
(iii), which ends the table. The table is admissible for the two classes $j=1,5$. The arithmetic estimate therefore
holds for every even $r$ and every member with $|I|\le64$, with the denominator exponent
\[
 \Lambda_\chi=4.09592776731\ldots
\]
This is an explicit rational number, whose numerator and denominator have $117$ and $116$ digits.

\subsection{Decay and nonvanishing}
The decay estimate is Theorem~\ref{thm:decay} for the function $F_\chi$, with $|\mathcal T|=3$ and $c=\frac12$. The node
measure $\nu_{1/2}$ has mass $\frac54$ and energy
\[
 \cI(\nu_{1/2})=\frac{75}{32}-\frac98\log\frac32-\frac1{16}\log2 .
\]
A trial measure on a polygon, with a cover by cells satisfying the checks of \S\ref{ssec:slope-cert} with
$\varepsilon_0=10^{-6}$, gives
\[
\begin{gathered}
 D=\frac{580530026928040140331}{125\cdot10^{18}}=4.64424\ldots,\\ \rho=\frac{18757555738219881}{25\cdot10^{14}}=7.50302\ldots
\end{gathered}
\]
Nonvanishing is Theorem~\ref{thm:selection} for $F_\chi$, which has $d=3$. The pole of its increment at $-1$ is
isolated in its class modulo $\Z$, and the members with $|I|\le64$ are used. The deduction of Section~\ref{sec:proof}, at the even scales, gives
\[
 \mu\bigl(\Psi(\tfrac13,\tfrac23)\bigr)\le\frac\rho{D-\Lambda_\chi}=\MuChiExact\ldots<\MuChi,
\]
since $\Psi(\frac13,\frac23)=36\,\xi_\chi$.

\section{The second plane}\label{sec:plane2}

In this section we prove Theorem~\ref{thm:plane2} and the bound for $\zeta(3)$ in Theorem~\ref{thm:ends}. We use the
frames $F^{(2)}_{\gamma_2,\gamma_1}$ of \S\ref{ssec:frames} with integers $\gamma_2$ and $\gamma_1$, not both zero, and
we put $\varepsilon=\mathbf 1[\gamma_1\ne0]$, the order of the shift $\frac12$. For Theorem~\ref{thm:plane2} we take
the alternating geometry of parameter $c=\frac6{41}$, so $\alpha=\frac3{41}$, for every frame. This includes
$\gamma_2=0$, the multiples of $\pi^2$, and $\gamma_1=0$, the multiples of $\zeta(3)$. For the separate bound for
$\zeta(3)$ in Theorem~\ref{thm:ends} we take $c=\frac3{10}$. In both cases $2m\le r$. The new feature is the double pole
at the shift $1$. The entries of the L\"owner matrix then have valuation down to $-3$, and most of the work goes into
recovering what is lost against a simple pole.

\subsection{Cells and weights}
Let $p\ge5$ be a prime with $p^2>2\bar N+2p$. The increment is
\[
 \delta(k-1)=\frac{\gamma_1}k-\frac{2\gamma_1}{2k-1}-\frac{\gamma_2}{k^2}\qquad(k\ge1).
\]
Its poles below $\bar N$ are the double poles $k=jp$ and, if $\gamma_1\ne0$, the simple poles $k=jp+\frac{p+1}2$. Write
an integer $t\ge0$ as $t=jp+\omega$ with $0\le\omega<p$. We call $j$ the \emph{period} of $t$, $\iota=\mathbf 1[\omega\ge\frac{p+1}2]$
its \emph{half}, and $\mathbf c(t)=(j,\iota)$ its \emph{cell}. A pole lies at the start of every cell. Let
$S(\mathbf c)$ be the sum of the polar terms of $\delta$ up to the start of the cell $\mathbf c$, and
$G(\mathbf c)$ the same for $-\delta'$. Then
\[
 f_t=S(\mathbf c(t))+\rho_t,\qquad e_t=G(\mathbf c(t))+\rho'_t ,
\]
with $\rho_t$ and $\rho'_t$ in $\Z_{(p)}$, and $p^2S$ and $p^3G$ in $\Z_{(p)}$. Modulo $p$ the
numbers $p^2S$ and $p^3G$ depend only on the period, because the simple poles have lower order than the
double ones.

\begin{lemma}[weights]\label{lem:weights2}
Let $W(t,t')=\max(0,-v_p(M[t,t']))$. Then $W(t,t')\le3$ if $t\equiv t'\pmod p$, and for $t\not\equiv t'$
\[
 W(t,t')\le W_3(\mathbf c(t),\mathbf c(t')),\qquad W_3(\mathbf c,\mathbf c')=\begin{cases}0&\mathbf c=\mathbf c',\\
 1&\text{same period, other half},\\ 2&\text{other period.}\end{cases}
\]
On the diagonal $W(t,t)$ is $0$ on the cell $(0,0)$, at most $2\varepsilon$ on $(0,1)$, and at most $3$ elsewhere. This holds
also when $p$ divides $\gamma_2$ or $\gamma_1$.
\end{lemma}
\begin{proof}
For $t\ne t'$ the difference $t'-t$ is a unit unless $t\equiv t'$, and then $v_p(t'-t)=1$ since $p^2>\bar N$. The
numerator $f_{t'}-f_t$ has valuation at least $-2$, at least $-1$ if $t$ and $t'$ lie in one period, and at least $0$ if
they lie in one cell. The diagonal is $-e_t$. The weights $\gamma_1$ and $\gamma_2$ are integers, so a prime dividing
them only raises valuations.
\end{proof}

The primes that divide $\gamma_2$ need one remark. If $p\mid\gamma_2$, the double poles contribute terms
$\gamma_2/k^2$ of valuation at least $-1$ to $f_t$, and terms $2\gamma_2/k^3$ of valuation at least $-2$ to $e_t$. So
every entry of $M$ has valuation at least $-2$, and Lemma~\ref{lem:trop} with all potentials $1$ gives
$e_p(r,I)\le2(r+m)$. The bounds of Proposition~\ref{prop:rows2} below use Lemma~\ref{lem:weights2} only and hold for all
$p$. Those of Theorem~\ref{thm:rows2} assume $p\nmid\gamma_2$. Each of them is at least $2(r+m)$, as we check after its
proof. So for $p\mid\gamma_2$ the trivial bound $2(r+m)$ takes their place, and every bound used below holds for all
frames with $\gamma_2\ne0$.

\begin{proposition}[assignment bounds]\label{prop:rows2}
Assume $2m\le r$. For every member,
\begin{center}
{\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
 & bound & condition\\
\midrule
(P1) & $3(r+m)-\|m\|_p$ & none\\
(P4) & $6(r+m-p)+\varepsilon p$ & $p\le r$\\
(P5) & $\varepsilon r+3(\bar N-p)$ & $r\le p\le\bar N$\\
(P6) & $\varepsilon(2r+2m-p+1)$ & $\bar N\le p\le2r$\\
(P7) & $\varepsilon(\bar N-\frac{p-1}2)_+$ & $p\ge2r$\\
\bottomrule
\end{tabular}}
\end{center}
\end{proposition}
\begin{proof}
All follow from Lemmas~\ref{lem:trop} and~\ref{lem:weights2}. For (P1) take the potentials of (T1$'$), raised by
$\frac12$ on every row and every column. Congruent pairs get $3$ and the others at least $2$. For the other bounds take
one function $\varphi$ on rows and columns, with $\varphi=0$ on the cell $(0,0)$, $\varphi=\varepsilon$ on $(0,1)$ and $\varphi=3$ on the periods
$j\ge1$. Pairs inside the period $0$ have weight at most $\varphi\oplus\varphi$, and any pair with a node in a later period has
weight at most $3$. Counting the common nodes twice and the border nodes once gives the four bounds. The hypothesis
$2m\le r$ enters twice. For (P5) it gives $p\le\bar N\le2r$, so $(p-1)/2<r$. For (P7) it gives $\bar N\le2r\le p$, so all
nodes lie in the period $0$ and the common nodes lie in the cell $(0,0)$.
\end{proof}

Proposition~\ref{prop:rows2} bounds the contribution of a prime $p\le2m$ by $3(r+m)-\|m\|_p$, and that of a prime
$2m<p\le r$ by no better. The double
pole costs one more unit per node than a simple pole. The next two subsections recover most of this unit on the primes
below $r+2m$.

\subsection{Elimination of complete periods}
Let $\cO$ be the discrete valuation ring of \S\ref{sec:content}, in a variable $T$, and put $x=p^{-3}T$,
so that a member is a polynomial in $x$. Fix integers $\kappa\ge1$ and $k'\ge0$ with $(\kappa+2k')p\le\bar N+p$, and put
$\bar N'=\max(\bar N,(\kappa+2k')p)$. Then $p^2>2\bar N'$. Let $H=M+p^{-3}T\Id$ on $[0,\bar N')$, so that
$H$ restricts to the matrices of the members. Extend the border alternately, so
$\hat X=\{t\ge r:t-r\text{ even}\}$ and $\hat Y=\{t\ge r:t-r\text{ odd}\}$. The \emph{pivot} consists of the complete
periods below $\kappa p$ and of $2k'$ further complete periods:
\begin{align*}
 \mathcal Q_{\rm r}&=[0,\kappa p)\cup(\hat X\cap[\kappa p,(\kappa+2k')p)),\\
 \mathcal Q_{\rm c}&=[0,\kappa p)\cup(\hat Y\cap[\kappa p,(\kappa+2k')p)).
\end{align*}
We write $H_{\mathcal Q}=H[\mathcal Q_{\rm r},\mathcal Q_{\rm c}]$.

\begin{lemma}[displacement and bordering; cf.\ \cite{Fiedler84}]\label{lem:displace}
For all nodes $t,t'$ one has $(t-t')H(t,t')=f_t-f_{t'}$, whatever the diagonal. Suppose that $H_{\mathcal Q}$
is invertible. Let $\mathrm{Sw}$ be the Schur complement of $H_{\mathcal Q}$ in the matrix bordered by unit
vectors, as in Lemma~\ref{lem:bordered}. Then
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item every minor of $H$ that contains $\mathcal Q_{\rm r}\setminus A_0$ and $\mathcal Q_{\rm c}\setminus A_0'$ equals
 $\pm\det H_{\mathcal Q}$ times a minor of $\mathrm{Sw}$ with rows $B_0\cup A_0'$ and columns
 $B_0'\cup A_0$, where $B_0$ and $B_0'$ are the remaining rows and columns.
\item there are vectors $g_z\in\Q(T)^2$, one for each label $z$, such that
 $(z'-z)\,\mathrm{Sw}(z,z')=g_z\wedge g_{z'}$ for all labels $z\ne z'$.
\end{enumerate}
\end{lemma}
\begin{proof}
The first identity is the definition of the L\"owner matrix. With the diagonal matrix $\operatorname{diag}(t)$ of the
nodes it says that $\operatorname{diag}(t)H-H\operatorname{diag}(t)=f\mathbf 1^\top-\mathbf
1f^\top$ has rank two. The bordered matrix satisfies the same equation with generators $(1,f_t)$ on actual nodes
and $0$ on the border, since $(t-t)\cdot1=0$. A Schur complement of a block preserves this displacement structure, with
the generators given below. Laplace expansion along the unit border gives (a).
\end{proof}

The generators are explicit. On a label $z$ outside the pivot
$g_z=(1-H(z,\mathcal Q_{\rm c})H_{\mathcal Q}^{-1}\mathbf 1,\ f_z-H(z,\mathcal Q_{\rm c})
H_{\mathcal Q}^{-1}f)$, and on a pivot label $t$ it is $((H_{\mathcal Q}^{-1}\mathbf 1)_t,
(H_{\mathcal Q}^{-1}f)_t)$ up to sign. We rescale them as $\tilde g_z=(p^{-3}g_{z,1},p^{-1}g_{z,2})$ on pivot
labels and $\tilde g_z=(g_{z,1},p^2g_{z,2})$ on the others, and the pivot rows and columns of $\mathrm{Sw}$ by $p^{-3}$.
The rescaled matrix $\widetilde{\mathrm{Sw}}$ then has entries $p^{-2}(\tilde g_z\wedge\tilde g_{z'})/(z'-z)$.

The reduction of the pivot is governed by matrices on period indices. For $\iota\in\{0,1\}$ put
$s_\iota(j)=p^2S(j,\iota)$, $s'_\iota(j)=p^3G(j,\iota)$,
$\Gamma_\iota(j)=(1,s_\iota(j))$, and
\[
 B^\iota(l,j)=\frac{s_\iota(j)-s_\iota(l)}{j-l}\ (l\ne j),\qquad
 B^\iota(j,j)=T-s'_\iota(j).
\]
Modulo $p$ one has $s_\iota(j)\equiv-\gamma_2h_j$, where $h_j=\sum_{i\le j}i^{-2}$. So the
off-diagonal entries of $B^\iota$ vanish modulo $p$ when $p\mid\gamma_2$. This is why $p\nmid\gamma_2$ is
assumed from now on. Let $J_X=\{\kappa,\kappa+2,\dots,\kappa+2k'-2\}$, $J_Y=J_X+1$, and
$B_X^\iota=B^\iota[[0,\kappa)\cup J_X,[0,\kappa)\cup J_Y]$. Write $\bar B_X$ for its reduction
modulo $p$, which does not depend on $\iota$. If $t\equiv t'\pmod p$ then
$p^3H(t,t')\equiv B^\iota(j_t,j_{t'})\pmod{p^3}$, where $j_t$ is the period of $t$. If
$t\not\equiv t'$ then $p^3H(t,t')\in p\cO$. Hence $p^3H_{\mathcal Q}$ is congruent modulo $p$ to a
direct sum of copies of $\bar B_X$ and its transpose, one for each residue class.

\begin{theorem}[nondegeneracy]\label{thm:nd}
Let $\kappa\ge1$, $k'\ge0$, $p>\kappa+2k'$ and $p\nmid\gamma_2$. Then $\det\bar B_X\ne0$ in $\F_p(T)$.
\end{theorem}
\begin{proof}
For $k'=0$ the determinant is monic in $T$. Let $k'\ge1$. The variable occurs only on the diagonal of the block
$[0,\kappa)$, so $\det\bar B_X$ is $\pm\det\bar B[J_X,J_Y]$ times a monic polynomial. Since
$\bar B[J_X,J_Y]$ is $-\gamma_2$ times the matrix $[(h_j-h_l)/(j-l)]_{l\in J_X,j\in J_Y}$ and
$p\nmid\gamma_2$, it suffices that the determinant of the latter is nonzero in $\F_p$. Suppose that a vector
$\mathbf y\ne0$ lies in its kernel. Let $P=\prod_{j\in J_Y}(z-j)$, $\mathsf u=\sum_jy_jP/(z-j)$ and
$\mathsf w=\sum_jy_jh_jP/(z-j)$. These polynomials over $\F_p$ have degree at most $k'-1$,
$\mathsf u\ne0$, and $\mathsf w(t)=h_t\mathsf u(t)$ on the $2k'$ consecutive nodes $\kappa,\dots,\kappa+2k'-1$. Since
$h_{t+1}-h_t=(t+1)^{-2}$, the polynomial
\[
 \mathsf E(z)=(z+1)^2\bigl(\mathsf w(z+1)\mathsf u(z)-\mathsf w(z)\mathsf u(z+1)\bigr)-\mathsf u(z)\mathsf u(z+1)
\]
vanishes at the $2k'-1$ nodes other than the last. The top terms cancel, so $\deg\mathsf E\le2k'-2$ and $\mathsf E=0$.
Divide $\mathsf u$ and $\mathsf w$ by their greatest common divisor. At $z=-1$ the identity gives
$\mathsf u(-1)\mathsf u(0)=0$. If $\mathsf u(x+1)=0$ with $x\ne-1$ then $\mathsf u(x)=0$, and conversely, by
coprimality.
So every element of $\F_p$ is a root of $\mathsf u$, whose degree is less than $p$. This is a contradiction.
\end{proof}

The argument is that of Theorem~\ref{thm:nvframe}, in characteristic $p$. The double pole at $-1$ is isolated in its
orbit, and the orbit is now finite, which replaces the infinitely many roots by $p$ roots.

\begin{proposition}[generators]\label{prop:gen}
Let $p>\kappa+2k'$ and $p\nmid\gamma_2$. Then all $\tilde g_z$ lie in $\cO^2$. There are vectors
$\mathcal V(\mathbf c)\in\cO^2$ on the cells of the periods outside the pivot, of the period $\kappa-1$ and of the period
$\kappa+2k'-1$, such that every label $z$ in these periods satisfies
$\tilde g_z\equiv\eta_z\mathcal V(\mathbf c(z))\pmod{p^2}$ with a unit $\eta_z\equiv1\pmod p$, and
$\mathcal V(j,0)\equiv\mathcal V(j,1)\pmod p$. Consequently, for two such labels $z\ne z'$,
\begin{gather*}
 v\bigl(\widetilde{\mathrm{Sw}}(z,z')\bigr)\ge-3\ \text{if }z\equiv z'\pmod p,\\
 v\bigl(\widetilde{\mathrm{Sw}}(z,z')\bigr)\ge-W_3(\mathbf c(z),\mathbf c(z'))\ \text{otherwise},
\end{gather*}
and $v(\widetilde{\mathrm{Sw}}(t,t))\ge-3$ on deleted nodes.
\end{proposition}
\begin{proof}
Put $\widetilde H=p^3H_{\mathcal Q}$. By Theorem~\ref{thm:nd} and the direct sum above,
$\widetilde H$ is invertible over $\cO$. We look for the solution $\Theta$ of
$\widetilde H\Theta=(\mathbf 1,p^2f)$ modulo $p^2$. Modulo $p^2$ the right side is a function of the cell,
and modulo $p$ of the period. Put $\Theta(t)=\eta(t)\mathbf y^\iota(j_t)$ with
$\mathbf y^\iota=(B^\iota_X)^{-1}\Gamma_\iota$ on a class oriented like $\hat X$, and the transposed matrix
on the others. The congruent part of $\widetilde H(z,\cdot)\Theta$ is then
$\eta\,B^\iota(j_z,\cdot)\mathbf y^\iota$, which is $\eta\,\Gamma_\iota(j_z)$ on the pivot. The
non-congruent part lies in $p\cO$, and modulo $p^2$ it equals
\[
 p\sum_{\omega'\ne\omega_z}\frac1{\omega'-\omega_z}\bigl(\Omega_{\omega'}[1,\cdot]-\bar s(j_z)\Omega_{\omega'}[0,\cdot]\bigr),
 \qquad \Omega_X=\bar\Gamma^\top\bar B_X^{-1}\bar\Gamma ,
\]
with $\Omega_Y=\Omega_X^\top$. Here $\omega_z$ is the residue of $z$, $\Omega_{\omega'}$ is $\Omega_X$ or $\Omega_Y$ according to
the orientation of the class of $\omega'$, and bars denote reductions modulo $p$. We use that the pivot consists of complete
periods, so every residue carries $\Omega_X$ or $\Omega_Y$ and nothing else. Since
$\sum_{\omega'\ne\omega}(\omega'-\omega)^{-1}\equiv0\pmod p$, only the antisymmetric part $\Omega_X-\Omega_X^\top$ survives.
It acts on $2$-vectors as a scalar $\delta_{\rm rot}$ times the rotation, so the sum is
$p\,\delta_{\rm rot}\sigma(\omega_z)\bar\Gamma(j_z)$, where $\sigma(\omega)$ is the sum of $(\omega'-\omega)^{-1}$ over the
residues $\omega'$ of one orientation. Taking $\eta=1-p\,\delta_{\rm rot}\sigma$ gives
$\widetilde H\Theta\equiv(\mathbf 1,p^2f)\pmod{p^2}$ on the pivot, and the same computation outside the
pivot gives $\tilde g_z\equiv\eta(\Gamma_\iota(j_z)-B^\iota(j_z,\cdot)\mathbf y^\iota)\pmod{p^2}$.
These are the vectors $\mathcal V$. They depend on the cell modulo $p^2$, and on the period modulo $p$, since
$B^\iota$ and $\Gamma_\iota$ do not depend on $\iota$ modulo $p$. For $k'=0$ we have $\delta_{\rm rot}=0$.

By Lemma~\ref{lem:displace}, $\widetilde{\mathrm{Sw}}(z,z')=p^{-2}(\tilde g_z\wedge\tilde g_{z'})/(z'-z)$. The wedge lies
in $p^2\cO$ for two labels in one cell and in $p\cO$ for two labels in one period. The difference $z'-z$ has valuation
$1$ if $z\equiv z'$ and $0$ otherwise. The diagonal entry on a deleted node is $-p^{-3}\widetilde H^{-1}(t,t)$.
\end{proof}

\subsection{The local bounds from elimination}
We combine Lemma~\ref{lem:displace}(a) with Proposition~\ref{prop:gen}. A potential on the labels bounds the Leibniz
terms of the minor of $\widetilde{\mathrm{Sw}}$, and the factor $\det H_{\mathcal Q}$ has valuation exactly
$-3|\mathcal Q_{\rm r}|$.

\begin{theorem}[local bounds of the second plane]\label{thm:rows2}
Let $p\ge5$ with $p^2>2\bar N+2p$ and $p\nmid\gamma_2$, and let $2m\le r$. For every member the following hold.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item (E$_1$) If $p>2m$, then $e_p(r,I)\le3r+\sum u+\sum u'$ for all nonnegative potentials $u$ on $X'$ and $u'$ on $Y'$ with
 $W_3\le u\oplus u'$ on the border.
\item (E$_2$) If $p\le r$ and $\bar N\le2p$, then (E$_1$) holds with $3r$ replaced by $3r-(2p-\bar N)$.
\item (R) If $p\le2m$, write $2m=kp+s$ with $0\le s<p$, and let $E=[r,r+s)$ for even $k$ and
 $E=[r+s,r+p)$ for odd $k$. For $t\in E$ let $c_b(t)\in\{0,1,2,3\}$ be twice the difference of the
 periods of $t$ and of $r$, plus the half of $t$. Then, for each
 $w\in\{(2,2,0,1),(2,2,1,0),(0,1,2,2),(1,0,2,2),(1,1,1,1)\}$,
 \[
 e_p(r,I)\le3(r+m)-3\|m\|_p+\sum_{t\in E}w(c_b(t)).
 \]
\end{enumerate}
\end{theorem}
\begin{proof}
In each case $\kappa+2k'\le\bar N/p+1<p$, so Theorem~\ref{thm:nd} and Proposition~\ref{prop:gen} apply.

(i) Take $\kappa=\lfloor r/p\rfloor+1$ and $k'=0$. Since $2m<p$, no two border nodes are congruent. The nodes of
$[\bar N,\kappa p)$ lie in one period with the border nodes beyond $\kappa p-p$. Give them the potentials $\frac32$ on both
sides, and the deleted nodes the potentials $3$. Proposition~\ref{prop:gen} bounds every Leibniz term of the minor of
$\widetilde{\mathrm{Sw}}$, and Lemma~\ref{lem:displace}(a) with the count of the pivot gives the bound for the Gauss
valuation. The coefficient of $x^i$ carries an extra $3i\ge0$.

(ii) Take $\kappa=2$, $k'=0$ and $T$ replaced by $pT$. Then
$\bar B_X=\gamma_2\bigl(\begin{smallmatrix}0&-1\\-1&2\end{smallmatrix}\bigr)$, because there is no pole at
$k=0$. It is invertible since $p\nmid\gamma_2$, and its inverse has entry $0$ at $(1,1)$. So
$\widetilde H^{-1}(t,t)\in p\cO$ for $t$ in the period $1$, and the virtual nodes $[\bar N,2p)$ need the
potentials $1$ only. This saves $2p-\bar N$.

(iii) Take $\kappa=\lfloor r/p\rfloor+1$ and $k'=\lfloor k/2\rfloor$, and put $h^*=(\kappa+2k')p$. Then
$h^*\le\bar N+p$. The \emph{virtual nodes} $E_v=[\bar N,h^*)$ are empty if $h^*\le\bar N$. The labels of
Lemma~\ref{lem:displace}(a) outside $I$ are the nodes of
\[
 \mathcal L=[r,\kappa p)\cup E_v\cup[h^*,\bar N).
\]
On $[r,\kappa p)$ and on $[h^*,\bar N)$ a node of $\hat X$ is a row label and a node of $\hat Y$ a column label. On
$E_v$ the two types are exchanged, since there the pivot rows and columns that are not actual rows and
columns become labels. Put $\mathrm{sh}(t)=t-2k'p$ for $t\ge h^*$ and $\mathrm{sh}(t)=t$ otherwise. This map keeps
parity, residue and half, and it preserves the weights of Proposition~\ref{prop:gen}. The set $E$ has
$2\|m\|_p$ nodes and lies in the periods $\lfloor r/p\rfloor$ and $\lfloor r/p\rfloor+1$, so $c_b$ maps it into four fixed
cells. Each $w$ in the list dominates $W_3$ on these four cells.

Choose a period $j_0$ as follows. If $E$ meets one period, $j_0$ is that period. If $E$ is empty, which
happens when $\|m\|_p=0$, put $j_0=\kappa-1$. If $E$ meets two periods $j$ and $j+1$, put $j_0=j$ when
$w\ge1$ on the cells of $E$ in $j+1$, and $j_0=j+1$ otherwise. This is always possible, since for each
$w$ in the list a zero in one period forces $w=2$ on the other. Define the potential of a label $t$, the
same on both sides, by
\[
 \phi(t)=\begin{cases}w(c_b(\mathrm{sh}\,t))&\text{if }\mathrm{sh}\,t\in E,\\ 1&\text{if }\mathrm{sh}\,t\notin
 E\text{ lies in the period }j_0,\\ 2&\text{otherwise.}\end{cases}
\]
Then $W\le\phi(t)+\phi(t')$ for every row label $t$ and column label $t'$, where $W$ is the bound of
Proposition~\ref{prop:gen}. Two labels of $E$ are covered by the dominance of $w$. A label outside
$E$ in the period $j_0$ against a label of $E$ has $W\le1$ inside $j_0$, and $W=2\le1+w$
outside $j_0$, by the choice of $j_0$. A label outside $E$ and outside $j_0$ has potential $2$, and every pair
with it that is not congruent has $W\le2$. Every congruent pair $(t,t+p)$ off $E$ has exactly one node in $j_0$.
So does every pair of $U_2=[r+s,\kappa p)$ and $E_v$ when $k$ is even and $h^*>\bar N$, since
$t\mapsto t+kp$ maps $U_2$ onto $E_v$. Such pairs have $W\le3=1+2$. All other pairs off
$E$ have $W\le2$. The sum of the potentials, with the potentials $3$ on deleted nodes and the count of the pivot
as in (i), is $3(r+m)-3\|m\|_p+\sum_{t\in E}w(c_b(t))$.
\end{proof}

Each bound of Theorem~\ref{thm:rows2} is at least $2(r+m)$, which justifies the remark before
Proposition~\ref{prop:rows2} on the primes $p\mid\gamma_2$. Indeed (E$_1$) is at least $3r\ge2r+2m$, (E$_2$) is at
least $4r+2m-2p\ge2r+2m$ since $p\le r$, and (R) is at least $3r+3m-3\|m\|_p\ge3r\ge2r+2m$.

For $k=1$ part (iii) needs only the pivot of (i), with the weight $3$ of congruent pairs kept. For $k\ge2$ it needs the
complete double periods. The pivot contracts the window of length $2m$ to one of length $p+s$ or $s$, and the
cost of each eliminated pair of periods is exactly $3$ per node.

\subsection{The denominator exponent}
Homogenise with $\theta=p/r$ as before. The profile $\mathcal P(\theta)$ is the minimum of the homogenised bounds of
Proposition~\ref{prop:rows2} and Theorem~\ref{thm:rows2}. For (E$_1$) and (E$_2$) the potentials are constant on the at
most three cells cut from the border at the multiples of $\theta/2$. On the band
$\frac{2\alpha}{k+1}<\theta\le\frac{2\alpha}k$, the bound (R) is
\[
 3+\tfrac32k\theta+\tau(E)\ (k\text{ even}),\qquad 3+6\alpha-\tfrac32(k+1)\theta+\tau(E)\
 (k\text{ odd}),
\]
where $\tau(E)$ is the least over the five vectors $w$ of the sums
$\sum w(\mathbf c)\,|\mathbf c\cap E|$, taken over the four cells $\mathbf c$, scaled
by $r$, $|\mathbf c\cap E|$ is the length of the intersection, and $E=[1,1+2\alpha-k\theta]$,
respectively $E=[1+2\alpha-k\theta,1+\theta]$. Each node of $E$ carries one potential, so there is no
factor $\frac12$. Between the points $\theta=2/j$ and $\theta=2(1+2\alpha)/j$ the cell type of $E$ is fixed. So
$\mathcal P$ is piecewise affine, with finitely many pieces on every interval bounded away from $0$.

On $\theta<2\alpha$ the bounds (P1) and (R) are closed under translation in the sense of Theorem~\ref{thm:periodic},
for $\alpha=\frac3{41}$, with $K_0=3+3\alpha$. The translation of order $\nu$ takes the band $k$ to the band
$k+6\nu$. So the table for $\Lambda$ is checked on one period of $1/\theta$, the bands $k=1,\dots,6$, and on the head
$\theta\ge2\alpha$. Its translates cover the bands down to $t_1=3\cdot10^6/(1025\cdot10^6+3)$, just below
$\alpha/25$. On $(0,t_1]$ we use (P1) without its last term.

\begin{theorem}[denominators on the second plane]\label{thm:content2}
Let $\alpha=\frac3{41}$ and $\gamma_2\ne0$, with $\gamma_1$ any integer. For every $\epsilon>0$ and every even
$r\ge R(\epsilon)$, every member with $|I|\le1$ satisfies $\log\den P_{r,I}\le(\Lambda_2+\epsilon)r^2$, where
\[
 \Lambda_2=(3+3\alpha)t_1+\int_{t_1}^\infty\mathcal P(\theta)\,d\theta\le\frac{3476837531}{10^9}.
\]
The threshold does not depend on $(\gamma_2,\gamma_1)$.
\end{theorem}
\begin{proof}
For each prime with $p^2>2\bar N+2p$ the local bounds give $e_p(r,I)\le r\,\mathcal P(p/r)+O(1)$. For $p\mid\gamma_2$ the
bounds of Theorem~\ref{thm:rows2} are replaced by the trivial bound $2(r+m)$, which is at most each of them. For the
bounds (E$_1$), (E$_2$) and (R) the cells of the integer window and of its homogenisation differ by a bounded number of
cells of bounded length, which take the potential $2$. The hypotheses $p>\kappa+2k'$ of Proposition~\ref{prop:gen} hold
for $r$ large, since $p>t_1r$ on the bands used. For the other primes every entry has valuation at least
$-3\log(2\bar N)/\log p$, which costs $O(r^{3/2})$ in total. The prime number theorem then gives the integral, as in
Theorem~\ref{thm:content}, and Theorem~\ref{thm:periodic} gives the pieces of the translated bands from those of the
period. All pieces are affine, so the integral is a rational number. It is at most the stated one.
\end{proof}

For $\gamma_2=0$ we take the frame $F^{(2)}_{0,1}=\psi(z+1)-\psi(z+\frac12)$. Its matrix $M$ is $4$ times that of
$F_{1/2}$ in \eqref{eq:frames}, so the coefficient of $x^i$ in a member with $|C\setminus I|$ common nodes is
$4^{|C\setminus I|+m-i}$ times the corresponding coefficient for $F_{1/2}$. Its denominators are therefore at most those
of $F_{1/2}$. Theorem~\ref{thm:content}, with an admissible table for $q=2$ and $c=\frac6{41}$, bounds them with the
exponent $\Lambda_\pi=2.60981\,51766\ldots$, which is less than $\Lambda_2$.

\subsection{Decay and proof of Theorem~\ref{thm:plane2}}
By Theorem~\ref{thm:nvframe} with $d\le3$, one deleted node suffices for nonvanishing. The decay is
Theorem~\ref{thm:decayframe} with the reference frame of shifts $1$, $\frac34$, $\frac12$.

\begin{proposition}\label{prop:cert2}
Take the reference frame of shifts $1$, $\frac34$, $\frac12$ and $c=\frac6{41}$. There is a trial measure with $49$
polynomial pieces and a cover by $508$ cells satisfying the checks of \S\ref{ssec:slope-cert} with $\varepsilon_0=10^{-6}$
and $|\mathcal T|=3$. For it Theorem~\ref{thm:decay} gives $D\ge\DPlB$ and $\rho\le\gPlB$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:plane2}]
Let $a$ and $b$ be rationals, not both zero. Choose a rational $\lambda\ne0$ for which $\gamma_2=\lambda a$ and
$\gamma_1=6\lambda b$ are integers. By \S\ref{ssec:frames} the number $\xi$ of $F^{(2)}_{\gamma_2,\gamma_1}$ is
$-2\lambda(a\zeta(3)+b\pi^2)$. For $a=0$ we take $\lambda$ with $\gamma_1=1$, so the frame is
$\psi(z+1)-\psi(z+\frac12)$. Its trigamma term has weight zero, and it has two simple poles per period. For $b=0$ we
take $\lambda$ with $\gamma_2=1$, so the frame is $\psi'(z+1)$. Its shift $\frac12$ has weight zero, and it has one double pole per
period. Both are handled exactly as the first plane handles a weight zero, through a frame on the same shifts. The
geometry is the same for all $(a,b)$. For $\gamma_2\ne0$, Theorem~\ref{thm:content2} gives the denominators with
$\Lambda_2$. For $\gamma_2=0$, the exponent $\Lambda_\pi$ above gives them, and $\Lambda_\pi<\Lambda_2$.
Proposition~\ref{prop:cert2} with Theorem~\ref{thm:decayframe} gives the decay for every frame, also when one weight is
zero, and Theorem~\ref{thm:nvframe} gives nonvanishing with one deleted node, since $d\le3$. Theorem~\ref{thm:deduction}
gives
\[
 \mu(\xi)\le\frac\rho{D-\Lambda_2}\le\ExpPlB<\MuPlaneB .\qedhere
\]
\end{proof}

Theorem~\ref{thm:ends} gives better bounds at the two ends, by separate proofs.

\subsection{The value $\zeta(3)$}\label{ssec:zeta3}
For the separate bound of Theorem~\ref{thm:ends} we take $\gamma_1=0$, $\gamma_2=1$ and $c=\frac3{10}$. The frame is
$\psi'(z+1)$, with $d=2$ and $\xi=-2\zeta(3)$. Everything above holds with the half $\iota$ set to $0$. The cells are
then the periods, $W_3$ takes the values $0$ and $2$, and $\varepsilon=0$ in Proposition~\ref{prop:rows2}. The bounds (P4)
and (P5) become $6(r+m-p)$ and $3(\bar N-p)_+$, and (P6), (P7) vanish. In (R) the four cells become two, and the
potential vectors are $(0,0,2,2)$ and $(2,2,0,0)$. With $c=\frac3{10}$, and with (P1) without its last term on
$(0,\frac3{500}]$, the profile has integral
\[
 \Lambda_{\zeta(3)}\le\frac{2912839}{10^6}.
\]
The reference frame is the function $F_{1/2}$, and its certificate is that of the row for $\pi^2$ in
Table~\ref{tab:data}. Theorem~\ref{thm:nvframe} with $d=2$ gives nonvanishing with one deleted node.

\begin{proof}[Proof of Theorem~\ref{thm:ends} for $\zeta(3)$]
The three estimates above and Theorem~\ref{thm:deduction} give
$\mu(\zeta(3))\le\rho/(D-\Lambda_{\zeta(3)})\le\ExpZ<\MuZetaThree$. The bound for $\pi^2$ is proved in
Section~\ref{sec:proof}, together with Theorem~\ref{thm:offplane}.
\end{proof}

\section{The third plane}\label{sec:plane3}

In this section we prove Theorem~\ref{thm:plane3}. We use the frames $F^{(3)}_{\gamma_2,\gamma_3}$
of \S\ref{ssec:frames}, with rationals $\gamma_2$ and $\gamma_3\ne0$, and the alternating geometry of parameter
$c=\frac{13}{100}$. Thus $\alpha=\frac{13}{200}$ and $m=\lceil13r/200-\frac12\rceil$. The pole at the shift $1$ has
order three. We combine four assignment bounds with a fifth bound obtained by eliminating complete periods.
None of these bounds requires a nonzero coefficient to be a unit modulo $p$.

\subsection{Weights}
We state the bounds for a single shift with a pole of any order. Let $h\ge2$, and let $c_1,\dots,c_{h-1}$ be rationals,
any of which may vanish. Let $M$ be the matrix of \S\ref{ssec:frames} built from the increment
\[
 \delta(k-1)=\sum_{j=1}^{h-1}c_jk^{-j}\qquad(k\ge1),
\]
the increment of a rational combination of $\psi(z+1),\psi'(z+1),\dots,\psi^{(h-2)}(z+1)$. The frames of the third
plane are the case $h=4$, with $c_1=0$, $c_2=-\gamma_2$ and $c_3=2\gamma_3$. As in Section~\ref{sec:plane2}, write a
node as $t=jp+\omega$ with $0\le\omega<p$, and call $j$ its period.

\begin{lemma}[weights]\label{lem:weights3}
Let $p$ be an odd prime with $p^2>\bar N$ that divides no denominator of the $c_j$. Let $W(t,t')$ be $0$ for distinct
nodes in the same period, $h-1$ for nodes in different periods that are not congruent modulo $p$, and $h$ for distinct
congruent nodes. Let $W(t,t)=h\cdot\mathbf 1[t\ge p]$. Then the entry of $\Phi_{r,I}$ at $(t,t')$ has Gauss valuation at
least $-W(t,t')$.
\end{lemma}
\begin{proof}
For $t<t'$ the entry is $(f_{t'}-f_t)/(t'-t)$, and $f_{t'}-f_t$ is a sum of the terms $c_jk^{-j}$ with $t<k\le t'$.
Since $p^2>\bar N$, every $k\le\bar N$ has $v_p(k)\le1$. So each term has valuation at least $-(h-1)$, and it is a
$p$-integer unless $p\mid k$. If $t$ and $t'$ lie in one period, no multiple of $p$ lies in $(t,t']$. The difference
$t'-t$ has valuation $1$ if $t\equiv t'\pmod p$ and $0$ otherwise. The diagonal entry is $x-e_t$, and $e_t$ is a sum of
the terms $jc_jk^{-j-1}$ with $k\le t$. These have valuation at least $-h$, and they are $p$-integers for $t<p$.
\end{proof}

No coefficient needs to be a $p$-unit. A prime that divides a numerator can only raise the valuations.

\subsection{Four assignment bounds}
\begin{proposition}\label{prop:rows3}
Let $p$ be as in Lemma~\ref{lem:weights3}. For every member $P_{r,I}$, $e_p(r,I)$ is at most each of the following,
under its condition.
\begin{center}
{\renewcommand{\arraystretch}{1.2}\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lll@{}}
\toprule
 & bound & condition\\
\midrule
(Q1) & $h(r+m)-\|m\|_p$ & none\\
(Q2) & $2h(r+m-p)$ & $p\le r$\\
(Q3) & $(2h-1)r+2(h-1)m-2(h-1)p$ & $\frac r2\le p\le r$, $2m\le p$, $2p\le\bar N\le3p$\\
(Q4) & $h(\bar N-p)_+$ & $p\ge r$\\
\bottomrule
\end{tabular}}
\end{center}
\end{proposition}
\begin{proof}
In each case we give potentials $u$ on the rows and $u'$ on the columns with $W\le u+u'$, and apply
Lemma~\ref{lem:trop}. The potentials are nonnegative. So deleting common nodes only removes terms, and the bound
holds for every member.

(Q1) For a residue $a$ modulo $p$ let $\varepsilon_a$ be the number of border rows in the class $a$ minus the number of
border columns, and put $\varsigma_a=-\frac12\operatorname{sign}(\varepsilon_a)$. Take $u=\frac h2+\varsigma_a$ on every
row of the class $a$ and $u'=\frac h2-\varsigma_a$ on every column. Two nodes of one class receive the sum $h$, and two
nodes of different classes at least $h-1$. The common nodes contribute $h$ each. The border contributes
$hm-\frac12\sum_a|\varepsilon_a|$. Every block of $2p$ consecutive border nodes meets each class once as a row and once
as a column, since $p$ is odd. The remaining $2(m\bmod p)$ consecutive nodes give $\sum_a|\varepsilon_a|=2\|m\|_p$.

(Q2) and (Q4) Take $u=u'=h\cdot\mathbf 1[t\ge p]$. Two nodes below $p$ lie in the period $0$ and have weight $0$. Every
other pair has a node of potential $h$. For $p\le r$ there are $r-p+m$ nodes at least $p$ on each side. For $p\ge r$
the nodes at least $p$ are border nodes, $(\bar N-p)_+$ in all.

(Q3) Take $u=u'$ with the values $1$, $0$, $h-1$, $h$, $h-1$ on the intervals $[0,r-p)$, $[r-p,p)$, $[p,r)$, $[r,2p)$ and
$[2p,\bar N)$. The conditions make these intervals consecutive, and every node lies in the periods $0$, $1$ or $2$. A
diagonal entry at $t\ge p$ receives $2(h-1)\ge h$. Let $t<p\le t'$ be two nodes. If they are not congruent, $t'$ has
potential at least $h-1$. If $t'=t+p<r$, then $t<r-p$, and the sum is $1+(h-1)=h$. If $t'=t+p\ge r$, then $t'$ has
potential $h$. If $t'=t+2p$, then $t<\bar N-2p\le r-p$ since $2m\le p$, and the sum is again $h$. Two nodes at least $p$
in different periods receive at least $2(h-1)\ge h$. Counting the common nodes twice and the border nodes once gives
$2(r-p)+2(h-1)(r-p)+h(2p-r)+(h-1)(\bar N-2p)$, which is the stated bound.
\end{proof}

\subsection{The refined period bound}
Eliminating the complete periods below the border improves the first assignment bound.
The argument applies to every rational choice of the coefficients.

\begin{proposition}\label{prop:rows3e}
Let $h\ge3$, and let $p\ge5$ be a prime with $p^2>2\bar N+2p$ that divides no denominator of the $c_j$. Suppose that
$2m<p$. Let $A=(\lfloor r/p\rfloor+1)p$ be the least multiple of $p$ above $r$, and put
$\beta=\max(0,\min(A-r,\bar N-A))$. Then every member satisfies
\[
 e_p(r,I)\le hr+(h-3)m+2\beta .\tag{Q5}
\]
\end{proposition}

So $\beta$ is the number of border nodes on the smaller side of $A$, and $\beta=0$ when the border lies below $A$. Since
$2m<p$, the bound (Q1) is $hr+(h-1)m$. So (Q5) lies below (Q1) by $2(m-\beta)$.

\begin{proof}
We follow \S\ref{sec:plane2} with $\kappa=A/p$ and $k'=0$. Put $\bar N'=\max(\bar N,A)\le\bar N+p$, so that $p^2>2\bar N'$,
and let $H=M+p^{-h}T\Id$ on $[0,\bar N')$. The pivot consists of the complete periods $[0,A)$, on the rows and on the
columns. Lemma~\ref{lem:displace} uses only the displacement identity, so it holds for this $H$.

\emph{The pivot.} Let $S(j)$ be the sum of the terms $c_ik^{-i}$ of $f_t$ with $p\mid k$, for a node $t$ of the period
$j$, and $G(j)$ the same for $e_t$. Then $f_t-S(j)$ and $e_t-G(j)$ are $p$-integers. Since $p^2>\bar N'$, the numbers
$s(j)=p^{h-1}S(j)$ and $s'(j)=p^hG(j)$ are $p$-integers. Define $B$ on the period indices $[0,\kappa)$ by
\[
 B(l,j)=\frac{s(j)-s(l)}{j-l}\ (l\ne j),\qquad B(j,j)=T-s'(j).
\]
If $t\equiv t'\pmod p$, then $p^hH(t,t')\equiv B(j_t,j_{t'})\pmod{p^{h-1}}$. If $t\not\equiv t'$, then
$p^hH(t,t')\in p\cO$, because every entry has valuation at least $-(h-1)$ off the diagonal. So $p^hH[[0,A),[0,A)]$ is
congruent modulo $p$ to a direct sum of copies of $\bar B$, one for each residue class. The variable $T$ occurs only on
the diagonal of $B$, so $\det\bar B$ is monic in $T$, and the pivot is invertible over $\cO$. No coefficient $c_j$ needs
to be a $p$-unit.

\emph{The weights of the Schur complement.} Since $h\ge3$, the right side $(\mathbf 1,p^{h-1}f)$ of the pivot system is,
modulo $p^2$, a function of the period. The pivot has the same complete periods on both sides, so $B$ is symmetric and
every residue class carries the same matrix. The proof of Proposition~\ref{prop:gen} then applies with the halves
omitted, with $p^3$ and $p^2$ replaced by $p^h$ and $p^{h-1}$, and with $\delta_{\rm rot}=0$. It gives vectors
$\mathcal V(j)$ with $\tilde g_z\equiv\eta_z\mathcal V(j_z)\pmod{p^2}$ and $\eta_z\equiv1\pmod p$, for the labels $z$ in
the periods $\kappa-1$ and $\kappa$. The rescaled Schur complement has entries $p^{-(h-1)}(\tilde g_z\wedge\tilde
g_{z'})/(z'-z)$. So for labels $z\ne z'$ its entry has valuation at least $-h$ if $z\equiv z'\pmod p$, at least $-(h-3)$
if $z\not\equiv z'$ lie in one period, and at least $-(h-1)$ otherwise. On the diagonal it has valuation at least $-h$.

\emph{Potentials.} The labels outside $I$ are the border nodes and, when $\bar N<A$, the virtual nodes $[\bar N,A)$. A
virtual node is a label once as a row and once as a column. All labels lie in an interval of length at most $p$ that
starts at $r$. So they lie in the periods $\kappa-1$ and $\kappa$, the latter only from $A$ on, and a row label is
congruent to a column label only when both are the same virtual node. If $\bar N>A$, let $\chi(t)=1$ for the border
nodes on the side of $A$ that has fewer of them, and $\chi(t)=0$ for the others. If $\bar N\le A$, let $\chi=0$. Give a
border row the potential $h-3+2\chi$, a border column $2\chi$, a virtual node $h-3$ as a row and $3$ as a column, and a
deleted node $h$ on both sides. A virtual node against itself has weight $h=(h-3)+3$. Two labels in one period that are
not congruent have weight $h-3$. Two labels on opposite sides of $A$ have weight $h-1$, and exactly one of them has
$\chi=1$. A deleted node carries the largest weight $h$. So the potentials dominate the weights. As in the proof of
Theorem~\ref{thm:rows2}(i), Lemma~\ref{lem:displace}(a) and the count of the pivot give
$e_p(r,I)\le hr+\sum u+\sum u'$, with the sums over the border rows and columns. The border carries $m$ rows and
$\beta$ nodes with $\chi=1$, so the sum is $(h-3)m+2\beta$.
\end{proof}

\subsection{The denominator exponent}
Homogenise with $\theta=p/r$ and $m\mapsto\alpha r$ as in \S\ref{ssec:profiles}. For $h\ge3$ and $0<\alpha\le\frac13$ the minimum
$\mathcal P_h(\theta)$ of the four homogenised bounds is
\begin{center}
{\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ll@{}}
\toprule
range of $\theta$ & $\mathcal P_h(\theta)$\\
\midrule
$0<\theta\le\frac{1+\alpha}2$ & $h(1+\alpha)-\theta\|\alpha/\theta\|$\\
$\frac{1+\alpha}2\le\theta\le\frac12+\alpha$ & $2h-1+2(h-1)\alpha-2(h-1)\theta$\\
$\frac12+\alpha\le\theta\le1$ & $2h(1+\alpha-\theta)$\\
$1\le\theta\le1+2\alpha$ & $h(1+2\alpha-\theta)$\\
$\theta\ge1+2\alpha$ & $0$\\
\bottomrule
\end{tabular}}
\end{center}
The values agree at the ends of the ranges. The low range is the sawtooth of \S\ref{ssec:checker}.
We take the minimum with (Q5). On $\frac1j\le\theta\le\frac1{j-1}$, away from the endpoints, its homogenised form is
\[
 h+(h-3)\alpha+2\max\bigl(0,\min(j\theta-1,1+2\alpha-j\theta)\bigr).
\]
At an endpoint we use the next multiple of $p$ in Proposition~\ref{prop:rows3e}.
The formal proof integrates an affine majorant of these bounds, rather than the ideal profile.

\begin{theorem}[denominators on the third plane]\label{thm:content3}
Let $\alpha=\frac{13}{200}$, and let $\gamma_2$ and $\gamma_3\ne0$ be rationals. Let $K\ge0$ and $\epsilon>0$.
For every sufficiently large even $r$, every member of $F^{(3)}_{\gamma_2,\gamma_3}$ with $|I|\le K$ satisfies
$\log\den P_{r,I}\le(\Lambda_3+\epsilon)r^2$, where
\[
 \begin{aligned}
 \Lambda_3&=\frac{2093141963035255548476961845489855904191277848149}{624885257513513299995586450872\cdot10^{18}}\\
 &=3.3496420948\ldots
 \end{aligned}
\]
\end{theorem}
\begin{proof}
Apply (Q1)--(Q4) and add (Q5) on the head $\theta\ge2\alpha$.
The chambers $\frac1j\le\theta\le\frac1{j-1}$ for $j=2,\dots,8$ cover $[2\alpha,1]$.
In each chamber (Q5) has three affine forms: $hr+(h-3)m$ if $\bar N\le jp$,
$hr+(h-3)m+2(jp-r)$ if $jp\le r+m$, and $hr+(h-3)m+2(\bar N-jp)$ if $r+m\le jp\le\bar N$.
The endpoints are checked with the actual next multiple in Proposition~\ref{prop:rows3e}.
Its prime-square condition holds for large $r$ on this head. Oddness of $p$ turns $2m\le p$ into $2m<p$.

The low part uses (Q1) and Theorem~\ref{thm:periodic}. Translation preserves $\|m\|_p$ and increases $r+m$ by
$213\nu p$ when $r$ and $m$ increase by $200\nu p$ and $13\nu p$.
The checked table has a constant prefix, a low part and a head. Put $\varepsilon=10^{-8}$, $\delta=10^{-9}$ and
$H=h(1+\alpha)$. The prefix is the constant $426001/100000$ on $(0,\frac\alpha{40}]$. On $(\frac\alpha{n+1},\frac\alpha n]$ we have
$\lfloor\alpha/\theta\rfloor=n$, and (Q1) is the $n$th tooth $H-\theta\|\alpha/\theta\|$ of the sawtooth. For $n=1,\dots,13$ the base
cells are the two halves of this tooth, each raised by $\varepsilon$. They cover $1/\theta\in[1/\alpha,14/\alpha]$, an
interval of length $200$, which is one period of $1/\theta$. With $h=4$ the bound $h(r+m)$ grows by $852\nu p$, so (Q1)
is closed under translation with $K_0=H$. Theorem~\ref{thm:periodic} with $\nu=0,1,2$ translates the base cells to the
teeth $n+13\nu$. The translated line is the line of the
tooth $n+13\nu$ plus $\varepsilon(1-200\nu\theta)$, and the three strips tile $(\frac\alpha{40},\alpha]$. The head is
(Q1) on $(\alpha,2\alpha]$, then the three forms of (Q5) and a bridge of (Q1) of width $\delta$ in each chamber, then
(Q3), (Q2) and (Q4), each raised by $\varepsilon$. It ends at $1+2\alpha+\varepsilon/8$ and has twenty-nine pieces.
The table includes the boundary corrections for $m=\lceil\alpha r-\frac12\rceil$. Its integral is the rational number
$\Lambda_3$ above.

The local bounds and the table contain no coefficient parameters. Only primes dividing the denominators of
$\gamma_2$ or $2\gamma_3$ need to be excluded. Their contribution, together with the small primes, is $o(r^2)$
for each fixed frame. The weighted prime number theorem and the periodic summation give the stated bound,
as in Theorem~\ref{thm:planecontent}. Deleting common nodes does not change the upper bound.
\end{proof}

The threshold depends on the fixed frame, $K$ and $\epsilon$. No threshold uniform over the rational coefficients is asserted.

\subsection{Decay and proof of Theorem~\ref{thm:plane3}}
The decay is Theorem~\ref{thm:decayframe} with the reference frame of shifts $1$, $\frac34$, $\frac12$ of
\S\ref{ssec:decaydouble}, in which $\frac34$ and $\frac12$ are the helpers of the triple pole.

\begin{proposition}\label{prop:cert3}
Take the reference frame of shifts $1$, $\frac34$, $\frac12$ and $c=\frac{13}{100}$. There is a trial measure on a polygon
$\Gamma$, with a cover by cells satisfying the checks of \S\ref{ssec:slope-cert} with $\varepsilon_0=10^{-6}$ and
$|\mathcal T|=3$, for which Theorem~\ref{thm:decay} gives
\begin{gather*}
 D=\frac{68912340510797043323527}{2\cdot10^{22}}=3.4456170255\ldots,\\
 \rho=\frac{34899270780366191}{5\cdot10^{15}}=6.9798541560\ldots
\end{gather*}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:plane3}]
Let $a$ and $b$ be rationals, not both zero. If $b=0$, then $a\ne0$, and $\mu(a\zeta(3))=\mu(\zeta(3))\le\MuZetaThree$ by
Theorem~\ref{thm:ends}. Let $b\ne0$. The frame $F^{(3)}_{\gamma_2,\gamma_3}$ with $\gamma_2=-\frac a2$ and
$\gamma_3=15b$ has $\xi=a\zeta(3)+b\pi^4$, by \S\ref{ssec:frames}. Theorem~\ref{thm:content3} gives the denominators
with $\Lambda_3$. Proposition~\ref{prop:cert3} with Theorem~\ref{thm:decayframe} gives the decay. The certificate
contains no weight, so it serves every frame of the third plane. Theorem~\ref{thm:nvframe} with $d=3$ gives
nonvanishing with one deleted node. Theorem~\ref{thm:deduction} at the even scales gives
\[
 \begin{aligned}
 \mu(\xi)&\le\frac\rho{D-\Lambda_3}\\
 &=\frac{10904019904311478761505737651359889459095634276\cdot10^{6}}
 {149933298155401763580249247322416495016114028035693}\\
 &=72.7258056646\ldots<\MuPlaneC .
 \end{aligned}\qedhere
\]
\end{proof}

The thresholds depend on $(a,b)$. No uniformity in $(a,b)$ is claimed.

\section{The deduction and the remaining proofs}\label{sec:proof}

The three estimates combine as follows.

\begin{theorem}[deduction]\label{thm:deduction}
Let $F$ be a frame with a geometry. Let $K$ be a depth such that, for every large $r$ and every rational $x_0$, some
member $P_{r,I}$ with $|I|\le K$ satisfies $P_{r,I}(x_0)\ne0$, as in Theorems~\ref{thm:selection} and~\ref{thm:nvframe}.
Suppose that the members satisfy $\log\den P_{r,I}\le(\Lambda+o(1))r^2$ and the decay estimate of
Theorem~\ref{thm:decay} with constants $D$ and $\rho$, and that $\Lambda<D$. Then $\xi$ is irrational and
$\mu(\xi)\le\rho/(D-\Lambda)$.
\end{theorem}

\begin{proof}
Let $\eta=D-\Lambda$, and let $\mu_0>\mu_1>\rho/\eta$. Suppose that $|\xi-p/q|<q^{-\mu_0}$ with $q$ large. Let $r$ be
the least admissible scale with $r\ge\mu_1\log q/\rho$. With $x_0=p/q$ there is a member with $P_{r,I}(p/q)\ne0$. By
Lemma~\ref{lem:integrality}, $|\den(P_{r,I})\,P_{r,I}(p/q)|\ge q^{-r}$. Write $p/q=\xi+h$.
Then $|h|<q^{-\mu_0}\le e^{-\rho r}$, because $\rho r\le\mu_1\log q+O(1)<\mu_0\log q$ for large $q$. By the two
estimates,
\[
 |\den(P_{r,I})\,P_{r,I}(p/q)|\le e^{(\Lambda+o(1))r^2}e^{-(D-o(1))r^2}=e^{-(\eta-o(1))r^2}.
\]
Comparing the two bounds gives $(\eta-o(1))r^2\le r\log q$. But $\eta r\ge(\mu_1\eta/\rho)\log q$ with
$\mu_1\eta/\rho>1$. This is a contradiction for large $q$. If $\xi=p/q$ were rational, then for every large $r$ some member would satisfy
$q^{-r}\le|\den(P_{r,I})\,P_{r,I}(\xi)|\le e^{-(\eta-o(1))r^2}$, which is impossible. So $\xi$ is irrational.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:offplane}, Theorem~\ref{thm:points1}(ii) and Theorem~\ref{thm:ends} for $\pi^2$]
For each of these rows of Table~\ref{tab:main} the function is $F_s$ of \eqref{eq:frames}, and the geometry parameter and
the constants are those of Table~\ref{tab:data}. The denominator exponent is given by Theorem~\ref{thm:content} with the
table for $\Lambda$ of the formal proof. The decay rates are given by Proposition~\ref{prop:cert}, and nonvanishing by
Theorem~\ref{thm:selection}. Theorem~\ref{thm:deduction}, applied at the even scales, gives $\mu(\xi)\le\rho/(D-\Lambda)$,
and in every row $\rho/(D-\Lambda)$ is below the stated bound. By \eqref{eq:frames}, $\xi$ is a nonzero rational multiple
of $\Psi(s,1)$. Since the inequality is strict, the definition of $\mu$ gives $|\xi-p/q|>q^{-\mu_0}$ for all integers $p$
and all sufficiently large $q$.
\end{proof}

Theorem~\ref{thm:points1}(i) is proved in Section~\ref{sec:chi3-quarter}, parts (iii)--(v) and Theorem~\ref{thm:plane1}
in Section~\ref{sec:plane1}, Theorem~\ref{thm:plane2} and the bound for $\zeta(3)$ in Section~\ref{sec:plane2}, and
Theorem~\ref{thm:plane3} in Section~\ref{sec:plane3}. In each case the bound is attained in the same strong form.

\begin{table}[ht]
\centering
{\setlength{\tabcolsep}{1.5pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
case & $c$ & $\Lambda$ & $D$ & $\rho$ & $\rho/\eta$ & $\mu\le$\\
\midrule
plane 1 & $\frac16$ & $\LamPl$ & $\DPl$ & $\gPl$ & $\ExpPl$ & $\MuPlaneA$\\
$(\frac13,\frac23)$ & $\frac12$ & $\LamChi$ & $\DChi$ & $\gChi$ & $\ExpChi$ & $\MuChi$\\
$(\frac k3,1)$ & $\frac3{10}$ & $\LamThree$ & $\DThree$ & $\gThree$ & $\ExpThree$ & $\MuThirdsU$\\
$\Lt\pm\frac{2\pi^2}{27}$ & $\frac16$ & $\LamDA$ & $\DPl$ & $\gPl$ & $\ExpDA$ & $\MuDipA$\\
$\Lt\pm\frac{\pi^2}{27}$ & $\frac16$ & $\LamDB$ & $\DPl$ & $\gPl$ & $\ExpDB$ & $\MuDipB$\\
$\Lt\pm\frac{\pi^2}{18}$ & $\frac14$ & $\LamDC$ & $\DDC$ & $\gDC$ & $\ExpDC$ & $\MuDipC$\\
\addlinespace
plane 2 & $\frac6{41}$ & $\LamPlB$ & $\DPlB$ & $\gPlB$ & $\ExpPlB$ & $\MuPlaneB$\\
$\zeta(3)$ & $\frac3{10}$ & $\LamZ$ & $\DHalf$ & $\gHalf$ & $\ExpZ$ & $\MuZetaThree$\\
$(\frac12,1)$ & $\frac3{10}$ & $\LamHalf$ & $\DHalf$ & $\gHalf$ & $\ExpHalf$ & $\MuHalvesU$\\
\addlinespace
plane 3 & $\frac{13}{100}$ & $\LamPlC$ & $\DPlC$ & $\gPlC$ & $\ExpPlC$ & $\MuPlaneC$\\
\addlinespace
$(\frac k4,1)$ & $\frac15$ & $\LamFour$ & $\DFour$ & $\gFour$ & $\ExpFour$ & $\MuLamU$\\
$(\frac k5,1)$ & $\frac29$ & $\LamFive$ & $\DFive$ & $\gFive$ & $\ExpFive$ & $\MuFifthsU$\\
$(\frac k7,1)$ & $\frac16$ & $\LamSeven$ & $\DSeven$ & $\gSeven$ & $\ExpSeven$ & $\MuSeventhsU$\\
\bottomrule
\end{tabular}}
\caption{The data of the proofs. A pair $(s,t)$ denotes the function of \eqref{eq:frames} for $\Psi(s,t)$, with $k$
prime to the denominator. For each row the table gives the geometry parameter $c$, the denominator exponent $\Lambda$, the
decay rate $D$, the neighbourhood exponent $\rho$ and the bound for $\mu$. The constants are rational numbers, rounded outward to
the digits shown: $\Lambda$ and $\rho$ up, $D$ down. The column $\rho/\eta$, with $\eta=D-\Lambda$, is the exact quotient,
rounded up. The rows $\Lt\pm\frac{2\pi^2}{27}$ and $\Lt\pm\frac{\pi^2}{27}$ share the decay certificate of plane 1. The row for $\zeta(3)$ shares the
certificate of the row $(\frac12,1)$.}\label{tab:data}
\end{table}

\begin{remark}[relation to linear independence criteria]
The deduction is a one-dimensional version of the familiar scheme behind the criteria of Nesterenko
\cite{Nesterenko85} and their use by Ball and Rivoal \cite{BallRivoal01}. The nonzero integer
$q^{|C\setminus I|}\den(P_{r,I})\,P_{r,I}(p/q)$ plays the role of a small linear form with integer coefficients. There are
two differences. The lower bound for the form comes from an arithmetic nonvanishing statement rather than from an analytic
asymptotic. The size $r$ of the determinant is chosen in terms of $q$.
\end{remark}

\subsection{Notes on the individual cases}\label{sec:families}
For the rows $(\frac kq,1)$ the function is $F_s$ of \eqref{eq:frames} with $s=k/q$, $\omega=q^{-2}$ and
$\xi_s=-q^{-2}\Psi(\frac kq,1)$. The table for $\Lambda$, the trial measure and the cover are data of the formal proof. All
shifts with the same denominator share one table for $\Lambda$, indexed by the root classes, and one certificate. Indeed the
bounds depend on the shift only through the root class, and the decay depends on it only through the separation of the
poles from the contour. For $q=4$ the root classes $j\equiv kp^{-1}\pmod 4$ of $k=1$ and $k=3$ exchange the two classes of
primes modulo $4$. For $q=3$ the table uses the primes in the classes modulo $6$, and the root classes $j=1,2$ correspond to
first poles near $p/3$ and $2p/3$. For $q=7$ there are six root classes. Here $D-\Lambda$ is only about $4\cdot10^{-3}$,
which explains the large exponent. A small further gain in either constant would lower it substantially
(Section~\ref{sec:limits}). All certificates take $\varepsilon_0=10^{-6}$ in the function $\Upsilon$. The trial measure
for $q=7$ has $22$ polynomial pieces, and its cells on
$\Gamma$ at the breakpoints of $\sigma$ use the truncated logarithm of \S\ref{ssec:slope-cert}. For $q=2$ there is one root
class, $j=1$, with first pole $k_p=\frac{p+1}2$.

On the second plane $D-\Lambda$ is about $0.021$, and on the third plane about $0.096$. This explains the size of their
exponents. On the first plane the points $\Lt\pm\frac{2\pi^2}{27}$ and $\Lt\pm\frac{\pi^2}{27}$ gain only in $\Lambda$,
since they use the certificate of the plane. The points $\Lt\pm\frac{\pi^2}{18}$ use a longer border, with $c=\frac14$,
and their own certificate.
\section{Limits of the method}\label{sec:limits}

The exponents are determined by three constants through $\rho/(D-\Lambda)$. The derivative of $\rho/(D-\Lambda)$ with
respect to $D$ is $-\rho/\eta^2$, so the exponent is most sensitive to the decay where $\eta$ is small. For the shifts $\frac14$ and $\frac34$,
$\rho/\eta^2\approx135$. For the shifts $\frac k7$ it is about $4.4\cdot10^5$.

On the arithmetic side, the profiles $\mathcal P_j$ are minima of the bounds of Theorem~\ref{thm:local}. Every further
local bound lowers $\Lambda$ by the integral of the amount by which it lies below $\mathcal P_j$. The denominator exponent of
the method is the integral of the true exponent $e_p$, which the local bounds approximate from above. At third order this
approximation is close to exhaustion for the shifts $\frac k5$ and $\frac k7$. We computed the Smith normal forms exactly
at scales $r\le2400$ and primes $p\le2m$. There the minimum of the local bounds, with (U$_n$) included, equals the true
exponent at all but a few isolated primes. For the shifts $\frac k7$ the invariants of valuation at least $4$ contribute
about $5\cdot10^{-6}$ to $\Lambda$. The bounds (U$_n$) gain about $7\cdot10^{-4}$. So at third order the local bounds are
essentially exhausted. These computations are not part of the proof.

On the analytic side, Remark~\ref{rem:certlimit} explains why a certificate of the present form cannot do better than the
constrained equilibrium measure on the chosen contour. A larger decay rate needs a different contour or a different
treatment of the energy problem. The geometry parameter $c$ trades the two sides against each other. A longer border
increases $D$, through the larger node measure. It also increases $\Lambda$, through the border rows and columns of the
assignment bound.

\subsection{Constants not reached}\label{ssec:unreached}
The construction applies to $\Psi(\frac kq,1)$ for every denominator $q$, but it proves a bound only when $D>\Lambda$.
The shifts $\frac k6$ give points of the first plane, through the identities of Section~\ref{sec:intro}. For the next
denominators we estimated the gap $D-\Lambda$ at the geometry parameter $c=\frac17$. We took the best local bounds of
Section~\ref{sec:content} for $\Lambda$, and a floating-point trial measure for $D$. For $q=11$, $9$ and $8$ the gap is
about $-0.41$, $-0.53$ and $-0.56$. For $q=10$ and $q=12$ it is about $-1.26$ and $-1.64$. For the six differences
$\Psi(\frac k5,\frac l5)$ with $1\le k<l\le4$ it lies between about $-0.85$ and $-0.66$. The closest miss is
$\Psi(\frac k5,\frac12)=\psi'(\frac k5)-\frac{\pi^2}2$. For its two-term frames at $c=\frac18$ the gap is about $-0.0014$, and
about $-0.001$ even if the local bounds and the decay estimate were sharp. So none of these numbers is
reached, and the shortfall is large against the certified gap of about $4\cdot10^{-3}$ for $q=7$. Over the denominators
computed the gap tends to decrease as $q$ grows, and the denominator $7$ is close to the edge. Numbers of weight three
built from $\zeta(3)$ and $\pi^3$, such as $27\zeta(3)\pm\pi^3$, are further away, with a gap of about $-2.3$. These
values are numerical observations. Their error is a few hundredths, except for $\Psi(\frac k5,\frac12)$, where it is
about $2\cdot10^{-4}$. They are not theorems, and they are outside the
formal proof.

\section{Formalization}\label{sec:lean}
\raggedbottom

The theorems of Section~\ref{sec:intro} are formalized in Lean~4 \cite{Lean4} with Mathlib \cite{Mathlib}, together with
every theorem, proposition and lemma their proofs use. The remarks and Section~\ref{sec:limits} are not part of the
formalization. The development is available at
\begin{center}
\FormalizationLink
\end{center}
It combines analytic and arithmetic proofs with generated rational data. Kernel checks verify the tables for $\Lambda$ and
the decay certificates. Numerical computations alone are not used as proof.

The statements are in the file \lean{ChallengeHybrid.lean}. Their proofs are in \lean{SolutionHybrid.lean}, in the
namespace \lean{TrigammaDifferences}. Each number $\xi$ is written as a series, or through \lean{Real.pi^2} and \lean{Real.pi^4}. The
series is the classical one where there is one. Otherwise it is $\Psi(s,t)$, and $\zeta(3)$ is the series
$\sum_{n\ge0}(n+1)^{-3}$. Each theorem states that $q^{-\mu_0}<|\xi-p/q|$ for all $p\in\Z$ and all sufficiently
large $q$. The plane theorems take rational coefficients $a$ and $b$, not both zero, and $\xi$ is $a\Lt+b\pi^2$,
$a\zeta(3)+b\pi^2$ or $a\zeta(3)+b\pi^4$. The statements have no separate irrationality clause, since the bound for all large
denominators implies irrationality. The theorems are the following.
\begin{itemize}
\item \lean{plane1_measure}: Theorem~\ref{thm:plane1}, with $\mu_0=\MuPlaneA$.
\item \lean{chi3_measure}: Theorem~\ref{thm:points1}(i), with $\mu_0=\MuChi$.
\item \lean{chi3_plus_pi2_measure} and \lean{chi3_minus_pi2_measure}: Theorem~\ref{thm:points1}(ii), with
 $\mu_0=\MuThirdsU$.
\item \lean{dip_2_27_plus_measure}, \lean{dip_2_27_minus_measure}, \lean{dip_1_27_plus_measure},
 \lean{dip_1_27_minus_measure}, \lean{dip_1_18_plus_measure} and \lean{dip_1_18_minus_measure}:
 Theorem~\ref{thm:points1}(iii)--(v), with $\mu_0=\MuDipA$, $\MuDipB$ and $\MuDipC$.
\item \lean{plane2_measure}: Theorem~\ref{thm:plane2}, with $\mu_0=\MuPlaneB$.
\item \lean{zeta3_measure} and \lean{pi2_measure}: Theorem~\ref{thm:ends}, with $\mu_0=\MuZetaThree$ and
 $\MuHalvesU$.
\item \lean{plane3_measure}: Theorem~\ref{thm:plane3}, with $\mu_0=\MuPlaneC$.
\item \lean{lambda_plus_measure} and \lean{lambda_minus_measure}: Theorem~\ref{thm:offplane}(i), with
 $\mu_0=\MuLamU$.
\item \lean{fifths1_measure}, \dots, \lean{fifths4_measure}: Theorem~\ref{thm:offplane}(ii), with
 $\mu_0=\MuFifthsU$.
\item \lean{sevenths1_measure}, \dots, \lean{sevenths6_measure}: Theorem~\ref{thm:offplane}(iii), with
 $\mu_0=\MuSeventhsU$.
\end{itemize}
The shared results are in the namespace \lean{CatalanCore.Uniform}.
\begin{itemize}
\item \lean{Content.BankShared.Check.hasScaledContent_of_check} is Theorem~\ref{thm:content}. The local bounds of
 Theorem~\ref{thm:local} are proved in \lean{Check/Catalogue.lean}, \lean{Check/LP2W.lean},
 \lean{Check/Prefix.lean} and \lean{Check/UF.lean}, with the closed rank bound and the branches of
 Theorem~\ref{thm:wrap}. Its form for functions with several first poles is
 \lean{Content.BankShared.KTerm.hasScaledContent_of_kcheck}.
\item \lean{Content.BankShared.TwoTerm.LP2HypW.gle} is Theorem~\ref{thm:lp2}.
\item \lean{Content.BankShared.TwoTerm.Pre.prefix_gle} is Theorem~\ref{thm:window}.
\item \lean{Content.UFSimple.WrapCheck.catValid_wrap} and \lean{Content.UFSimple.WrapPrefixCheck.catValid_prefix_full}
 are Theorem~\ref{thm:wrap} for $n=0$ and for $n\ge1$. Lemma~\ref{lem:harmonic} is
 \lean{Content.UFSimple.WrapPrefixClosed.HSplit.det_ne} with \lean{HSplit.dir}.
\item \lean{Support.support_nv0_even} is Theorem~\ref{thm:nvframe}. \lean{BlockGeom.hasNV0} is
 Theorem~\ref{thm:selection}.
\item \lean{Decay.AltDecay.altGeom_hasScaledDecay} is Theorem~\ref{thm:decay}. It uses the node energy check
 \lean{Decay/Nodes/EnergyCheck.lean}, the contour check \lean{Decay/ContourCheck.lean} and the cell checks
 \lean{Decay/PolyWire3}. For the shifts $\frac k7$ it is applied in the form
 \lean{Decay.AltDecay.altGeom_hasScaledDecay_Tr}, with the same conclusion. There the cells on the contour at breakpoints use the
 truncated logarithm, proved in \lean{Decay/Breakpoint/TruncLog.lean} and \lean{Decay/Breakpoint/CellT.lean}.
\item \lean{measure_of_family_nv0_even} is Theorem~\ref{thm:deduction} at the even scales.
\item \lean{Content.BankShared.KTerm.hasScaledContent_of_periodic} is Theorem~\ref{thm:periodic} in the form used
 for Theorems~\ref{thm:planecontent} and~\ref{thm:content2}.
\item \lean{Bank.Plane1.Dips.dip_point} is Theorem~\ref{thm:dips} together with the deduction of
 Theorem~\ref{thm:points1}(iii)--(v).
\item \lean{Bank.Plane2.plane2_point_ab_of_content} is the proof of Theorem~\ref{thm:plane2}, for every rational
 $(a,b)\ne(0,0)$, from the denominator bounds of the three cases $\gamma_2\ne0$ with $\gamma_1\ne0$, $\gamma_2\ne0$ with
 $\gamma_1=0$, and $\gamma_2=0$.
\item \lean{Bank.Plane3.plane3_content} is Theorem~\ref{thm:content3}, \lean{Bank.Plane3.plane3_decay} is the decay of
 Proposition~\ref{prop:cert3}, and \lean{Bank.Plane3.plane3_final} is the proof of Theorem~\ref{thm:plane3}.
\item \lean{Support.IntegerPoleRows.assignment_bounds} is Proposition~\ref{prop:rows3} for every $h\ge2$, and
 \lean{Support.hpole_catalogue} turns it into the table branches. \lean{Support.HPolePeriodRows.row_refined_first} is
 Proposition~\ref{prop:rows3e}, and \lean{Support.hpole_refined_catalogue} gives its branches on the intervals of
 Theorem~\ref{thm:content3}. In the formal statements the members are indexed by the remaining common nodes
 $C\setminus I$, and the bounds are stated for the Gauss valuation over the local ring at $p$.
\item \lean{Support.pole_gram_split_minimal} is the rank-one splitting of \S\ref{ssec:decaydouble} for a pole of any
 order. \lean{Support.pole_altGeom_seqFamily_nv0_even} is Theorem~\ref{thm:nvframe} for such poles.
\item \lean{Support.support_measureLB} is the general form of Theorem~\ref{thm:deduction}. For simple-pole frames,
 \lean{Bank.Plane1.alt_point} applies it to an alternating geometry. The multiple-pole instances use the support theorem directly.
\end{itemize}
The solution has no \lean{sorry} and no \lean{native_decide}. The command \texttt{\#print axioms} reports only the three
standard axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. The prime number theorem in arithmetic
progressions enters the asymptotics of the denominators. Its formal source is the PNT+ project \cite{PNTPlus}, through OpenAI's
workspace and compatibility additions. We use its Wiener--Ikehara theorem.

The proofs were checked with Lean \texttt{v4.35.0-rc2} and the matching Mathlib release. The vendored files from OpenAI's
repository and from the PNT+ project were converted to Lean's module system and ported to the current toolchain. The repository's README and provenance documents describe the changes. The certificate data were generated with
the interval arithmetic of Arb \cite{Arb}, through \texttt{python-flint}, and Lean re-checks them.

\section*{Disclosure of AI use}
The mathematics, the Lean formalization, the certificate generators and the text of this paper were produced by AI
systems at the request of the author. The author posed the problems, directed the work and is responsible for the
paper. The systems were Claude Opus~5.5, Claude Sonnet~5.5 and Claude Haiku~5.5 (Anthropic), running in Claude Code,
and GPT-6.1 Sol (OpenAI), running in Codex. The underlying irrationality proof for Catalan's constant and its Lean
formalization are due to OpenAI \cite{OpenAI2026}.

\subsection*{Acknowledgements}
We thank the authors of Mathlib and of the PNT+ project, and OpenAI for making its formalization available.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{Apery79}
Roger Ap\'ery, \emph{Irrationalit\'e de {$\zeta(2)$} et {$\zeta(3)$}},
  Ast\'erisque \textbf{61} (1979), 11--13.

\bibitem{Bai26}
Yufei Bai, \emph{The irrationality measure of {$\pi$} is at most
  {$7.101862832357$}}, 2026, Preprint, 10 September 2026, revised 11 September
  2026, \href{https://arxiv.org/abs/2609.11276}{arXiv:2609.11276}.

\bibitem{BallRivoal01}
Keith Ball and Tanguy Rivoal, \emph{Irrationalit\'e d'une infinit\'e de valeurs
  de la fonction z\^eta aux entiers impairs}, Invent. Math. \textbf{146}
  (2001), no.~1, 193--207.

\bibitem{Beukers79}
Frits Beukers, \emph{A note on the irrationality of {$\zeta(2)$} and
  {$\zeta(3)$}}, Bull. London Math. Soc. \textbf{11} (1979), no.~3, 268--272.

\bibitem{Bojnal2026}
Hrishik~Sai Bojnal, \emph{An irrationality exponent below 2402 for {C}atalan's
  constant}, GitHub repository, October 15, 2026,
  \url{https://github.com/proof-factory/catalan-exponent}; design search and
  certification by Claude Fable~5.1 (Anthropic), 2026.

\bibitem{Brown26}
Francis Brown, \emph{Mellin transforms, transfinite diameter and rational
  approximations of integrals}, 2026, Preprint, 22 April 2026,
  \href{https://arxiv.org/abs/2604.20741}{arXiv:2604.20741}.

\bibitem{CDT2024}
Frank Calegari, Vesselin Dimitrov, and Yunqing Tang, \emph{The linear
  independence of {$1$}, {$\zeta(2)$}, and {$L(2,\chi_{-3})$}}, 2024,
  \href{https://arxiv.org/abs/2408.15403}{arXiv:2408.15403}.

\bibitem{CDT2025}
\bysame, \emph{Arithmetic holonomy bounds and effective {D}iophantine
  approximation}, 2025, Theorem 5.1 gives $\mu(L(2,\chi_{-3}))\le 24781$, and
  the remark following it covers every $\mathbb{Q}$-linear combination of
  $L(2,\chi_{-3})$ and $\pi^2$,
  \href{https://arxiv.org/abs/2510.04156}{arXiv:2510.04156}.

\bibitem{Carreira2026b}
Marcos Costa Santos~Carreira, \emph{Determinant constructions for the
  {D}irichlet beta value at four}, Preprint, 9 October 2026,
  \href{https://doi.org/10.5281/zenodo.23326647}{doi:10.5281/zenodo.23326647},
  2026.

\bibitem{Carreira2026}
\bysame, \emph{General designs and an irrationality exponent for {C}atalan's
  constant}, Preprint, 9 October 2026, revised 21 October and 7 November 2026,
  \href{https://doi.org/10.5281/zenodo.24042950}{doi:10.5281/zenodo.24042950};
  sources at \url{https://github.com/MarcosCarreira/catalan-designs}, 2026.

\bibitem{DauguetZudilin14}
Simon Dauguet and Wadim Zudilin, \emph{On simultaneous diophantine
  approximations to {$\zeta(2)$} and {$\zeta(3)$}}, J. Number Theory
  \textbf{145} (2014), 362--387,
  \href{https://arxiv.org/abs/1401.5322}{arXiv:1401.5322}.

\bibitem{Davis2026}
Cinna Davis, \emph{Catalan's constant: irrationality exponent research}, GitHub
  repository, \url{https://github.com/1337isnot1337/catalan-constant}; Lean
  verification at \url{https://github.com/bigospeedrun/verifier/issues/87},
  October 31, 2026.

\bibitem{Lean4}
Leonardo de~Moura and Sebastian Ullrich, \emph{The {L}ean 4 theorem prover and
  programming language}, Automated Deduction -- CADE 28, Lecture Notes in
  Computer Science, vol. 12699, Springer, 2021, pp.~625--635.

\bibitem{Eskandari2026}
Payman Eskandari, \emph{Improved rational approximations to {C}atalan's
  constant}, 2026, Preprint, 22 September 2026,
  \href{https://arxiv.org/abs/2609.26354}{arXiv:2609.26354}.

\bibitem{EMN2025}
Payman Eskandari, V.~Kumar Murty, and Yusuke Nemoto, \emph{Mixed motives and
  linear forms in the {C}atalan constant}, J. Lond. Math. Soc. (2) \textbf{114}
  (2026), no.~4, Paper No. e70708,
  \href{https://arxiv.org/abs/2510.20648}{arXiv:2510.20648}.

\bibitem{Fasten26}
Azriel Fasten, \emph{Irrationality of the {R}iemann zeta value at five}, Lean
  formalization, Palomar registry entry PALOMAR-2026-09-25-000018,
  \url{https://github.com/realazthat/zeta5-lean2}, commit \texttt{2fa4e82},
  2026.

\bibitem{Fauzan2026}
Aabir Fauzan, \emph{{$\zeta(5)$} is irrational}, Preprint v1, September 17,
  2026, Zenodo,
  \href{https://doi.org/10.5281/zenodo.22826419}{doi:10.5281/zenodo.22826419},
  2026.

\bibitem{Fiedler84}
Miroslav Fiedler, \emph{Hankel and {L}oewner matrices}, Linear Algebra Appl.
  \textbf{58} (1984), 75--95.

\bibitem{Firsching26}
Moritz Firsching, \emph{Zeta5}, Lean formalization,
  \url{https://github.com/mo271/Zeta5}, commit \texttt{7fe7367}, 2026.

\bibitem{Forrester2018Andreief}
Peter~J. Forrester, \emph{Meet {A}ndr\'eief, {B}ordeaux 1886, and {A}ndreev,
  {K}harkov 1882--83}, 2018,
  \href{https://arxiv.org/abs/1806.10411}{arXiv:1806.10411}.

\bibitem{Giraudin26}
David~Niedbala Giraudin, \emph{A new upper bound for the irrationality exponent
  of {$\zeta(2)$}}, 2026, Preprint, 2 October 2026,
  \href{https://arxiv.org/abs/2610.02912}{arXiv:2610.02912}.

\bibitem{Giraudin26z3}
\bysame, \emph{A new upper bound for the irrationality exponent of
  {$\zeta(3)$}}, 2026, Preprint, 22 September 2026,
  \href{https://arxiv.org/abs/2609.26980}{arXiv:2609.26980}.

\bibitem{Jha2026}
Rohit~Kumar Jha, \emph{A finite irrationality measure for {C}atalan's
  constant}, Preprint v1, October 8, 2026,
  \href{https://doi.org/10.5281/zenodo.23237269}{doi:10.5281/zenodo.23237269};
  Lean sources at \url{https://github.com/rohitkrjha/catalan-measure}, 2026.

\bibitem{Arb}
Fredrik Johansson, \emph{Arb: efficient arbitrary-precision midpoint-radius
  interval arithmetic}, IEEE Trans. Comput. \textbf{66} (2017), no.~8,
  1281--1292, \href{https://arxiv.org/abs/1611.02831}{arXiv:1611.02831}.

\bibitem{KLS}
Roelof Koekoek, Peter~A. Lesky, and Ren\'e~F. Swarttouw, \emph{Hypergeometric
  orthogonal polynomials and their {$q$}-analogues}, Springer Monographs in
  Mathematics, Springer, Berlin, 2010.

\bibitem{KrattRivoal08}
Christian Krattenthaler and Tanguy Rivoal, \emph{On a linear form for
  {C}atalan's constant}, South East Asian J. Math. Math. Sci. \textbf{6}
  (2008), no.~2, 3--15,
  \href{https://arxiv.org/abs/0810.1927}{arXiv:0810.1927}.

\bibitem{KrattZudilin19}
Christian Krattenthaler and Wadim Zudilin, \emph{Hypergeometry inspired by
  irrationality questions}, Kyushu J. Math. \textbf{73} (2019), no.~1,
  189--203, \href{https://arxiv.org/abs/1802.08856}{arXiv:1802.08856}.

\bibitem{Lai2026}
Li~Lai, \emph{The linear independence of {$1$}, {$\zeta(3)$}, and
  {$\zeta(4)$}}, 2026, Preprint, 5 October 2026 (v2: 15 October 2026),
  \href{https://arxiv.org/abs/2610.06838}{arXiv:2610.06838}.

\bibitem{LBKWSK26}
Elyasheev Leibtag, Hila Barkan, Rotem Kalisch, Shachar Weinbaum, Michael
  Shalyt, and Ido Kaminer, \emph{New directions in irrationality}, 2026,
  Preprint, 20 October 2026,
  \href{https://arxiv.org/abs/2610.27799}{arXiv:2610.27799}; supplement and
  code at
  \url{https://github.com/RamanujanMachine/new-directions-in-irrationality};
  the supplement on {$L(2,\chi_{-3})$} and {$\zeta(2)$} is the folder
  \texttt{additional/l2chi3\_zeta2}.

\bibitem{Litsey2026}
Sean Litsey, \emph{An irrationality measure for {C}atalan's constant}, Hexagon
  preprint hexagon:2610.00187, \url{https://hexagonmath.org/2610.00187}, 2026.

\bibitem{LiuJiangZhang26}
Jingwen Liu, Kai Jiang, and Pingwen Zhang, \emph{Irrationality exponents of
  logarithms of positive rational numbers}, 2026, Preprint, 7 October 2026,
  revised 5 November 2026 (v3),
  \href{https://arxiv.org/abs/2610.10192}{arXiv:2610.10192}.

\bibitem{LZZ25}
Junqi Liu, Jujian Zhang, and Lihong Zhi, \emph{A formal proof of the
  irrationality of {$\zeta(3)$} in {L}ean 4}, 2025,
  \href{https://arxiv.org/abs/2503.07625}{arXiv:2503.07625}.

\bibitem{Loewner34}
Karl L\"owner, \emph{\"{U}ber monotone {M}atrixfunktionen}, Math. Z.
  \textbf{38} (1934), 177--216.

\bibitem{Marcovecchio09}
Raffaele Marcovecchio, \emph{The {R}hin--{V}iola method for {$\log 2$}}, Acta
  Arith. \textbf{139} (2009), no.~2, 147--184.

\bibitem{MultiAgency2026}
{MultiAgency swarm}, \emph{Catalan: {$\mu(G)\le528.2315$}}, GitHub repository,
  \url{https://github.com/darkhipo/catalan-constant-gen5}; verifier submission
  \url{https://github.com/bigospeedrun/verifier/issues/103}, November 2, 2026.

\bibitem{Nesterenko85}
Yu.~V. Nesterenko, \emph{On the linear independence of numbers}, Vestnik
  Moskov. Univ. Ser. I Mat. Mekh. (1985), no.~1, 46--49, In Russian; English
  translation: Moscow Univ. Math. Bull. 40 (1985), no. 1, 69--74.

\bibitem{NikishinSorokin91}
E.~M. Nikishin and V.~N. Sorokin, \emph{Rational approximations and
  orthogonality}, Translations of Mathematical Monographs, vol.~92, American
  Mathematical Society, Providence, RI, 1991.

\bibitem{OpenAI2026}
{OpenAI}, \emph{Catalan's constant is irrational}, Preprint dated September 24,
  2026, released October 6, 2026, with a Lean formalization, available at
  \href{https://github.com/openai/math/blob/fd4aeeb2ee4fc729c18d98444fed42fd0529eeeb/preprints/Catalans-constant-is-irrational-September-24-2026/paper.pdf}{the
  original paper PDF} and
  \href{https://github.com/openai/math/tree/fd4aeeb2ee4fc729c18d98444fed42fd0529eeeb/lean/OAI/NumberTheory/Catalan}{the
  Lean formalization} (repository commit \texttt{fd4aeeb}, October 7, 2026),
  2026.

\bibitem{OpenAIPi2026}
\bysame, \emph{The irrationality exponent of {$\pi$} is 2}, Preprint dated
  September 24, 2026, released October 6, 2026, with a Lean formalization,
  \href{https://github.com/openai/math/tree/fd4aeeb2ee4fc729c18d98444fed42fd0529eeeb/preprints/The-irrationality-exponent-of-pi-is-2-September-24-2026}{paper}
  and
  \href{https://github.com/openai/math/tree/fd4aeeb2ee4fc729c18d98444fed42fd0529eeeb/lean/OAI/NumberTheory/PiExponent}{Lean
  formalization} (repository commit \texttt{fd4aeeb}), 2026.

\bibitem{Prellberg26}
Thomas Prellberg, \emph{Three irrationality results for the dilogarithm:
  {R}hin--{V}iola and {V}iola--{Z}udilin constructions at {$-1/4$}, {$1/5$},
  and {$-1/3$}}, 2026, Preprint, 7 September 2026,
  \href{https://arxiv.org/abs/2609.06895}{arXiv:2609.06895}.

\bibitem{RhinViola96}
Georges Rhin and Carlo Viola, \emph{On a permutation group related to
  {$\zeta(2)$}}, Acta Arith. \textbf{77} (1996), no.~1, 23--56.

\bibitem{RhinViola01}
\bysame, \emph{The group structure for {$\zeta(3)$}}, Acta Arith. \textbf{97}
  (2001), no.~3, 269--293.

\bibitem{RivoalZudilin2003}
Tanguy Rivoal and Wadim Zudilin, \emph{Diophantine properties of numbers
  related to {C}atalan's constant}, Math. Ann. \textbf{326} (2003), no.~4,
  705--721.

\bibitem{Romik26}
Dan Romik, \emph{{$\zeta(5)$} is irrational: a {L}ean 4 formalization of {A}.
  {F}auzan's proof}, Lean formalization,
  \url{https://github.com/danromik/zeta5-irrationality}, commit
  \texttt{fc2fefa}, 2026.

\bibitem{SaffTotik}
Edward~B. Saff and Vilmos Totik, \emph{Logarithmic potentials with external
  fields}, Grundlehren der mathematischen Wissenschaften, vol. 316, Springer,
  Berlin, 1997.

\bibitem{Sun2026}
Zhi-Wei Sun, \emph{Catalan's constant is irrational}, 2026,
  \href{https://arxiv.org/abs/2609.04176}{arXiv:2609.04176}.

\bibitem{Tang26}
Q.~Tang, \emph{zeta2-zeta3-linear-independence: a {L}ean 4 formalization of the
  linear independence of {$1$}, {$\zeta(2)$} and {$\zeta(3)$} over
  {$\mathbb{Q}$}}, GitHub repository dtq1997/zeta2-zeta3-linear-independence,
  version of 30 September 2026,
  \href{https://github.com/dtq1997/zeta2-zeta3-linear-independence}{github.com/dtq1997/zeta2-zeta3-linear-independence},
  2026.

\bibitem{Mathlib}
{The mathlib Community}, \emph{The {L}ean mathematical library}, Proceedings of
  the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs
  (CPP 2020), 2020, pp.~367--381.

\bibitem{PNTPlus}
{The PrimeNumberTheoremAnd contributors}, \emph{The {PNT+} project: a {L}ean
  formalization of the prime number theorem and related results},
  \url{https://github.com/AlexKontorovich/PrimeNumberTheoremAnd}, The vendored
  compatibility additions used here are recorded in the repository's
  \texttt{NOTICE} and \texttt{PORTING.md}.

\bibitem{Wachs2026}
Dane Wachs, \emph{A note on a recent claimed proof of the irrationality of
  {C}atalan's constant}, 2026,
  \href{https://arxiv.org/abs/2609.22339}{arXiv:2609.22339}.

\bibitem{Xu2026}
Ryan Xu, \emph{Improved {$\kappa=2$} trial: {$\mu(G)\le727.03$}}, GitHub issue,
  October 22, 2026,
  \url{https://github.com/slitsey/catalan-irrationality-measure/issues/5}; data
  and scripts at \url{https://github.com/ry-xu/slightlysupervised}, 2026.

\bibitem{ZeilbergerZudilin20}
Doron Zeilberger and Wadim Zudilin, \emph{The irrationality measure of {$\pi$}
  is at most {$7.103205334137\ldots$}}, Mosc. J. Comb. Number Theory \textbf{9}
  (2020), no.~4, 407--419,
  \href{https://arxiv.org/abs/1912.06345}{arXiv:1912.06345}.

\bibitem{Zudilin02Cheb}
Wadim Zudilin, \emph{A few remarks on linear forms involving {C}atalan's
  constant}, Chebyshevskii Sb. \textbf{3} (2002), no.~2(4), 60--70, In Russian,
  \href{https://arxiv.org/abs/math/0210423}{arXiv:math/0210423}.

\bibitem{Zudilin2003}
\bysame, \emph{An {A}p\'ery-like difference equation for {C}atalan's constant},
  Electron. J. Combin. \textbf{10} (2003), Research Paper 14,
  \href{https://arxiv.org/abs/math/0201024}{arXiv:math/0201024}.

\bibitem{Zudilin14}
\bysame, \emph{Two hypergeometric tales and a new irrationality measure of
  {$\zeta(2)$}}, Ann. Math. Qu\'ebec \textbf{38} (2014), no.~1, 101--117,
  \href{https://arxiv.org/abs/1310.1526}{arXiv:1310.1526}.

\bibitem{Zudilin}
\bysame, \emph{A determinantal approach to irrationality}, Constr. Approx.
  \textbf{45} (2017), no.~2, 301--310,
  \href{https://arxiv.org/abs/1507.05697}{arXiv:1507.05697}.

\bibitem{Zudilin19Survey}
\bysame, \emph{Arithmetic of {C}atalan's constant and its relatives}, Abh.
  Math. Semin. Univ. Hambg. \textbf{89} (2019), no.~1, 45--53,
  \href{https://arxiv.org/abs/1804.09922}{arXiv:1804.09922}.

\end{thebibliography}
\end{document}